\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=26mm,vmargin=24mm,headheight=15pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Optimal logarithmic stability and finite measurements in phaseless inverse medium scattering}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\av}[1]{\langle #1\rangle}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\tr}{tr}
\newcommand{\Us}{\mathsf{U}}
\newcommand{\Ss}{\mathsf{S}}
\newcommand{\ccf}{\mathbf c}
\newcommand{\Ac}{\mathsf{A}}

\title{\bfseries\Large Optimal logarithmic stability and finite\\[3pt]
measurements in phaseless inverse medium scattering}
\author{Yanbo Wang\thanks{Independent researcher, Shanghai, China. \texttt{ybwang@fudan.edu.cn}}\quad Dan Liao\thanks{Lightupsoft Pty Ltd., Adelaide 5085, Australia. \texttt{liaodan@gmail.com}}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
This paper is concerned with the recovery of a real potential in three
dimensions from the modulus of the total field at a single frequency,
where a point source and a receiver move independently on a connected
closed real analytic surface. The potentials lie in a fixed ball of
$H^s$, $s\ge2$ an integer, and are supported in a fixed compact set
with nonempty interior inside the surface. A logarithmic stability estimate is established
for the $H^t$ error, $0\le t<s$, in terms of the $L^2$ error of the
modulus on a set of pairs of positive measure. The logarithm enters
with the exponent $s-t$, which cannot be improved even if the phase is
measured. For root-mean-square noise at most $\varepsilon$, we take
the infimum of the worst-case $H^t$ error over reconstruction maps
and lists of $m$ preassigned pairs. With $L=\log(1/\varepsilon)$
and $m=\lceil L^\rho\rceil$ with fixed $\rho>0$, this error is $L^{-\gamma}$ as $\varepsilon\to0$, up to a power of $\log L$,
where $\gamma=(s-t)\min\{1,\rho/4\}$. For the first variation of the
modulus of the total field at the zero potential, with directions in
the same class and the same noise, $\gamma=(s-t)\min\{1,\rho/3\}$.
Thus the number of pairs needed to match the accuracy of full data
is of order $L^4$ up to logarithmic factors in the nonlinear problem
and of order $L^3$ after linearization.
\end{abstract}

\section{Introduction}\label{sec:intro}

We consider the recovery of a real, compactly supported potential in
$\R^3$ from phaseless data at a single frequency. A point source at
$y$ generates a field and a receiver at $x$ records its modulus, where
$x$ and $y$ range independently over a closed surface enclosing the
support of the potential. We study the stability of the recovery and
the number of pairs needed for noisy data.

Let $\Gamma\subset\R^3$ be a compact, connected, embedded real
analytic surface without boundary. Denote the bounded and unbounded
components of its complement by $\Omega_{\rm int}$ and $\Omega_{\rm
ext}$, respectively. Fix a wavenumber $k>0$, a bound $M>0$, an integer
$s\ge2$ and a compact set $K_*\subset\Omega_{\rm int}$ with nonempty
interior, needed for the lower bounds. The potentials belong to the
class
\begin{equation}\label{eq:class}
 \K=\{q\in H^s(\R^3;\R):\ \supp q\subset K_*,
                         \ \norm{q}_{H^s(\R^3)}\le M\}.
\end{equation}
Sobolev norms on $\R^3$ are $\norm
v_{H^\alpha}=\norm{(1+|\xi|^2)^{\alpha/2}\widehat v(\xi)}_{L^2_\xi}$
for the unitary Fourier transform.

Let $\Phi(x,y)=e^{\ii k|x-y|}/(4\pi|x-y|)$ be the outgoing
fundamental solution of the Helmholtz equation, and write
$B_r=\{x\in\R^3:|x|<r\}$ and $S=\partial B_1$. For $q\in\K$ and
$y\in\R^3\setminus K_*$, the total field $G_q(\cdot,y)$ is the
solution of
\begin{equation}\label{eq:green}
 (\Delta_x+k^2+q(x))G_q(x,y)=-\delta_y(x),\qquad
 \lim_{r\to\infty}r(\partial_r-\ii k)G_q(r\omega,y)=0,
\end{equation}
where the limit is uniform in $\omega\in S$ and the scattered field
$W_q=G_q-\Phi$ satisfies $W_q(\cdot,y)\in H^2_{\rm loc}(\R^3)$.
By Lemma~\ref{lem:analytic} this solution exists and is unique, and
$W_q$ is bounded on $\Gamma^2$.

Let $\D=\{(x,x):x\in\Gamma\}$ and let $U\subset \Gamma^2\setminus\D$
be measurable with positive product surface measure $|U|$, which
defines $L^2(U)$. The set $U$ need not contain an open subset of
$\Gamma^2$. Define the two data maps
\begin{equation}\label{eq:data}
 \M_U(q)=(|G_q|-|\Phi|)|_U,\qquad
 \mathcal C_U(q)=W_q|_U.
\end{equation}
We subtract the known modulus $|\Phi|$ because it is not square
integrable near $\D$, whereas $\big||G_q|-|\Phi|\big|\le |W_q|$. The
inverse problem is to recover $q$ from the phaseless data $\M_U(q)$.
The map $\mathcal C_U$ gives the corresponding data with phase and is
used for comparison.

\subsection{Related work}

Novikov \cite[Theorem~2.3]{Nov} showed that phaseless point-source
data on an open set of pairs of exterior points determine the
potential. Such a set is six-dimensional, whereas $\Gamma^2$ is
four-dimensional. Uniqueness was also proved from phaseless data on an
interval of frequencies \cite{Kli} and, at a fixed frequency, from the
moduli of the fields of single point sources and of superpositions of
two point sources \cite{XZZ,ZSGL}. The imaginary part of the Green
function is used in \cite{NovIm}, and approximate formulas for the
phase at large distances are given in \cite{NS26}.

For data with phase, logarithmic stability was proved by Stefanov
\cite{Ste} for scattering at fixed energy and by H\"ahner and Hohage
\cite{HH} for near-field data. For boundary data see \cite{INeff,INUW,BLT}.
For $H^s$ contrasts and the error in $H^t$, the estimate in
\cite[Corollary~2.3]{HW} gives a logarithmic exponent of at most $1$. For the Dirichlet-to-Neumann map,
Novikov \cite[Theorem~2.2]{NovGC} obtained the exponent $m-d$ for
potentials in $W^{m,1}$ and the error in $L^\infty$; the theorem is
stated for $d\ge3$ and proved there for $d=3$. For
near-field data the exponents in \cite{IsaNear,IN} are $(m-d)/d$ and
$(m-3)/3$, and the authors of \cite[Remark~2.1]{IsaNear} and \cite[p.~3]{IN} suggested that
the exponents $m-d$ and $m-3$ can be reached. For the Fourier
transform of compactly supported $H^m$ functions on a bounded open
set, \cite{INfs} gives every exponent $\mu<m$ and excludes $\mu>m$ if
$d\ge2$.

Conversely, Mandache \cite[Theorem~2]{Man} constructed complex
potentials whose Dirichlet-to-Neumann maps are exponentially close to
that of the zero potential; see \cite{IsaInst} for real potentials on
energy intervals. At a single fixed energy, Isaev
\cite[Remark~2.1]{IsaFar} excluded exponents larger than $5m/3$ for
real potentials in $C^m$, the error in $L^\infty$ and the scattering
amplitude. The entropy estimates of \cite[Theorem~4.1]{KRS}, applied
to the scattered field on the four-dimensional manifold $\Gamma^2$ and
to a Sobolev ball of potentials supported in $K_*$, exclude exponents
larger than $\tfrac53(s-t)$.

Finitely many measurements were considered for finite-dimensional
classes with Lipschitz stability in \cite{AS22}, including inverse
scattering, for random measurements in \cite{APSS,ASS26}, and for
linear maps sampled with bounded noise in \cite[Corollary~17]{ADGG}.
See also \cite{KNPU,KPUU} for optimal information and sampling, and
\cite{SJ26} for the linearized Calder\'on problem. Under the hypotheses of \cite[Theorem~1.1]{AAFS}, projecting the
Neumann-to-Dirichlet map onto the first $n_{\rm S}$ Steklov modes on each side
preserves Lipschitz stability up to a factor of two when
$n_{\rm S}\ge C(\log C_{\rm Lip})^{d-1}$, where $C_{\rm Lip}$ is the full-data
Lipschitz constant. In three dimensions this gives a sufficient count
of order $(\log C_{\rm Lip})^4$ matrix entries.

These results do not give the optimal exponent for phaseless data on a
surface or the number of pairs needed for noise of size $\eps$. We
determine both, the number up to a power of $\log\log(1/\eps)$.

\subsection{Main results}\label{sec:model}
Unless otherwise stated, constants depend only on $\Gamma,K_*,k,M,s$ and a
positive lower bound for $|U|$, and those with the subscript $t$
also on $t$. For $q_1,q_2\in\K$ write
$G_j=G_{q_j}$, $W_j=W_{q_j}$ and
\begin{equation}\label{eq:errors}
 \delta=\norm{|G_1|-|G_2|}_{L^2(U)} .
\end{equation}
Our first result, proved in Section~\ref{sec:cgo}, is a stability
estimate for the phaseless data.

\begin{theorem}[Stability]\label{th:upper}\label{th:unique}
For each $0\le t<s$ there is $C_t>0$ such that for all
$q_1,q_2\in\K$, with $\delta$ given by \eqref{eq:errors},
\begin{equation}\label{eq:up}
 \norm{q_1-q_2}_{H^t}\le C_t
          \big[\log(3+\delta^{-1})\big]^{-(s-t)} ,
\end{equation}
where the right-hand side is read as zero when $\delta=0$.
In particular, if $|G_1|=|G_2|$ almost everywhere on $U$, then
$q_1=q_2$.
\end{theorem}

Since $K_*$ and $M$ are arbitrary and $s=2$ is allowed, the last
statement applies to every real potential in $H^2(\R^3)$ with compact
support in $\Omega_{\rm int}$. In \eqref{eq:up} the exponent is $s-t$
for modulus data, whereas the estimate in \cite{HW} for data with phase gives an exponent of at most $1$.

The next theorem, proved in Section~\ref{sec:lower}, shows that the
exponent $s-t$ cannot be improved even if the phase is measured. For
either data map $\mathcal A$ in \eqref{eq:data}, the modulus of
continuity of the inverse of $\mathcal A$ on $\K$ is
\begin{equation}\label{eq:mod}
 \omega_t^{\mathcal A}(\eps)=
 \sup\left\{\norm{q_1-q_2}_{H^t}: q_1,q_2\in\K,\
   \norm{\mathcal A(q_1)-\mathcal A(q_2)}_{L^2(U)}\le\eps\right\}.
\end{equation}

\begin{theorem}[Optimality]\label{th:lower}\label{cor:mod}
There exist $c,C,b>0$ and potentials $q_N^\pm\in\K$, $N=1,2,\dots$,
such that
\begin{align}
 \norm{q_N^+-q_N^-}_{H^t}&\ge c N^{t-s},\quad 0\le t\le s,
                 \label{eq:lo1}\\
 \norm{W_{q_N^+}-W_{q_N^-}}_{L^\infty(\Gamma^2)}
           &\le C e^{-bN}.\label{eq:lo2}
\end{align}
Moreover, for either data map $\mathcal A$ and each $0\le t<s$,
there exist $c_t,C_t>0$ and $0<\eps_0<1$ such that
\begin{equation}\label{eq:sharp}
 c_t[\log(1/\eps)]^{-(s-t)}
 \le\omega_t^{\mathcal A}(\eps)
 \le C_t[\log(1/\eps)]^{-(s-t)}
 \quad (0<\eps<\eps_0).
\end{equation}
\end{theorem}

The lower bound replaces the threshold $\tfrac53(s-t)$ obtained above
from \cite{KRS} by $s-t$. By Corollary~\ref{cor:minimax}, the
worst-case error of the best reconstruction from data on $U$ with
$L^2$ noise of size $\eps$ is also of order $[\log(1/\eps)]^{-(s-t)}$.

We now turn to finitely many pairs, chosen before observation (preassigned). A
list $Z=(z_i)_{i=1}^m$ of length $\#Z=m$ consists of pairs
$z_i\in\Gamma^2\setminus\D$, which need not be distinct or belong to
$U$. For a data map $\mathcal A$, let $\mathcal A_Z(q)\in\mathbb F^m$
be the vector of the values at $z_1,\dots,z_m$ of $|G_q|-|\Phi|$,
with $\mathbb F=\R$, if $\mathcal A=\M_U$, and of $W_q$, with
$\mathbb F=\C$, if $\mathcal A=\mathcal C_U$. This vector does not
involve $U$. Let
$\norm{e}_m=(m^{-1}\sum_{i}|e_i|^2)^{1/2}$ for $e\in\mathbb F^m$.
For $0\le t<s$ and $\eps\ge0$, the worst-case error of the best
reconstruction from the list $Z$ is
\[
 \mathfrak R_t(Z,\eps)=
 \inf_{\mathcal R:\mathbb F^m\to H^t(\R^3;\R)}
 \sup_{q\in\K,\ \norm e_m\le\eps}
 \norm{\mathcal R(\mathcal A_Z(q)+e)-q}_{H^t},
\]
where the infimum is over all maps $\mathcal R$. Let
$R_t(m,\eps)=\inf_{\# Z=m}\mathfrak R_t(Z,\eps)$.

\begin{theorem}[Recovery from $m$ pairs]\label{th:rate}
Let $0\le t<s$. There exist constants $c_t,C_t>0$ and $L_t>1$,
depending only on $\Gamma,K_*,k,M,s,t$ and, in the case of $C_t$, on
a positive lower bound for $|U|$, such that for either data map, all
$m\ge1$ and all $\eps>0$ with $L=\log(1/\eps)\ge L_t$,
\[
 c_t\max\{L^{-(s-t)},m^{-(s-t)/3},[m^{1/4}(\log L)^2]^{-(s-t)}\}
 \le R_t(m,\eps)\le C_t\max\{L^{-(s-t)},m^{-(s-t)/4}\}.
\]
The upper bound holds for $\mathfrak R_t(Z,\eps)$ with one list $Z$ of
$m$ distinct pairs in $U$ for both data maps.
\end{theorem}

If $R_t(m,\eps)\le AL^{-(s-t)}$ for some fixed $A>0$, then the third
term of the lower bound gives
\begin{equation}\label{eq:necessary}
 m\ge (c_t/A)^{4/(s-t)}L^4/(\log L)^8 ,
\end{equation}
and conversely $\lceil L^4\rceil$ pairs give $R_t(m,\eps)\le
C_tL^{-(s-t)}$. For $m=\lceil L^\rho\rceil$ with fixed $\rho>0$ the
two bounds are of order $L^{-(s-t)\min\{1,\rho/4\}}$ up to the factor
$(\log L)^{2(s-t)}$.

For $0\le t<s$ define $\dot R_t(m,\eps)$ as $R_t(m,\eps)$ with the
same noise, using the first variations of $W_q$ and $|G_q|-|\Phi|$
at zero in the direction $q\in\K$. These are
$\dot W[q](x,y)=\int_{K_*}\Phi(x,z)q(z)\Phi(z,y)\dd z$ and
$\re(e^{-\ii k|x-y|}\dot W[q](x,y))$, respectively.
By Theorem~\ref{th:born}, for both linearized maps and all $m,L\ge1$,
\begin{equation}\label{eq:linrate}
 c_t\max\{L^{-(s-t)},m^{-(s-t)/3}\}
 \le\dot R_t(m,\eps)\le C_t\max\{L^{-(s-t)},m^{-(s-t)/3}\}.
\end{equation}
With continuous data on $U$, both linearized maps are injective on $\K$
and have the same error rate $L^{-(s-t)}$ as the nonlinear maps.
With $\lceil L^3\rceil$ pairs the linearized problem attains this rate,
whereas the nonlinear error is at least of order
$L^{-3(s-t)/4}(\log L)^{-2(s-t)}$ by Theorem~\ref{th:rate}.
See Corollary~\ref{cor:born} for the two measurement counts.

\begin{remark}
For the scattered field, the bounds in Theorem~\ref{th:rate} also hold
after optimization over lists of $m$ preassigned complex-valued real-linear
measurements of norm at most one on $C(\Gamma^2;\C)$ (Corollary~\ref{cor:preset}). For
either data map and fixed $A>0$, any list of point pairs attaining
error at most $AL^{-(s-t)}$ requires at least $c_AL^2/(\log L)^4$
distinct positions at each end for large $L$
(Corollary~\ref{cor:sources}).
\end{remark}

For Theorem~\ref{th:upper} we first bound
$\norm{W_1-W_2}_{L^\infty(\Gamma^2)}$ by a power of $\delta$
(Lemma~\ref{th:phase}). We control $|G_1|^2-|G_2|^2$ on a subset
of $U$ of positive measure away from the diagonal and propagate this
bound by analytic continuation. Near the diagonal the
known singularity of $\Phi$ separates $\re(W_1-W_2)$ from a bounded
term, and $\im(W_1-W_2)$ follows by a division, which is possible
because an energy flux identity bounds the imaginary part of the total
field at the source from below (Lemma~\ref{lem:sign}). The Fourier
coefficients of $q_1-q_2$ up to frequency $T$ are then estimated by
complex geometrical optics solutions \cite{Fad,SU}, following the
Fourier approach of \cite{Ha}; see also \cite[Lemma~3]{AS} and \cite{FS26,LST}. The data
term grows exponentially in $T$, whereas the remainders of these
solutions contribute a square sum of at most
$CT^{-2}\norm{q_1-q_2}_{L^2}^2$, with no factor counting the
coefficients, so that no power of the logarithm is lost when $T$ is
proportional to $\log(1/\delta)$. Theorem~\ref{th:lower} adapts
Mandache's construction to a real potential that oscillates $N$ times
around an axis and its negative.

The upper bound in Theorem~\ref{th:rate} uses a cubature formula
\cite{BT} with $O(p^4)$ nodes for the square of the difference of the
squared moduli on small patches away from the diagonal, where it is
approximated by polynomials of degree $p$ in the four coordinates of
$\Gamma^2$. The linearized data depend, up to an exponentially small
error, on $O(p^3)$ moments of $q$, a function of three variables. The first two lower bounds in Theorem~\ref{th:rate}
follow from Theorem~\ref{th:lower} and from a count of dimensions. The
third needs a construction only where it exceeds the first two by
arbitrarily large factors, and this is the main difficulty. There we
take $N$ small compared with $L$, so that the distance in
\eqref{eq:lo1} is large compared with $L^{-(s-t)}$ but \eqref{eq:lo2}
no longer guarantees that the two fields differ by at most $\eps$.
We surround the oscillating potential by two thin concentric shells.
The space of symmetric matrices on the harmonics of degree at most $l$
has dimension $D(D+1)/2$, where $D=(l+1)^2$. Once this dimension
is large compared with $2m$, we can choose a matrix direction
orthogonal to the variations due to changes in the coefficients of a
linear combination of the measurements. This accounts for the scale
$m^{1/4}$. We use this freedom to control the high angular orders
by varying the outer potential. We then fix that potential and vary
the inner one along a path joining the two configurations. It suffices
to keep the change in the listed observations below the noise level,
even when the measurements are dependent. Two extrapolations, one
on each shell, account for the factor $(\log L)^2$.

Section~\ref{sec:phase} recovers the scattered field.
Section~\ref{sec:cgo} proves Theorem~\ref{th:upper}.
Section~\ref{sec:lower} proves optimality (Theorem~\ref{th:lower}).
Section~\ref{sec:samples} gives the upper bound and the first two lower
bounds in Theorem~\ref{th:rate}. Section~\ref{sec:born} treats the linearization.
Section~\ref{sec:setup} develops the finite matrix model.
Finally, Section~\ref{sec:necessity} proves the third lower bound,
completing the proof of Theorem~\ref{th:rate} in Section~\ref{ss:finish}.

\section{Recovery of the scattered field}\label{sec:phase}
We prove that the modulus data on $U$ control the scattered field on
all of $\Gamma^2$. Let $G_j,W_j$ and $\delta$ be as in \eqref{eq:errors}.
\begin{lemma}\label{th:phase}
There exist $C>0$ and $0<\theta<1$ such that for every $q_1,q_2\in\K$,
\begin{equation}\label{eq:phase}
 \norm{W_1-W_2}_{L^\infty(\Gamma^2)}\le C\delta^\theta.
\end{equation}
\end{lemma}

\subsection{Analytic dependence on the endpoints}

Let $\mathcal O$ be a bounded open set containing $K_*$ compactly.
We allow the endpoints to vary on any compact set
$\mathcal E\subset\R^3\setminus\overline{\mathcal O}$. For the measurements we
take $\mathcal O\Subset\Omega_{\rm int}$ and $\mathcal E=\Gamma$. Section~\ref{sec:cgo}
adds a sphere enclosing $\Gamma$, and Section~\ref{sec:lower} uses
rotated copies of $\Gamma$.
When complex arguments are used, the dot product in a squared
distance is bilinear. The absolute value of a complex vector denotes
its Euclidean norm. Write
$\mathcal E_\eta=\{z\in\C^3:\operatorname{dist}(z,\mathcal E)<\eta\}$.

We first establish a uniform domain of analyticity for the class
in \eqref{eq:class}.
\begin{lemma}\label{lem:analytic}
For each $q\in\K$, \eqref{eq:green} has a unique outgoing solution for $y\in \mathcal E$.
There exist $\eta>0$ and $\Lambda_0<\infty$, independent of $q$, such that
$W_q$ extends holomorphically to $\mathcal E_\eta\times \mathcal E_\eta$ with modulus
bounded by $\Lambda_0$. The extension depends continuously on $q$ in the
supremum norm when $\K$ is given the $C^0$ topology. Moreover,
$G_q(x,y)=G_q(y,x)$ for distinct real endpoints in $\mathcal E$.
\end{lemma}

\begin{proof}
Let $V$ be the integral operator on $L^2(\mathcal O)$
with kernel $\Phi$, which is Hilbert--Schmidt since $|x-z|^{-2}$ is
locally integrable in three dimensions. Write $Q$ for multiplication
by $q$. Suppose that $v=VQv$ and extend $v$ to $\R^3$ by the same
volume potential. Then $v$ is outgoing, belongs to $H^2_{\rm loc}$
by interior elliptic regularity and solves the homogeneous equation.
Since $q$ is real, Green's formula on a large ball gives zero
imaginary flux through its boundary, and letting the radius tend to
infinity gives $k\int_S|v^\infty|^2=0$, where the far field is
normalized by $v(r\omega)=e^{\ii kr}v^\infty(\omega)/r+O(r^{-2})$.
By Rellich's lemma \cite[Lemma 2.12]{CK}, $v$ vanishes outside a
large ball. To prove that $v\equiv0$, choose $a$ with $\supp v\subset(-a,a)^3$
and, for $\tau>0$, put $w=e^{-\tau x_1}v$, so that
\[
 [\Delta+2\tau\partial_1+\tau^2+k^2]w=-qw .
\]
Since $w$ has compact support in the cube, we can expand it in the
orthogonal basis of exponentials with frequencies $(\pi/a)(n+e_1/2)$,
$n\in\Z^3$, where $e_1$ is the first coordinate vector, and no
boundary terms arise. The imaginary part of each multiplier has
modulus at least $\pi\tau/a$, so Parseval's identity gives
$(\pi\tau/a)\norm w_2\le\norm q_\infty\norm w_2$ and hence $v=0$
for large $\tau$. Applied to the difference of two solutions with
the same source, this gives uniqueness.

The Fredholm alternative now gives $(I-VQ)^{-1}$. The set $\K$ is
compact in $C^0(\R^3)$: by compact Sobolev embedding on a fixed
larger ball every sequence has a uniformly convergent subsequence,
whose limit is also a weak $H^s$ limit and so retains the support
and norm bound. Since $VQ$ depends continuously on $q$ in operator
norm for this topology, the inverses have uniformly bounded norms. For $y\in \mathcal E$ put $\phi_y=\Phi(\cdot,y)|_{\mathcal O}$. The
Lippmann--Schwinger equation yields
\begin{equation}\label{eq:vol}
 W_q(x,y)=\int_{\mathcal O}\Phi(x,z)
           [Q(I-VQ)^{-1}\phi_y](z)\dd z .
\end{equation}
The density $Q(I-VQ)^{-1}\phi_y$ belongs to $L^2(\mathcal O)$ and has
compact support in $\mathcal O$, so the volume potential is locally in
$H^2$ by elliptic regularity.
Adding $\Phi$ gives the required solution: on $\mathcal O$ the resulting
total field equals $(I-VQ)^{-1}\phi_y$, and applying $\Delta+k^2$
verifies the equation everywhere.

For $x=x_0+\zeta$, $x_0\in \mathcal E$, $\zeta\in\C^3$, and $z\in \mathcal O$ we have
\[
 \re\big((x-z)\cdot(x-z)\big)\ge
\operatorname{dist}(\mathcal E,\mathcal O)^2-2C_{\mathcal O}|\zeta|-|\zeta|^2,\qquad
 C_{\mathcal O}=\sup_{x_0\in \mathcal E,\,z\in \mathcal O}|x_0-z| .
\]
For $\eta$ small the right hand side is bounded below by a positive
constant whenever $|\zeta|<\eta$. The square root with positive real
part therefore defines the required branch of the free kernel.
The two free kernels in \eqref{eq:vol} are bounded holomorphic
$L^2(\mathcal O)$-valued functions of their respective endpoints, so
the bilinear integral in \eqref{eq:vol} gives joint holomorphy,
the asserted bound and continuity. Finally, since $V$ and $Q$ are
symmetric under the bilinear integral pairing, transposing
$Q(I-VQ)^{-1}$ gives $(I-QV)^{-1}Q=Q(I-VQ)^{-1}$, proving reciprocity.
\end{proof}

For real $x,y\in \Gamma$ and $r=|x-y|$ define
\begin{equation}\label{eq:ab}
 a_q(x,y)=\re W_q(x,y),\qquad
 b_q(x,y)=\frac{\sin(kr)}{4\pi r}+\im W_q(x,y).
\end{equation}
The sine quotient is an entire function of $r^2$ with limiting value
$k/(4\pi)$ on $\D$. The real and imaginary parts of $W$ extend as
$(W+W^\#)/2$ and $(W-W^\#)/(2\ii)$, where
$W^\#(x,y)=\overline{W(\bar x,\bar y)}$ is the conjugate reflection.
By Lemma~\ref{lem:analytic}, $a_q$ and $b_q$ therefore have bounded
holomorphic extensions to a common complex neighborhood, after
decreasing $\eta$ if necessary, and their derivatives near $\Gamma^2$
are bounded uniformly in $q$.

In Section~\ref{c:chart} we divide by $b_1+b_2$ near the diagonal,
so we need the sign of $b_q$ at the pole.
\begin{lemma}[Sign at the source]\label{lem:sign}
There is a constant $c_3>0$ such that $b_q(y,y)\ge c_3$ for all
$y\in \Gamma$ and $q\in\K$.
\end{lemma}

\begin{proof}
Fix $q,y$ and write $G=G_q(\cdot,y)$. Choose $R_\infty$ with
$\overline{\Omega_{\rm int}}\subset B_{R_\infty}$ and $\epsilon>0$ so
small that $\overline B_\epsilon(y)\subset B_{R_\infty}\setminus K_*$.
Green's identity for $G$ and $\bar G$ in
$B_{R_\infty}\setminus\overline B_\epsilon(y)$ shows that the imaginary
parts of $\int\bar G\partial_\nu G$ over the two boundary components
add up to zero. On the small sphere, where $\nu$ points toward $y$,
\eqref{eq:vol} and the expansion of the free kernel give
\[
 G=(4\pi\epsilon)^{-1}+a_q(y,y)+\ii b_q(y,y)+O(\epsilon),
 \qquad
 \partial_\nu G=(4\pi\epsilon^2)^{-1}+O(1),
\]
so the inner imaginary flux tends to $-b_q(y,y)$. On the large sphere
the radiation condition and the far-field expansion, normalized as in
the proof of Lemma~\ref{lem:analytic}, give
\begin{equation}\label{eq:flux}
 b_q(y,y)=k\int_S|G_q^\infty(\omega,y)|^2\dd S_\omega .
\end{equation}
If the integral vanished, Rellich's lemma and analytic continuation
would give $G=0$ in the connected set $\Omega_{\rm ext}$, which is
disjoint from $K_*$. This contradicts the pole at $y$, which is
approached from $\Omega_{\rm ext}$ along the outward normal. Strict positivity is uniform by the joint continuity in
Lemma~\ref{lem:analytic} and compactness of $\K\times \Gamma$.
\end{proof}

\subsection{Analytic propagation from a measurable set of pairs}

We need continuation estimates whose constants do not depend on the
potential or on $U$. The first is the two-constants theorem on a real
interval. Write
$J_\rho=\{z\in\C:\operatorname{dist}(z,J)<\rho\}$ for a real interval $J$.
\begin{lemma}\label{lem:prop}
Let $I_0$ be a nondegenerate closed subinterval of the interior of a
compact interval $J$, and let $\rho>0$. There are $C>0$ and
$\beta\in(0,1)$ depending only on $I_0,J,\rho$ such that every
holomorphic $f$ in $J_\rho$ with $|f|\le M_0$ there satisfies
\begin{equation}\label{eq:prop}
 \sup_J|f|\le C M_0^{1-\beta}(\sup_{I_0}|f|)^\beta .
\end{equation}
\end{lemma}

\begin{proof}
The case $M_0=0$ is immediate,
so by scaling suppose $M_0=1$ and put $\lambda=\sup_{I_0}|f|$. Let
$\omega$ be the harmonic measure of $I_0$ in $\Omega=J_\rho\setminus I_0$,
that is, the harmonic function in $\Omega$, continuous on
$\overline\Omega$, equal to one on $I_0$ and to zero on $\partial J_\rho$.
It exists since every boundary point of $\Omega$ is regular for the
Dirichlet problem, and by the strong maximum principle
$\beta=\min_J\omega$ lies in $(0,1)$. If $\lambda>0$, the function
$\log|f|-\omega\log\lambda$ is subharmonic in $\Omega$ and has
nonpositive boundary values, so $|f|\le\lambda^\omega$ in $\Omega$ by the
maximum principle, which gives \eqref{eq:prop} with $C=1$. If
$\lambda=0$, then $f\equiv0$.
\end{proof}

For propagation from a measurable set we use a local version of
the analytic smallness estimate in \cite[Theorem~4]{AEWZ}.

\begin{lemma}\label{lem:patch}
Put $X=\Gamma^2\setminus\D$ and $H=|G_1|^2-|G_2|^2$ on $X$.
Given $\mu>0$ and a compact set $E\subset X$, there are
$C_E,\beta_E>0$ such that for every measurable $U\subset X$
with $|U|\ge\mu$ and all $q_1,q_2\in\K$,
\[
 \sup_E |H|\le C_E\delta^{\beta_E}\qquad(0\le\delta\le1).
\]
\end{lemma}

\begin{proof}
The proof has two steps.

\textit{Step 1.} We obtain a power bound for $H$ on one of finitely many fixed cubes, uniformly in $U,q_1,q_2$.
Remove a diagonal neighborhood of product
measure less than $\mu/2$. Cover the compact remainder by finitely
many closed real analytic coordinate cubes in $X$, each with a
slightly larger chart. In these coordinates surface densities are
bounded above and below. Since the free kernel is regular off the
diagonal and the other terms are covered by Lemma~\ref{lem:analytic}
and conjugate reflection, the cubes can be chosen so small that for
each cube $\mathcal Q$ of diameter $h_Q$ and each $z\in \mathcal Q$,
$v\in\R^4$ with $|v|=1$, the function $f(w)=H(z+wv)$ in chart
notation is holomorphic and uniformly bounded for $|w|\le 4h_Q$.

Some cube meets $U$ in coordinate volume bounded below by a positive
constant depending only on this cover and $\mu$. On that intersection
$\norm H_{L^2}\le C\delta$ since both fields are bounded. By Chebyshev's
inequality a measurable subset $F$ of volume at least $c>0$ satisfies
$|H|\le C\delta$ pointwise, also when $\delta=0$ after discarding a
null set. Fix any $z\in \mathcal Q$. Polar integration about $z$, using
$r^3\le h_Q^3$, gives a direction $v$ for which
$\{r\in[0,h_Q]:z+rv\in F\}$ has length at least $\ell_0>0$ uniformly
in $z$. For each $m\ge1$ we choose greedily $m+1$ ordered points in
this set separated by at least $\ell_0/(4m)$, which is possible since
$m$ excluded intervals have total length at most $\ell_0/2$, and
interpolate $f$ at these points. At zero the Lagrange polynomial is
bounded by
\[
 C\delta (4mh_Q/\ell_0)^m\sum_{j=0}^m\frac1{j!(m-j)!}
 \le C\delta (8eh_Q/\ell_0)^m .
\]
By the residue formula on $|w|=4h_Q$, where every node is at distance
at least $3h_Q$ while all nodes lie within $h_Q$ of zero, the
interpolation error at zero is at most $C3^{-m-1}$. With
$\Lambda_1=8eh_Q/\ell_0$, take
$m=\max\{1,\lfloor\log(1/\delta)/\log(3\Lambda_1)\rfloor\}$ for $\delta>0$
and let $m\to\infty$ otherwise. Thus $\sup_{\mathcal Q}|H|\le C\delta^\alpha$
for some $\alpha>0$. The cube depends on $U$, but the cover is finite,
so $C$ and $\alpha$ do not.

\textit{Step 2.} We propagate the bound from this cube to $E$, allowing a smaller positive exponent.
In any sufficiently small real analytic coordinate box with closure
in $X$, the functions $H$ extend to a common complex product
neighborhood and are uniformly bounded there. This follows from
\eqref{eq:vol}, the free kernel away from the diagonal and conjugate
reflection. To pass from an interior subbox to the whole closed box,
apply Lemma~\ref{lem:prop} to each of the four coordinates in turn,
holding the other coordinates real. Each step keeps a positive
power of the preceding smallness bound.

Since $\Gamma$ is a connected surface, $X$ is path connected, and a
path from the initial box to any point of $E$ is covered by a finite chain of coordinate
boxes whose successive interiors overlap. Inside each overlap
choose a smaller closed box in the next chart. Propagation through
the chain bounds $H$ in a neighborhood of the destination. Since a
finite subcover of $E$ suffices, taking the smallest resulting
exponent proves the claim.
\end{proof}

\subsection{Phase recovery in one surface chart}\label{c:chart}
We prove Lemma~\ref{th:phase} in three steps. A signed chord length
along each curve in the chart allows us to separate the two parts
of the field before propagating the estimate to $\Gamma^2$.

\begin{proof}[Proof of Lemma~\ref{th:phase}]
Use the abbreviations $a_j=a_{q_j}$, $b_j=b_{q_j}$ and set
\[
 A=a_1-a_2,\qquad B=a_1^2-a_2^2+b_1^2-b_2^2.
\]
Since $G_j=\cos(kr)/(4\pi r)+a_j+\ii b_j$, we have
\begin{equation}\label{eq:H}
 H(x,y)=\frac{\cos(kr)}{2\pi r}A(x,y)+B(x,y),\qquad x\ne y .
\end{equation}
\par\noindent\textit{Step 1.} We parametrize pairs near the diagonal so that the chord length is the absolute value of a holomorphic function that changes sign at the source.
Choose an analytic chart $\chi$ from the planar disk
$\{p\in\R^2:|p|<3h\}$ to $\Gamma$. For $|p|\le h$ and $v\in\mathbb S^1$
put $y=\chi(p)$ and $x(u)=\chi(p+uv)$. Define
\[
 \Theta_{p,v}(u)=\int_0^1 d\chi(p+\vartheta uv)v\,\dd\vartheta,\qquad
 \sigma(u)=u\sqrt{\Theta_{p,v}(u)\cdot \Theta_{p,v}(u)}.
\]
Here $x(u)-y=u\Theta_{p,v}(u)$. At zero the expression under
the square root is $|d\chi(p)v|^2$, bounded below uniformly
by the immersion property and compactness. Choose $0<4\kappa<h$
so small that on a fixed complex neighborhood of $J=[-4\kappa,4\kappa]$
the chart extends holomorphically along every such line, the
radicand has positive real part bounded away from zero and the
endpoints lie in the neighborhood of Lemma~\ref{lem:analytic}.
These choices are uniform by compactness of the parameter set.
With the positive branch, $|x(u)-y|=|\sigma(u)|\asymp |u|$ for real
$u\in J$, and $\sigma(u)$ has the sign of $u$. By
Lemma~\ref{lem:sign} and the uniform derivative bounds for $b_q$
noted after \eqref{eq:ab}, we may decrease $\kappa$ so that on $J$
\[
 \cos(k\sigma(u))\ge 1/2,\qquad
 (b_1+b_2)(x(u),y)\ge c_3 .
\]

\textit{Step 2.} We show that $|W_1-W_2|(x(u),y)\le C\delta^\beta$ on $[\kappa,2\kappa]$, uniformly in $p,v$.
Evaluate $A,B$ at $(x(u),y)$ and put
\begin{equation}\label{eq:P}
 P_\pm(u)=\frac{\cos(k\sigma(u))}{2\pi}A\ \pm\ \sigma(u)B .
\end{equation}
Both functions are uniformly bounded and holomorphic on a common
complex neighborhood of $J$. By \eqref{eq:H}, with $r=|x(u)-y|$, $P_+=rH$ on
$I_0=[3\kappa,7\kappa/2]\Subset(0,4\kappa)$ and $P_-=rH$ on $-I_0$.
As $p$ and $v$ vary, the pairs with $u\in I_0\cup(-I_0)$ form a
compact subset of $X$.
Apply Lemma~\ref{lem:patch} there and Lemma~\ref{lem:prop}
to each function from its own interval. For some $\beta>0$,
\begin{equation}\label{eq:smallP}
 \sup_J (|P_+|+|P_-|)\le C\delta^\beta,\qquad 0\le\delta\le1.
\end{equation}
On $[\kappa,2\kappa]$ we have $\sigma\ge c\kappa>0$. Adding and subtracting
the two expressions in \eqref{eq:P} and using \eqref{eq:smallP}
gives $|A|+|B|\le C\delta^\beta$. Since
\[
 b_1-b_2=\frac{B-(a_1+a_2)A}{b_1+b_2},
\]
we obtain $|W_1-W_2|\le C\delta^\beta$ there from
$W_1-W_2=A+\ii(b_1-b_2)$.

\textit{Step 3.} We extend this estimate to $\Gamma^2$.
For $|p|<h$ and $\kappa<|p'-p|<2\kappa$, take $u=|p'-p|$ and
$v=(p'-p)/u$. Thus the bound holds on the pairs
$(\chi(p'),\chi(p))$ satisfying these strict inequalities.
Since both chart coordinates vary, these pairs form a nonempty
open subset of $\Gamma^2$. The difference $W_1-W_2$ is analytic
even on $\D$. Starting from a closed coordinate box with
nonempty interior in this open set, we propagate the bound
through a chain of boxes as in Step~2 of the proof of
Lemma~\ref{lem:patch}, now on the compact connected manifold $\Gamma^2$. This proves \eqref{eq:phase} with a
uniform positive exponent, which we may decrease to be below
one. For $\delta>1$ use Lemma~\ref{lem:analytic} directly.
\end{proof}

\section{Uniqueness and the upper stability bound}\label{sec:cgo}
By Lemma~\ref{th:phase} the modulus data control
$W_1-W_2$ on $\Gamma^2$. In this section we prove
Theorem~\ref{th:upper}: we transfer this bound to a sphere enclosing
$\Gamma$, use a bilinear identity on that sphere and sum the Fourier
errors of test solutions constructed on rotated boxes.

\subsection{Transfer to an enclosing sphere}\label{ss:transfer}

Fix $P_*>0$ so large that $\overline{\Omega_{\rm int}}\subset B_{P_*/2}$
and set $\Sigma=\partial B_{P_*}$. The sphere $\Sigma$ is auxiliary, and we put
\begin{equation}\label{c:errors}
 d=\norm{W_1-W_2}_{L^2(\Sigma^2)}.
\end{equation}
Let $F=W_1-W_2$ and apply Lemma~\ref{lem:analytic} with
$\mathcal E=\Gamma\cup\Sigma$. Since the sources in the volume
representation \eqref{eq:vol} are supported in $K_*$, for each
$y\in\Gamma\cup\Sigma$ the function $F(\cdot,y)$ solves the free
Helmholtz equation in $\Omega_{\rm ext}$, is continuous up to $\Gamma$
and satisfies the radiation condition. In particular there is no pole
at $y$, even when $y\in\Sigma$. Reciprocity gives the same properties
in the second variable.

By continuous dependence for the exterior Dirichlet problem
\cite[Theorem~3.11]{CK}, every such radiating solution $w$ satisfies
\[
  \norm{w}_{C(\Sigma)}\le C_{\Gamma,\Sigma,k}\norm{w}_{C(\Gamma)} ,
\]
since $\Gamma$ is smooth and $\Omega_{\rm ext}$ is connected. Applying it first
with $y\in\Gamma$ fixed and then with $x\in\Sigma$ fixed, we obtain
\begin{equation}\label{eq:transfer}
 d\le |\Sigma|\norm F_{C(\Sigma^2)}
 \le C\norm F_{C(\Sigma\times\Gamma)}
 \le C\norm F_{C(\Gamma^2)} .
\end{equation}

\subsection{A bilinear estimate on the auxiliary sphere}

We normalize the auxiliary sphere for the next three lemmas and
the proof of Lemma~\ref{prop:trunc}. With $x=P_* x'$ set
\[
 k'=P_*k,\qquad q'_j(x')=P_*^2 q_j(P_*x'),\qquad
 G'_j(x',y')=P_* G_j(P_*x',P_*y').
\]
Then \eqref{eq:green} holds for $G'_j$ with $k'$ and $q'_j$ in place of
$k$ and $q_j$, the scaled potentials are supported in $B_{1/2}$, their
Sobolev norms are equivalent to the original ones at each fixed order, and
\[
 d_S=\norm{W'_1-W'_2}_{L^2(S\times S)}=P_*^{-1}d,\quad
 \norm{q'_j}_{H^s}\le C(P_*,s)M,\quad
 \norm{q'_1-q'_2}_{L^2}=P_*^{1/2}\norm{q_1-q_2}_{L^2}.
\]
In the normalized coordinates we
suppress primes, use $M$ for the scaled a priori bound and
$\K$ for the scaled class. Take $\mathcal O=B_R$, $R=3/4$, and
$\mathcal E=S$ in
Lemma~\ref{lem:analytic}.

We record the near-field identity in a form that does not require
solvability of an interior Dirichlet problem. Related estimates are
given in \cite[Lemma~3.2]{HH} and \cite[Lemma~3.1]{HW}.

\begin{lemma}\label{lem:pair}
For $j=1,2$ let $u_j$ be an $H^2$ solution of
$(\Delta+k^2+q_j)u_j=0$ in a neighborhood of $\overline B_1$.
Then
\begin{equation}\label{eq:pair}
 \left|\int_{B_1}(q_1-q_2)u_1u_2\dd z\right|
 \le C_k d_S\,\norm{u_1}_{H^2(B_1)}\norm{u_2}_{H^2(B_1)} .
\end{equation}
\end{lemma}

\begin{proof}
First let $u$ be such a solution for $q$. The trace $g=u|_S$ is
smooth by interior regularity in the free collar. Let $w$ be the
outgoing solution of the exterior free Dirichlet problem with trace
$g$ \cite[Theorem 3.11]{CK}, and use the normal $\nu$ pointing out of $B_1$ for
both traces. We claim that
\begin{equation}\label{eq:fluxnorm}
 f=\partial_\nu u-\partial_\nu w,\qquad
 \norm{f}_{L^2(S)}\le C_k\norm{u}_{H^2(B_1)}.
\end{equation}
For the claim, the exterior map $g\mapsto\partial_\nu w$ acts on each
spherical harmonic of degree $l$ by multiplication by
$k(h_l^{(1)})'(k)/h_l^{(1)}(k)$, by separation of variables
and the radiation condition. Here $h_l^{(1)}$ is the outgoing
spherical Hankel function, which has no positive real zero by the
Wronskian of the two real spherical Bessel solutions.
The derivative recurrence gives the multiplier as
$l-kh_{l+1}^{(1)}(k)/h_l^{(1)}(k)$. By the fixed-argument large-order
asymptotic $h_l^{(1)}(k)\sim-\ii(2l-1)!!\,k^{-l-1}$
\cite[Sections 10.19, 10.47 and 10.51]{DLMF}, it is $O_k(1+l)$.
Thus the exterior map is bounded from $H^1(S)$ to $L^2(S)$ by
the spherical harmonic norm formula. The interior trace theorem
bounds $\norm{g}_{H^{3/2}(S)}$ and
$\norm{\partial_\nu u}_{H^{1/2}(S)}$ by $C\norm{u}_{H^2(B_1)}$,
and \eqref{eq:fluxnorm} follows.

Join $u$ inside the sphere to $w$ outside. The traces agree, and the
jump of the normal derivative from inside to outside is $-f$.
Integration by parts on the two sides shows that the resulting
outgoing field solves \eqref{eq:green} with right hand side
$-f\,\delta_S$, where $\delta_S$ is surface measure. Integrating
\eqref{eq:green} against $f(y)\dd S_y$ shows that the superposition
$\int_S G_q(\cdot,y)f(y)\dd S_y$ solves the same equation in the
sense of distributions. It is locally in $L^2$. Indeed, for any
bounded ball $B$ the free kernel belongs to $L^2(B\times S)$, since $|z-y|^{-2}$
is locally integrable in three dimensions, and the volume term in
\eqref{eq:vol} has the same integrability by the uniform $L^2(B_R)$
bound on its density and the Hilbert--Schmidt bound for the kernel
on $B\times B_R$. The difference of the two fields solves the
homogeneous equation, so local elliptic regularity and outgoing
uniqueness give
\begin{equation}\label{eq:source}
 u(z)=\int_S G_q(z,y) f(y)\dd S_y,\qquad z\in B_1.
\end{equation}

Next we derive the difference of the two near-field kernels using
only sources on $S$. On $L^2(B_R)$ let $V$ be the free volume
potential of Lemma~\ref{lem:analytic}, let $Q_j$ denote multiplication
by $q_j$, and put
\[
 A_j=(I-VQ_j)^{-1},\qquad \mathcal B_j=Q_j A_j,\qquad
 P=Q_1-Q_2,\qquad p=q_1-q_2 .
\]
Use the bilinear pairing
$[u,v]=\int_{B_R}u(z)v(z)\dd z$ and denote the transpose for this
pairing by $^\top$. Since $V$ and $Q_j$ are symmetric,
$A_j^\top=(I-Q_jV)^{-1}$. From
$(I-Q_jV)\mathcal B_j=\mathcal B_j(I-VQ_j)=Q_j$ we get
$(I-Q_1V)(\mathcal B_1-\mathcal B_2)(I-VQ_2)=Q_1(I-VQ_2)-(I-Q_1V)Q_2=P$,
and hence $\mathcal B_1-\mathcal B_2=A_1^\top P A_2$.

For $x,y\in S$ write $\phi_x=\Phi(\cdot,x)|_{B_R}$ and similarly
for $\phi_y$. By \eqref{eq:vol}, $W_j(x,y)=[\phi_x,\mathcal B_j\phi_y]$.
Hence
\begin{equation}\label{eq:res}
 \begin{aligned}
 (W_1-W_2)(x,y)
    &=[A_1\phi_x,P A_2\phi_y]\\
    &=\int_{B_R}(A_1\phi_x)(z)\,p(z)\,(A_2\phi_y)(z)\dd z .
 \end{aligned}
\end{equation}
The identity extends to $x=y$, since the maps
$x\mapsto A_j\phi_x=G_j(\cdot,x)|_{B_R}$ are continuous from $S$
to $L^2(B_R)$ by the separation of $S$ from $B_R$ and boundedness
of $A_j$. Write $f_j$ for the density in \eqref{eq:fluxnorm}
associated with $u_j$. After multiplying \eqref{eq:res}
by $f_1(x)f_2(y)$, we bound the integral of the absolute value
over $B_R\times S\times S$ by
\[
 \norm p_\infty
 \prod_{j=1}^2\left(\norm{f_j}_{L^1(S)}
                \sup_{x\in S}\norm{A_j\phi_x}_{L^2(B_R)}\right)<\infty .
\]
Since $\supp p\subset B_R$, we can integrate first in $x$ and $y$
by Fubini's theorem and apply \eqref{eq:source} twice to obtain
\[
 \int_{B_1}p u_1u_2\dd z=
 \int_{S\times S}(W_1-W_2)(x,y) f_1(x)f_2(y)\dd S_x\dd S_y .
\]
Cauchy--Schwarz
and \eqref{eq:fluxnorm} give \eqref{eq:pair}.
\end{proof}

\subsection{A uniform family of complex geometrical optics solutions}

Let $\mathcal Q_0=(-\pi,\pi)^3$. For $T\ge1$ and $\ell\in\Z^3$, $|\ell|\le T$,
choose orthogonal unit vectors $a,b$ perpendicular to $\ell$. If
$\ell=0$, take any orthonormal pair. With paired signs, put
\begin{equation}\label{eq:zeta}
 \zeta_{1,2}=-\frac{\ell}{2}
     \ \pm \sqrt{T^2+k^2-\frac{|\ell|^2}{4}}\,b\ \pm\ii T a .
\end{equation}
The square root is real, and orthogonality gives
\begin{equation}\label{eq:zetaid}
 \zeta_j\cdot\zeta_j=k^2,\qquad
 \zeta_1+\zeta_2=-\ell,\qquad
 |\zeta_j|^2=k^2+2T^2 .
\end{equation}

We need uniform bounds as the direction and the lattice point vary.
\begin{lemma}\label{lem:cgo}
There exist $T_0\ge1$ and $C$ such that for all $T\ge T_0$ and all
$\ell$ as above there are solutions
\begin{equation}\label{eq:cgo}
 u_j(x)=e^{\ii\zeta_j\cdot x}(1+r_j(x)),\qquad
 (\Delta+k^2+q_j)u_j=0
\end{equation}
in a rotated copy $\mathcal Q_a$ of $\mathcal Q_0$ containing $\overline B_1$, with
\begin{equation}\label{eq:cgoest}
 \norm{r_j}_{H^2(\mathcal Q_a)}\le C/T,\qquad
 \norm{u_j}_{H^2(B_1)}\le C(1+T)^2 e^T .
\end{equation}
The constants are uniform in the choice of the orthonormal pair
and in $q_1,q_2\in\K$.
\end{lemma}

\begin{proof}
Substitution of \eqref{eq:cgo} using \eqref{eq:zetaid} reduces the
problem to
\begin{equation}\label{eq:remainder}
 (-\Delta-2\ii\zeta_j\cdot\nabla)r_j=q_j(1+r_j).
\end{equation}
Following the Fourier approach of H\"ahner \cite{Ha}, we use a shifted
frequency lattice. Let $O$
be an orthogonal matrix with first column $a$, put
$\mathcal Q_a=O\mathcal Q_0$ and $\lambda_m=O(m+e_1/2)$, $m\in\Z^3$.
The functions $e^{\ii\lambda_m\cdot x}$ form an orthonormal basis of
$L^2(\mathcal Q_a)$ for normalized volume, as one sees by rotating the
standard basis and multiplying by $e^{\ii a\cdot x/2}$. Let $X_a$ be
the space of $v$ whose coefficients $v_m$ satisfy
\[
 \norm v_{X_a}^2=\sum_{m\in\Z^3}(1+|\lambda_m|^2)^2|v_m|^2<\infty .
\]
Termwise differentiation gives
$\norm v_{H^2(\mathcal Q_a)}\le C\norm v_{X_a}$. Conversely, if
$v\in H^2(\mathcal Q_a)$ is supported in $\overline B_1$, then
$e^{-\ii a\cdot x/2}v$, rotated back to $\mathcal Q_0$, vanishes near
all faces, and its periodic $H^2$ norm gives
$\norm v_{X_a}\le C\norm v_{H^2(\mathcal Q_a)}$. These constants do not
depend on $a$.

The conjugated operator in \eqref{eq:remainder} has symbol
$|\lambda_m|^2+2\zeta_j\cdot\lambda_m$, whose imaginary part has
modulus $2T|a\cdot\lambda_m|=2T|m_1+1/2|\ge T$. Division by the symbol
therefore defines $\mathcal S_j:X_a\to X_a$ with norm at most $T^{-1}$
and $(-\Delta-2\ii\zeta_j\cdot\nabla)\mathcal S_jv=v$ in $\mathcal Q_a$,
by passage to the limit from partial sums. Since $q_j$ is supported
in $\overline B_{1/2}$, the algebra property of $H^2(\mathcal Q_a)$,
with constants independent of rotations, and the reverse inequality
give, for $r,r'\in X_a$,
\[
 \norm{q_j(1+r)}_{X_a}\le CM(1+\norm r_{X_a}),\qquad
 \norm{q_j(r-r')}_{X_a}\le CM\norm{r-r'}_{X_a}.
\]
For $T\ge T_0$ with $CM/T_0\le1/2$, the map
$r\mapsto \mathcal S_j(q_j(1+r))$ is a contraction on $X_a$, and its
fixed point satisfies $\norm{r_j}_{X_a}\le2CM/T$, which gives the
first estimate of \eqref{eq:cgoest}. The second follows from
$|e^{\ii\zeta_j\cdot x}|\le e^T$ on $B_1$ and $|\zeta_j|\le C_k(1+T)$
by the product rule.
\end{proof}

\subsection{Summing the remainders over Fourier modes}\label{sec:sum}
The directions in \eqref{eq:zeta} vary with the Fourier mode.
To sum the errors, we estimate the corresponding remainders on
a common torus.

Identify $\T^3=\R^3/(2\pi\Z)^3$ with the fixed box $\mathcal Q_0$ and use
normalized measure $\dd\mu=(2\pi)^{-3}\dd x$. Write
\[
 \widehat f(m)=\int_{\mathcal Q_0}f(x)e^{-\ii m\cdot x}\dd\mu(x),
 \qquad
 \norm f_{H^\alpha(\T^3)}^2
   =\sum_{m\in\Z^3}\av m^{2\alpha}|\widehat f(m)|^2,\qquad
 \av m=(1+|m|^2)^{1/2}.
\]
\begin{lemma}\label{lem:sum}
Let $E\subset\Z^3$, $\alpha>3/2$ and $R_\ell\in H^\alpha(\T^3)$
for $\ell\in E$. If $\sup_{\ell\in E}\norm{R_\ell}_{H^\alpha(\T^3)}
\le \Lambda$, then for every $p\in L^2(\T^3)$,
\begin{equation}\label{eq:sum}
 \sum_{\ell\in E}|\widehat{pR_\ell}(\ell)|^2
 \le \Lambda^2\left(\sum_{m\in\Z^3}\av m^{-2\alpha}\right)
           \norm p_{L^2(\T^3)}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Use the duality between $H^{-\alpha}$ and $H^\alpha$ on the fixed
torus. Conjugation preserves the latter norm, so the bilinear
pairing satisfies
\begin{align*}
 |\widehat{pR_\ell}(\ell)|^2
 &=\left|\int_{\mathcal Q_0}p(x)e^{-\ii\ell\cdot x}R_\ell(x)\dd\mu(x)\right|^2\\
 &\le \Lambda^2\norm{p\,e^{-\ii\ell\cdot x}}_{H^{-\alpha}(\T^3)}^2
 =\Lambda^2\sum_{m\in\Z^3}\av m^{-2\alpha}|\widehat p(m+\ell)|^2.
\end{align*}
Sum this inequality over $\ell\in E$ and interchange the nonnegative
sums. For each $m$ the inner sum is bounded by the full sum of
$|\widehat p(n)|^2$ over $n\in\Z^3$ since $\ell\mapsto m+\ell$
is injective. By Parseval this is $\norm p_{L^2(\T^3)}^2$.
The remaining series converges because $2\alpha>3$.
\end{proof}

\subsection{Data term versus Fourier tail}

In the original variables, with $d$ as in \eqref{c:errors}, the
factor multiplying the data error grows exponentially with the cutoff $T$, while the Fourier
tail of $q_1-q_2$ contributes at most $CMT^{-s}$.
\begin{lemma}\label{prop:trunc}
There exist constants $C,C_1,T_1>0$ such that for every $T\ge T_1$
and $q_1,q_2\in\K$,
\begin{equation}\label{eq:trunc}
 \norm{q_1-q_2}_{L^2(\R^3)}
 \le C e^{C_1T}d+CM T^{-s}.
\end{equation}
\end{lemma}

\begin{proof}
In the normalized coordinates above, regard $p=q_1-q_2$ as a periodic function on $\mathcal Q_0$.
Its support in the interior gives
$\norm p_{H^s(\T^3)}\le C_s\norm p_{H^s(\R^3)}\le 2C_sM$
by the integer-order derivative characterization and Parseval.
Fix $\chi\in C_c^\infty(B_1)$ equal to one in a neighborhood of
$\overline B_{1/2}$. For each $\ell\in E_T=\{\ell\in\Z^3:|\ell|\le T\}$
apply Lemma~\ref{lem:cgo}, writing $r_{j,\ell}$ for the corresponding
remainders, and define
\begin{equation}\label{eq:cut}
 R_\ell=\chi(r_{1,\ell}+r_{2,\ell}+r_{1,\ell}r_{2,\ell})
\end{equation}
on $B_1$, extended by zero to $\mathcal Q_0$. All the rotated boxes contain $B_1$. Since $\chi$ vanishes near
$\partial B_1$, the $H^2$ algebra estimate on $B_1$ and
\eqref{eq:cgoest} imply
\begin{equation}\label{eq:R}
 \sup_{\ell\in E_T}\norm{R_\ell}_{H^2(\T^3)}\le C/T .
\end{equation}

By \eqref{eq:cut}, on $\supp p$ the product of the two solutions equals
$e^{-\ii\ell\cdot x}(1+R_\ell(x))$. By \eqref{eq:pair},
\begin{equation}\label{eq:coeff}
 \left|\widehat p(\ell)+\widehat{pR_\ell}(\ell)\right|
 = (2\pi)^{-3}\left|\int_{B_1}p u_1u_2\dd x\right|
 \le C(1+T)^4 e^{2T}d_S .
\end{equation}
We take the $\ell^2(E_T)$ norm of \eqref{eq:coeff}. Since $E_T$
has at most $(2T+1)^3$ points, the data term acquires a polynomial
factor, which we absorb into $Ce^{C_1T}$. The remainder term
acquires no such factor: by Lemma~\ref{lem:sum} with $\alpha=2$ and
\eqref{eq:R}, the remainders contribute at most
$CT^{-1}\norm p_{L^2(\T^3)}$ in $\ell^2(E_T)$, and hence
\[
 \left(\sum_{\ell\in E_T}|\widehat p(\ell)|^2\right)^{1/2}
 \le Ce^{C_1T}d_S+\frac CT\norm p_{L^2(\T^3)}.
\]
Since $p\in H^s$, the modes with $|\ell|>T$ contribute
\[
 \left(\sum_{|\ell|>T}|\widehat p(\ell)|^2\right)^{1/2}
 \le T^{-s}\norm p_{H^s(\T^3)}\le C M T^{-s}.
\]
Adding the two bounds and taking $T\ge T_1$, where $T_1\ge T_0$ and
$C/T_1\le 1/2$, we absorb the term $(C/T)\norm p_{L^2(\T^3)}$ into the
left-hand side. As $\norm p_{L^2(\R^3)}=(2\pi)^{3/2}\norm p_{L^2(\T^3)}$,
this is \eqref{eq:trunc} in the scaled variables with $d_S$ in place
of $d$, and $d_S=P_*^{-1}d$ together with the fixed norm equivalences
returns it to the original variables, which we use from now on.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
Write $p=q_1-q_2$. By Lemma~\ref{th:phase} and
\eqref{eq:transfer}, $d\le C\delta^\theta$. If $\delta=0$, then $d=0$,
and letting $T\to\infty$ in \eqref{eq:trunc} gives $p=0$, which is the
uniqueness assertion. For sufficiently small $\delta$ set
\[
 T=\frac{\theta}{2C_1}\log(1/\delta)\ge T_1 .
\]
The first term of \eqref{eq:trunc} in Lemma~\ref{prop:trunc} is bounded by $C\delta^{\theta/2}$
and the second by $C[\log(1/\delta)]^{-s}$. Since
$z^s e^{-\theta z/2}$ is bounded for $z\ge1$, we obtain
$\norm p_{L^2}\le C[\log(3+\delta^{-1})]^{-s}$ in this range.
For larger $\delta$ increase $C$ using $\norm p_{L^2}\le 2M$.
Finally, H\"older's inequality applied to the full-space Fourier
integral gives
\[
 \norm p_{H^t}\le
 \norm p_{L^2}^{1-t/s}\norm p_{H^s}^{t/s}
  \le C_t[\log(3+\delta^{-1})]^{-(s-t)} ,
\]
which gives \eqref{eq:up} and completes the proof of Theorem~\ref{th:upper}.
\end{proof}

\section{Optimality of the logarithmic rate}\label{sec:lower}

We prove Theorem~\ref{th:lower} using a single ball in the support
region. For the
constructions in Sections~\ref{sec:lower}--\ref{sec:necessity}
choose the origin in $\operatorname{int} K_*$ and fix $r_0>0$
with $\overline B_{2r_0}\subset\operatorname{int} K_*$.
We translate the observation surface along with the support, which
preserves the Sobolev norms, the free kernel and the radiation
condition.

We use rotations about the third coordinate axis. Let $O_\alpha$
denote rotation through angle $\alpha$, and write
$x=(\rho\cos\varphi,\rho\sin\varphi,z)$ in cylindrical coordinates.
Fix a nonzero real profile $\psi_0\in C_c^\infty(\Pi_0)$, where
$\Pi_0=\{(\rho,z):\rho>0,\ \rho^2+z^2<1\}$. Fix also
$\chi_0\in C_c^\infty(\Pi_0)$ equal to one on $\supp\psi_0$,
extend both profiles by zero outside $\Pi_0$,
and use the rescaled functions
\[
 \psi(\rho,z)=\psi_0(\rho/r_0,z/r_0),\qquad
 \chi_1(\rho,z)=\chi_0(\rho/r_0,z/r_0).
\]
For $N\in\{1,2,\ldots\}$ set
\begin{equation}\label{eq:examples}
 q_N^\pm(x)=\pm\gamma N^{-s}\psi(\rho,z)\cos(N\varphi)
\end{equation}
with a fixed $\gamma>0$ to be chosen. The functions vanish in a
neighborhood of the axis, so they extend smoothly to $\R^3$.

\subsection{Size of the perturbations}

\begin{lemma}\label{lem:size}
For a sufficiently small fixed $\gamma>0$, the functions
\eqref{eq:examples} belong to $\K$ for all $N$. For every
$0\le t\le s$ they obey \eqref{eq:lo1}.
\end{lemma}

\begin{proof}
The Cartesian derivatives in the first two variables are
\[
 \partial_{x_1}=\cos\varphi\,\partial_\rho
              -\rho^{-1}\sin\varphi\,\partial_\varphi,\qquad
 \partial_{x_2}=\sin\varphi\,\partial_\rho
              +\rho^{-1}\cos\varphi\,\partial_\varphi .
\]
On the support of $\psi$ all coefficients and their derivatives
through order $s$ are bounded, and each angular derivative of the
cosine costs a factor $N$. It follows that
$\norm{q_N^\pm}_{H^s}\le C_{s,\psi}\gamma$ for $N\ge1$.
For the sequence in Theorem~\ref{th:lower} we fix
$\gamma=M/C_{s,\psi}$, which gives $q_N^\pm\in\K$.

To treat noninteger $t$, use the cutoff $\chi_1$ fixed above and define
\[
 (\mathcal P f)(\rho,z,\varphi)
     =\chi_1(\rho,z) f(\rho\cos\varphi,\rho\sin\varphi,z).
\]
Use the space $Y_t=L^2((0,\infty)\times\R,\dd\rho\dd z;
H^t(\R/2\pi\Z))$, with normalized angular measure. At $t=0$
the map $\mathcal P:H^t(\R^3)\to Y_t$ is bounded because $\rho$
is bounded above and away from zero on the support of the cutoff.
At $t=s$ use
$\partial_\varphi=-x_2\partial_{x_1}+x_1\partial_{x_2}$
and its powers through order $s$. The coefficients are bounded on
the support, so the same map is bounded at this endpoint as well.
The Fourier transform in $\R^3$ and the Fourier series in $\varphi$
identify the two interpolation scales with weighted $L^2$ spaces,
with weights the powers of $1+|\xi|^2$ and $1+j^2$. The weighted
$L^2$ interpolation formula therefore gives the intermediate spaces, and
interpolation of the two operator bounds gives
\begin{equation}\label{eq:ang}
 \norm{\mathcal P f}_{Y_t}\le C_t\norm f_{H^t(\R^3)}
       \qquad(0\le t\le s).
\end{equation}

For $p_N=q_N^+-q_N^-$, the only angular Fourier coefficients of
$\mathcal P p_N$ are $\gamma N^{-s}\psi$ at $N$ and $-N$.
Consequently
\[
 \norm{\mathcal P p_N}_{Y_t}
   =\sqrt{2}\,\gamma N^{-s}(1+N^2)^{t/2}
                       \norm\psi_{L^2(\dd\rho\dd z)} .
\]
Applying \eqref{eq:ang} to $p_N$ proves \eqref{eq:lo1}.
\end{proof}

\subsection{Cancellation in the scattered field}

We rotate the endpoints in free space to estimate the difference
of the scattered fields. The rotated points may lie off $\Gamma$.
\begin{lemma}\label{lem:rotation}
For the potentials in Lemma~\ref{lem:size} there exist $b,C>0$,
independent of $N$, such that \eqref{eq:lo2} holds.
\end{lemma}

\begin{proof}
For this construction all potentials are supported in
$\overline B_{r_0}$. We apply Lemma~\ref{lem:analytic}
with this smaller support region, with $\mathcal O=B_{3r_0/2}$ and
\[
 \mathcal E=\{O_\alpha x:x\in\Gamma,\ 0\le\alpha\le2\pi\}.
\]
This compact set is separated from $\overline{\mathcal O}$ since rotation
preserves the distance to the origin.
For real $\alpha$, the rotated total field solves the equation with
coefficient $q\circ O_\alpha$ and source at $y$, since the Laplacian,
the radiation condition and the point mass are invariant under
rotations. Outgoing uniqueness identifies the fields, and as the free
kernels agree,
\begin{equation}\label{eq:rot}
 W_q(O_\alpha x,O_\alpha y)=W_{q\circ O_\alpha}(x,y),
\end{equation}
first for $x\ne y$ and then for $x=y$ by continuity of the scattered
fields.

Fix $x,y\in\Gamma$ and put
\[
 F_N(\alpha)=W_{q_N^+}(O_\alpha x,O_\alpha y),\qquad
 g_N(\alpha)=F_N(\alpha)-F_N(\alpha+\pi/N).
\]
By \eqref{eq:examples},
$q_N^+\circ O_{2\pi/N}=q_N^+$ and
$q_N^+\circ O_{\pi/N}=q_N^-$. Thus \eqref{eq:rot} implies
\begin{equation}\label{eq:odd}
 g_N(0)=(W_{q_N^+}-W_{q_N^-})(x,y),\qquad
 g_N(\alpha+\pi/N)=-g_N(\alpha).
\end{equation}
The function $g_N$ is $2\pi$-periodic. Let
$d_j=(2\pi)^{-1}\int_0^{2\pi}g_N(u)e^{-\ii ju}\dd u$ be its Fourier
coefficients.
Translation in \eqref{eq:odd} gives
$(1+e^{\ii j\pi/N})d_j=0$. Hence
\begin{equation}\label{eq:modes}
 d_j=0\quad\text{unless}\quad j=(2m+1)N,\quad m\in\Z .
\end{equation}

The entries of $O_\alpha$ are entire functions of $\alpha$ and
$\sup_{x\in\Gamma}|O_{u+\ii v}x-O_ux|\le C|v|$ for $|v|\le1$ and
$u\in\R$. Lemma~\ref{lem:analytic}, applied to the real potentials
$q_N^+$ with complex endpoints, therefore gives a fixed $b>0$
such that all $g_N$ are holomorphic in a neighborhood of the strip
$|\im\alpha|\le b$ and bounded there by $2\Lambda_0$. The identity
$O_{\alpha+2\pi}=O_\alpha$ holds for complex $\alpha$, so $g_N$
is $2\pi$-periodic throughout this strip.

For $j>0$ move the contour to $[0,2\pi]-\ii b$, and for $j<0$
move it to $[0,2\pi]+\ii b$. The vertical integrals cancel by
periodicity and $|d_j|\le2\Lambda_0 e^{-b|j|}$. The Fourier series is
absolutely convergent, so \eqref{eq:modes} yields
\[
 |g_N(0)|\le 4\Lambda_0\sum_{m=0}^\infty e^{-b(2m+1)N}
       =\frac{4\Lambda_0 e^{-bN}}{1-e^{-2bN}}
       \le \frac{4\Lambda_0}{1-e^{-2b}}e^{-bN}.
\]
The constants are independent of $x,y$. Together with
\eqref{eq:odd} this proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Choose $\gamma$ as in Lemma~\ref{lem:size}. That lemma gives the
claimed support, regularity and separation, and
Lemma~\ref{lem:rotation} gives \eqref{eq:lo2} for the same sequence.
For the modulus, the reverse triangle inequality gives, for any pair
of potentials,
\begin{equation}\label{eq:compare}
 \norm{\M_U(q_1)-\M_U(q_2)}_{L^2(U)}
 \le \norm{\mathcal C_U(q_1)-\mathcal C_U(q_2)}_{L^2(U)} .
\end{equation}
Theorem~\ref{th:upper} therefore gives the upper estimate in
\eqref{eq:sharp} for both maps. By \eqref{eq:lo2} and
\eqref{eq:compare} the distance of the two data in either norm is
at most $C_5e^{-bN}$ for a constant $C_5\ge1$.
For each sufficiently small $\eps>0$ choose
\[
 N=\left\lceil b^{-1}\log(C_5/\eps)\right\rceil .
\]
Then the data distance is at most $\eps$ and
$1\le N\le C'\log(1/\eps)$. The definition \eqref{eq:mod} and
\eqref{eq:lo1} imply
$\omega_t^{\mathcal A}(\eps)\ge cN^{-(s-t)}
 \ge c_t[\log(1/\eps)]^{-(s-t)}$.
This completes the proof of Theorem~\ref{th:lower}.
\end{proof}

\begin{remark}
At $t=s$ the same examples have an $H^s$ separation bounded away
from zero. For either data map $\mathcal A$, the inverse from
$\mathcal A(\K)$ with the $L^2(U)$ metric to $\K$ with the $H^s$
metric therefore fails to be uniformly continuous.
\end{remark}

\section{Reconstruction error and finite sampling}\label{sec:samples}

In this section we prove the upper bound and the first two lower
bounds of Theorem~\ref{th:rate}, which form
Lemma~\ref{th:sample}. We first treat noisy data on all of $U$,
whose worst-case error is governed by the modulus of continuity
\eqref{eq:mod}. Let $\mathcal Y=L^2(U;\R)$ for $\M_U$ and $\mathcal Y=L^2(U;\C)$ for $\mathcal C_U$.
For a noise level $\eps>0$ consider
\[
 \mathfrak R_t(\eps)=
 \inf_{\mathcal R:\mathcal Y\to H^t(\R^3;\R)}
 \ \sup_{\substack{q\in\K,\ e\in \mathcal Y\\\norm e_{\mathcal Y}\le\eps}}
       \norm{\mathcal R(\mathcal A(q)+e)-q}_{H^t}.
\]

The following comparison is a standard fact of optimal recovery.
\begin{corollary}\label{cor:minimax}
For $0\le t<s$ and either data map,
\[
 \tfrac12\omega_t^{\mathcal A}(2\eps)
 \le\mathfrak R_t(\eps)\le\omega_t^{\mathcal A}(2\eps).
\]
In particular $\mathfrak R_t(\eps)$ is of order
$[\log(1/\eps)]^{-(s-t)}$ as $\eps\downarrow0$.
\end{corollary}

\begin{proof}
The upper bound is attained by the minimum-residual rule $y\mapsto q_y$,
where $q_y$ minimizes $\norm{\mathcal A(v)-y}_{\mathcal Y}$ over
$v\in\K$ and exists by compactness in $C^0$, Lemma~\ref{lem:analytic}
and \eqref{eq:compare}. Its error is at most
$\norm{q_y-q}_{H^t}\le\omega_t^{\mathcal A}(2\eps)$, because
$\norm{\mathcal A(q_y)-\mathcal A(q)}_{\mathcal Y}\le
\norm{\mathcal A(q_y)-y}_{\mathcal Y}+\norm{y-\mathcal A(q)}_{\mathcal Y}\le2\eps$.
For the lower bound, the midpoint of two data at distance at most
$2\eps$ is an admissible observation for both potentials, so every
rule errs for one of them by at least half the $H^t$ distance of the
two potentials. Theorem~\ref{th:lower} gives the order.
\end{proof}

The next lemma bounds the worst-case error $\mathfrak R_t(Z,\eps)$
of the best reconstruction from a list $Z$ of $m$ pairs.
Here $L_\eps=\log(1/\eps)$ for $\eps>0$, $L_0=\infty$ and
$\infty^{-a}=0$ for $a>0$.

\begin{lemma}\label{th:sample}
For $0\le t<s$, $0\le\eps\le e^{-1}$ and either data map,
\[
 c_t\max\{m^{-(s-t)/3},L_\eps^{-(s-t)}\}
 \le \inf_{Z:\,\#Z=m}\mathfrak R_t(Z,\eps)
 \le C_t\max\{m^{-(s-t)/4},L_\eps^{-(s-t)}\}.
\]
The lower bound holds for every list of $m$ pairs in
$\Gamma^2\setminus\D$. The upper bound holds with the infimum
restricted to lists of $m$ distinct pairs in $U$, and the same lists
work for both maps. If $U$ contains an open patch and $m=p^4$, such a
list can be formed by all pairs of $p^2$ source positions and $p^2$
receiver positions, with an upper bound constant that may also depend
on the chosen patch.
\end{lemma}

\begin{proof}
The proof has three steps.
\textit{Step 1.} We construct a list of $m$ distinct pairs in $U$ giving the upper bound for both maps.
We take one of the coordinate cubes $\mathcal Q$
from Step~1 of the proof of Lemma~\ref{lem:patch} that contains, by
inner regularity, a compact subset $K_U$ of $U$ of uniformly positive
measure. Let $\nu$ be the probability measure obtained by restricting
product surface measure to $K_U$ and normalizing, and identify points
with their coordinates. For $H=|G_1|^2-|G_2|^2$, the function $H^2$
admits a polynomial approximation of total degree at most $p$ on the
cube with uniform error $C4^{-p}$. Indeed, along each real unit direction it
is holomorphic on the disk of radius $4h_Q$ about the center of the
cube, and the first $p+1$ terms of these Taylor expansions are
restrictions of a single multivariate Taylor polynomial.

By Tchakaloff's theorem \cite[Theorem~2]{BT} there exist
$J\le\binom{p+4}{4}$ nodes $z_j^*$ in $\supp\nu\subset K_U$ and
positive weights $w_j$ summing to one that integrate all such
polynomials exactly. Thus
\[
 \int H^2\dd\nu\le \sum_{j=1}^J w_j H(z_j^*)^2+C4^{-p}.
\]
For large $m$ choose the largest $p$ with $2\binom{p+4}{4}\le m$, so
that $p\asymp m^{1/4}$. For each node we select $\lceil mw_j/2\rceil$
distinct points of $K_U$ within distance $4^{-p}$ of it, avoiding all
previously selected points. This is possible because every such
neighborhood has positive measure and $\nu$ has no atoms. At most
$m/2+J\le m$ points are used, and we fill the remaining slots
arbitrarily in $K_U$ without repetitions. Uniform first derivative
bounds for $H^2$ then yield
\[
 \int H^2\dd\nu\le \frac{2}{m}\sum_{i=1}^m H(z_i)^2+C4^{-p}.
\]
If the sampled data distance is at most $2\eps$, boundedness of the
fields on the cube and the reverse triangle inequality give
$\norm H_{L^2(K_U)}\le C(\eps+2^{-p})$ for either map. In the proof
of Lemma~\ref{lem:patch}, the set $U$ entered only through an $L^2$
bound for $H$ on a set of measure bounded below in one cube.
Repeating that proof from the Chebyshev step onwards, with $K_U$ in
place of $U\cap\mathcal Q$, and then the proof of
Lemma~\ref{th:phase} gives $\norm{W_1-W_2}_{C(\Gamma^2)}\le C(\eps+2^{-p})^\theta$ for
some $\theta>0$. By \eqref{eq:transfer} the same bound holds for
$d$. In \eqref{eq:trunc} choose $T$ a sufficiently small fixed
multiple of $\min\{L_\eps,p\}$ and interpolate as in the proof of
Theorem~\ref{th:upper}. If this minimum or $m$ is bounded, use the
prior bound instead. The minimum-residual rule from the proof of
Corollary~\ref{cor:minimax} then gives the upper estimate.

\textit{Step 2.} If $U$ contains an open patch and $m=p^4$, we obtain the same rate with all pairs of $p^2$ sources and $p^2$ receivers.
For the product list take a small product of four coordinate
intervals in an open patch, using two coordinates at each endpoint.
After affine rescaling to $[-1,1]^4$, use the tensor grid with
coordinates $\cos((2j-1)\pi/(2p))$, $1\le j\le p$.
Equal weights integrate the product probability measure with
one-dimensional density $1/(\pi\sqrt{1-u^2})$ exactly for degrees
at most $2p-1$ in each variable, since the discrete and integral
averages of $\cos(l\arccos u)$ vanish for $1\le l<2p$ by cosine
summation. This density dominates a positive constant. Applying
the polynomial estimate above with degree $p$ therefore bounds the
ordinary integral of $H^2$ on the box by the grid mean times a
constant plus $C4^{-p}$. The same proof applies, with constants
now depending on the chosen patch.

\textit{Step 3.} Both lower bounds hold for every list of $m$ pairs in $\Gamma^2\setminus\D$.
For the noise lower bound, \eqref{eq:lo2} controls the root mean
square distance on every list. Choose $N$ of order $L_\eps$ so
that this distance is at most $2\eps$ for $\eps>0$ and use the
midpoint argument from the proof of Corollary~\ref{cor:minimax}
with \eqref{eq:lo1}.

For the other lower bound subdivide a fixed cube
inside $B_{r_0}$ into $\lceil (2m+1)^{1/3}\rceil^3$ equal subcubes of
side $h\asymp m^{-1/3}$. In $2m+1$ of them place translated copies
$\psi_j$ of the same real nonzero smooth bump compactly supported
in the unit cube, scaled to side $h$ and normalized in $L^2$.
For $a\in S^{2m}\subset\R^{2m+1}$ let
\[
 v_a=\gamma h^s\sum_{j=1}^{2m+1}a_j\psi_j .
\]
Disjoint supports and integer derivative scaling give
$c\gamma\le\norm{v_a}_{H^s}\le C\gamma$ and
$\norm{v_a}_{H^{2s}}\le C\gamma h^{-s}$, uniformly in $a,m$.
Choose $\gamma>0$ fixed so that $v_a\in\K$. Interpolating $H^s$
between $H^t$ and $H^{2s}$ gives
$\norm{v_a}_{H^t}\ge c_t\gamma h^{s-t}$.
For any fixed list the sampled map of $a$ is continuous by
Lemma~\ref{lem:analytic} and takes values in $\R^{2m}$, padding
real observations with zeros. By the Borsuk--Ulam theorem two
antipodes have identical data. Since $v_{-a}=-v_a$, even at zero
noise the worst-case error is at least $c_t\gamma h^{s-t}$.
This completes the proof of Lemma~\ref{th:sample}.
\end{proof}

\section{Comparison with the linearized problem}\label{sec:born}

We prove \eqref{eq:linrate} for the two linearizations at zero.
The number of pairs needed to match the continuous-data rate drops
from the fourth power of $L$, up to logarithmic factors, to the third.

For $q\in L^2(K_*;\R)$ and $x,y\in\R^3\setminus K_*$ define
\begin{equation}\label{eq:born}
 \dot W[q](x,y)=\int_{K_*}\Phi(x,z)q(z)\Phi(z,y)\dd z,\qquad
 \dot M[q](x,y)=\re\big(e^{-\ii k|x-y|}\,\dot W[q](x,y)\big).
\end{equation}
Both are continuous on $\Gamma^2$. For directions $q\in\K$ they
give the first variations of the two data maps at zero, after
restriction to $U$. Indeed, writing
$\tau Q(I-\tau VQ)^{-1}=\tau Q+\tau^2QVQ(I-\tau VQ)^{-1}$ in
\eqref{eq:vol} gives $W_{\tau q}=\tau\dot W[q]+O(\tau^2)$ uniformly on
$\Gamma^2$ for $q\in\K$ as $\tau\to0$. Since
$0\le|z+w|-|z|-\re(\bar zw)/|z|\le|w|^2/(2|z|)$ for $z\ne0$,
$\bar\Phi/|\Phi|=e^{-\ii k|x-y|}$ and
$|\Phi|\ge(4\pi\operatorname{diam}\Gamma)^{-1}$ on $\Gamma^2\setminus\D$,
we also obtain $|G_{\tau q}|-|\Phi|=\tau\dot M[q]+O(\tau^2)$ uniformly on
$\Gamma^2\setminus\D$. The first variation of the squared modulus
$|G_q|^2-|\Phi|^2$ is $2|\Phi|\dot M[q]$, in agreement with
\cite[Section~3.1, (7) and (8)]{SY} for a point source.

We write
$\dot{\mathcal C}_U(q)=\dot W[q]|_U$ and $\dot\M_U(q)=\dot M[q]|_U$,
and define $\mathcal A_Z$, $\mathfrak R_t(Z,\eps)$ and
$\mathfrak R_t(\eps)$ for these two maps as in
Sections~\ref{sec:intro} and~\ref{sec:samples}, with $\mathbb F=\C$
for $\dot{\mathcal C}_U$ and $\mathbb F=\R$ for $\dot\M_U$.
As before, $L_\eps=\log(1/\eps)$ for $\eps>0$ and $L_0=\infty$.
For fixed $\mu>0$, all
constants below depend only on $\Gamma,K_*,k,M,s,t,\mu$ and not on $U$.

\begin{theorem}[Linearized data]\label{th:born}
Let $0\le t<s$ and let $\mathcal A$ be $\dot{\mathcal C}_U$ or
$\dot\M_U$. Then there exist $c_t,C_t>0$ such that for every measurable
$U\subset\Gamma^2\setminus\D$ with $|U|\ge\mu$, every $m\ge1$ and
every $0\le\eps\le e^{-1}$,
\begin{equation}\label{eq:born-rate}
 c_t\max\{m^{-(s-t)/3},L_\eps^{-(s-t)}\}
 \le \inf_{Z:\,\#Z=m}\mathfrak R_t(Z,\eps)
 \le C_t\max\{m^{-(s-t)/3},L_\eps^{-(s-t)}\}.
\end{equation}
The lower bound holds for every list of $m$ pairs in
$\Gamma^2\setminus\D$, and the upper bound holds for one list of $m$
distinct pairs in $U$, depending on $m$, $\eps$ and $U$, that serves
both maps. Moreover, both maps are injective on $\K$, and
$c_tL_\eps^{-(s-t)}\le\mathfrak R_t(\eps)\le C_tL_\eps^{-(s-t)}$ for
$0<\eps\le e^{-1}$.
\end{theorem}

The lower bound in \eqref{eq:born-rate} has the same form as that in
Lemma~\ref{th:sample}, and the upper bound has $m^{-(s-t)/3}$ in
place of $m^{-(s-t)/4}$ because the linearized data depend on about
$p^3$ moments of the potential (Lemma~\ref{lem:born-rank}), whereas the
cubature in Lemma~\ref{th:sample} is taken in the four
coordinates of a pair.

\begin{lemma}\label{lem:born-rank}
For each integer $p\ge1$ there are a real-linear map
$\Pi_p:L^2(K_*;\R)\to\R^{N_p}$ with $N_p\le C_0p^3$ and functions
$w_{p,n}\in C(\Gamma^2;\C)$ such that
$\dot W_p[q]=\sum_n(\Pi_pq)_nw_{p,n}$ and
$\dot M_p[q]=\re(e^{-\ii k|x-y|}\dot W_p[q])$ differ from $\dot W[q]$
and $\dot M[q]$ by at most $C2^{-p}\norm q_{L^2(K_*)}$ on $\Gamma^2$.
\end{lemma}

\begin{proof}
Partition $K_*$ into finitely many measurable sets $K_\nu$, each
contained in a closed cube with center $z_\nu$ and half side $h_0$.
The inequality in the proof of Lemma~\ref{lem:analytic}, with the
roles of the endpoint and the integration variable exchanged, allows
us to fix $h_0$ so that for $x,y\in\Gamma$ the function
$z\mapsto\Phi(x,z)\Phi(z,y)$ is holomorphic in the polydisk of radius
$2h_0$ about each $z_\nu$, with a bound independent of $x,y$. By the
Cauchy estimates, the Taylor coefficient of order $\alpha$ at $z_\nu$
is bounded by $C(2h_0)^{-|\alpha|}$, so truncation of the Taylor series
to $0\le\alpha_j\le p$, $j=1,2,3$, has error at most $C2^{-p}$ on the
cube, uniformly in $x,y$. The coefficients are continuous in $(x,y)$.
Integrating the truncated series against $q$ on each $K_\nu$ gives
$\dot W_p[q]$ in terms of the real moments
$\int_{K_\nu}(z-z_\nu)^\alpha q(z)\dd z$, whose number is at most
$C_0p^3$. The error bound follows from
$\norm q_{L^1(K_*)}\le|K_*|^{1/2}\norm q_{L^2(K_*)}$, and the bound for
$\dot M_p$ follows from $|\re(e^{-\ii k|x-y|}w)|\le|w|$.
\end{proof}

The next lemma replaces the cubature of Lemma~\ref{th:sample}
by points at which a determinant is at least
half of its supremum.

\begin{lemma}\label{lem:born-sample}
There are $C_2,C$ such that for every integer $p\ge1$, every
$m\ge C_2p^3$ and every measurable $U\subset\Gamma^2\setminus\D$ with
$|U|>0$ there is a list $Z$ of $m$ distinct pairs in $U$ with the
following property. If $v\in\K-\K$, $\eps\ge0$ and $\mathcal A$ is
$\dot{\mathcal C}_U$ or $\dot\M_U$ with
$\norm{\mathcal A_Z(v)}_m\le2\eps$, then
\begin{equation}\label{eq:born-sample}
 \norm{\mathcal A(v)}_{L^\infty(U)}\le Cp^3(\eps+2^{-p}).
\end{equation}
\end{lemma}

\begin{proof}
Let $S_U$ be the closed support of product surface measure restricted
to $U$, so that $U\setminus S_U$ is a null set. On $S_U$,
$\mathcal A(v)$ stands for the unrestricted function $\dot W[v]$ or
$\dot M[v]$. Every relatively open
subset of $S_U$ meets $U$ in a set of positive measure, so, as in
Step~1 of the proof of Lemma~\ref{th:sample}, $U\cap S_U$ with
any finite set removed is dense in $S_U$. Let $V_1$ be the complex span of the restrictions
of $\dot W_p[q]$ to $S_U$, and $V_2$ the real span of the
restrictions of $\dot M_p[q]$. Their dimensions $d_1,d_2$ are at most
$N_p$.

Let $V$ be one of these spaces with dimension $d\ge1$ and a basis
$\phi_1,\dots,\phi_d$. By density we can choose
$z_1,\dots,z_d\in U\cap S_U$, avoiding any given finite set, at which
$|\det(\phi_i(z_j))|$ exceeds half of its supremum over $S_U^d$, which
is positive. By Cramer's rule the functions $\ell_j\in V$ with
$\ell_j(z_i)=\delta_{ij}$ satisfy $|\ell_j|\le2$ on $S_U$, so every
$g\in V$ satisfies
\begin{equation}\label{eq:fekete}
 \norm g_{C(S_U)}\le2\sum_{j=1}^d|g(z_j)|
 \le2\sqrt d\Big(\sum_{j=1}^d|g(z_j)|^2\Big)^{1/2}.
\end{equation}
A batch consists of such points for $V_1$ and for $V_2$, and has
$b=\max\{1,d_1+d_2\}\le2C_0p^3$ points, a single arbitrary point if
$d_1=d_2=0$. Let $C_2=2C_0$ and $n_b=\lfloor m/b\rfloor\ge1$. We
choose $n_b$ batches one after another, each avoiding the points
already chosen, and fill the remaining $m-n_bb$ entries with further
distinct points of $U$. Then $n_bb\ge m/2$.

Now let $v,\eps,\mathcal A$ be as in the statement, so that the
squares of the entries of $\mathcal A_Z(v)$ sum to at most $4m\eps^2$.
Some batch contributes at most $4m\eps^2/n_b\le8b\eps^2$. Apply
\eqref{eq:fekete} on this batch to the approximation $g$ of
$\mathcal A(v)$ from Lemma~\ref{lem:born-rank}, which differs from
$\mathcal A(v)$ by at most $C2^{-p}$ on $\Gamma^2$ because
$\norm v_{L^2}\le2M$. This gives
\[
 \sup_{S_U}|\mathcal A(v)|
 \le2\sqrt{d}\big(\sqrt{8b}\,\eps+C\sqrt d\,2^{-p}\big)+C2^{-p}
 \le Cp^3(\eps+2^{-p}).
\]
The batch depends on $v$ and $\mathcal A$, but the list does not.
\end{proof}

The stability estimate is proved as in Sections~\ref{sec:phase}
and~\ref{sec:cgo}. For $\dot\M_U$ we separate the cosine and sine
terms on the two sides of the source, as in the two-point use of a
sine factor in \cite[Theorem~2.1]{NS26}.

\begin{lemma}\label{lem:born-stab}
For each $0\le t<s$ there is $C_t$ such that for every measurable
$U\subset\Gamma^2\setminus\D$ with $|U|\ge\mu$, every $v\in\K-\K$ and
$\mathcal A=\dot{\mathcal C}_U$ or $\dot\M_U$,
\[
 \norm v_{H^t}\le C_t\big[\log(3+\delta^{-1})\big]^{-(s-t)},\qquad
 \delta=\norm{\mathcal A(v)}_{L^2(U)},
\]
where the right-hand side is read as zero when $\delta=0$.
\end{lemma}

\begin{proof}
The proof has two steps.

\textit{Step 1.} We show that there are $C$
and $\theta>0$ with $\norm{\dot W[v]}_{C(\Gamma^2)}\le C\delta^\theta$
for $0\le\delta\le1$. By the inequality for $\re((x-z)\cdot(x-z))$ in
the proof of Lemma~\ref{lem:analytic}, $\dot W[v]$ extends
holomorphically to $\mathcal E_\eta\times\mathcal E_\eta$ with $\mathcal E=\Gamma$ and modulus at most
$C\norm v_{L^1}\le C$. Its real and imaginary parts extend by
conjugate reflection as after \eqref{eq:ab}, and $|x-y|$ is real
analytic off $\D$. In the proof of Lemma~\ref{lem:patch} the
function $H$ enters only through its uniformly bounded holomorphic
extensions to the complex neighborhoods used there and through the
bound $\norm H_{L^2(U\cap\mathcal Q)}\le C\delta$ on the selected cube
$\mathcal Q$, which stays away from the diagonal. For $\mathcal A(v)$
the corresponding bound on $U\cap\mathcal Q$ follows directly from the
definition of $\delta$. After shrinking the cubes, both properties hold
for $\mathcal A(v)$, so for every compact
$E\subset\Gamma^2\setminus\D$ we have
$\sup_E|\mathcal A(v)|\le C_E\delta^{\beta_E}$, also when $\delta=0$,
where on $E$ the function $\mathcal A(v)$ stands for $\dot W[v]$ or
$\dot M[v]$.
For $\mathcal A=\dot{\mathcal C}_U$ the extension exists on all of
$\Gamma^2$, and propagation as in Step~3 of the proof of
Lemma~\ref{th:phase} gives the claim.

For $\mathcal A=\dot\M_U$ write $\dot W[v]=a+\ii b$ with $a,b$ real on
real pairs. Take $\chi,\sigma,J,I_0$ from Steps~1 and~2 of the proof of
Lemma~\ref{th:phase}, decreasing $\kappa$ so that also
$|k\sigma|\le\pi/3$ on $J$. Then $\sin(k\sigma)\ge ck\kappa$ on
$[\kappa,2\kappa]$. Put
\[
 f_\pm(u)=\cos(k\sigma(u))\,a(x(u),y)\pm\sin(k\sigma(u))\,b(x(u),y).
\]
These functions are uniformly bounded and holomorphic on a common
complex neighborhood of $J$. Since $|x(u)-y|=\pm\sigma(u)$ for
$\pm u>0$, we have $f_+=\dot M[v]$ on $I_0$ and $f_-=\dot M[v]$ on
$-I_0$. The preceding bound on the compact set of these pairs and
Lemma~\ref{lem:prop}, applied to each function from its own interval,
give $\sup_J(|f_+|+|f_-|)\le C\delta^\beta$. On $[\kappa,2\kappa]$,
\[
 a=\frac{f_++f_-}{2\cos(k\sigma)},\qquad
 b=\frac{f_+-f_-}{2\sin(k\sigma)},
\]
so $|\dot W[v]|\le C\delta^\beta$ there. Step~3 of the proof of
Lemma~\ref{th:phase} propagates this bound to $\Gamma^2$.

\textit{Step 2.} We derive the analogue of \eqref{eq:trunc} for $T\ge1$ with $d$ replaced by $\norm{\dot W[v]}_{C(\Gamma^2)}$. The function $\dot W[v]$ is
symmetric, and $\dot W[v](\cdot,y)$ is a radiating solution of the
free Helmholtz equation outside $K_*$ without a pole at $y$. Hence
\eqref{eq:transfer} holds with $F$ replaced by $\dot W[v]$. Since
$\dot W[v]$ transforms like $W_q$ under the normalization of
Section~\ref{sec:cgo}, we may take $q_1=q_2=0$ in the proof of
Lemma~\ref{lem:pair}. For free solutions $u_1,u_2$ near
$\overline B_1$, \eqref{eq:source} holds with $G_0=\Phi$, and Fubini's
theorem gives
\[
 \int_{B_1}v\,u_1u_2\dd z
 =\int_{S\times S}\dot W[v](x,y)f_1(x)f_2(y)\dd S_x\dd S_y .
\]
For $\zeta_j$ from \eqref{eq:zeta}, the functions $u_j=e^{\ii\zeta_j\cdot x}$
solve the free Helmholtz equation. Thus the remainders in the proof of
Lemma~\ref{prop:trunc} vanish and Lemma~\ref{lem:sum} is not
needed. The rest of that proof gives
\[
 \norm v_{L^2(\R^3)}\le Ce^{C_1T}\norm{\dot W[v]}_{C(\Gamma^2)}
 +CMT^{-s},\qquad T\ge1.
\]
With Step~1, the choice of $T$ in the proof of Theorem~\ref{th:upper}
and interpolation between $L^2$ and $H^s$ finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:born}]
\textit{Upper bounds.} Since $|\dot W[q]|\le C\norm q_{L^1(K_*)}$ on
$\Gamma^2$, both $q\mapsto\dot W[q]$ and $q\mapsto\dot M[q]$ are
continuous from $\K$ with the $C^0$ topology into $C(\Gamma^2)$.
Restriction to $U$ in $L^2$ and evaluation on any fixed list are
continuous. Thus the minimum-residual rule in the proof of Corollary~\ref{cor:minimax}
exists in both cases. For continuous data, Lemma~\ref{lem:born-stab} with $\delta\le
2\eps$ gives $\mathfrak R_t(\eps)\le C_tL_\eps^{-(s-t)}$, and $\delta=0$
gives injectivity. For discrete data fix $m$, $\eps$ and $U$, and let
$p=\lfloor c_4\min\{m^{1/3},L_\eps\}\rfloor$ with $0<c_4\le1$ such that
$C_2c_4^3\le1$. If $p=0$, the zero rule has error at most $M$, which
suffices. Otherwise take the list of Lemma~\ref{lem:born-sample}. For
the difference $v$ of the reconstruction and the true potential,
$\norm{\mathcal A_Z(v)}_m\le2\eps$. Since $p\le L_\eps$ we have
$\eps\le2^{-p}$ also for $\eps=0$, and \eqref{eq:born-sample} gives
$\delta\le|\Gamma|\,Cp^32^{-p}\le Ce^{-p/2}$. Lemma~\ref{lem:born-stab}
yields the error bound $Cp^{-(s-t)}$, which is the upper bound in
\eqref{eq:born-rate}.

\textit{Lower bounds.} The proof of the bound $c_tm^{-(s-t)/3}$ in
Step~3 of the proof of Lemma~\ref{th:sample} uses only the
continuity of the sampled map $a\mapsto\mathcal A_Z(v_a)$ and applies
without change. For the bound $c_tL_\eps^{-(s-t)}$ let $\eps>0$ and
$p=\lceil C_3L_\eps\rceil$. In the same construction use $N_p+1$ bumps
in place of $2m+1$, so that $h\ge cp^{-1}$, and choose $a$ with
$\Pi_pv_a=0$. Then $\dot W_p[v_a]=\dot M_p[v_a]=0$, and
Lemma~\ref{lem:born-rank} gives
$|\dot W[\pm v_a]|+|\dot M[\pm v_a]|\le C2^{-C_3L_\eps}$ on $\Gamma^2$.
For $C_3$ large, depending only on the fixed constants, this is at
most $\eps/\max\{1,|\Gamma|\}$ since $L_\eps\ge1$. The zero observation
is then admissible for both $v_a$ and $-v_a$, for every list and for
continuous data, so every rule has error at least
$\norm{v_a}_{H^t}\ge c_t\gamma h^{s-t}\ge c_tL_\eps^{-(s-t)}$. For
$\eps=0$ the first bound already gives \eqref{eq:born-rate}.
This completes the proof of Theorem~\ref{th:born}.
\end{proof}

The comparison uses the third lower bound of Theorem~\ref{th:rate}, proved in Section~\ref{ss:finish}. For $A>0$,
$L\ge1$, $\eps=e^{-L}$ and a data map $\mathcal A$, let
$m_{\mathcal A}(A,L)$ be the least $m$ such that some list $Z$ of $m$
pairs in $\Gamma^2\setminus\D$ has $\mathfrak R_t(Z,\eps)\le
AL^{-(s-t)}$, with $m_{\mathcal A}(A,L)=\infty$ if there is no such
list. It does not depend on $U$. The constants $c_A$, $c'_A$ and $L_A$
below depend also on $A$.

\begin{corollary}\label{cor:born}
Let $0\le t<s$. There is $A_1$ such that for every $A\ge A_1$ there
are $c_A,L_A>0$ with
\[
 c_AL^3\le m_{\dot{\mathcal A}}(A,L)\le CL^3,\qquad
 c_A\frac{L^4}{(\log L)^8}\le m_{\mathcal A}(A,L)\le CL^4
\]
for $L\ge L_A$, where $(\mathcal A,\dot{\mathcal A})$ is
$(\mathcal C_U,\dot{\mathcal C}_U)$ or $(\M_U,\dot\M_U)$. In
particular
$m_{\mathcal A}(A,L)/m_{\dot{\mathcal A}}(A,L)\ge c'_AL/(\log L)^8
\to\infty$ as $L\to\infty$. The upper bounds are attained by lists of
distinct pairs in $U$.
\end{corollary}

\begin{proof}
Let $A_1$ be the larger of the constants $C_t$ in
Theorems~\ref{th:rate} and~\ref{th:born}, and let $L_A$ be at least
the threshold for $L$ in Theorem~\ref{th:rate}. For the linearized maps,
Theorem~\ref{th:born} with $m=\lceil L^3\rceil$ gives a list in $U$
with $\mathfrak R_t(Z,\eps)\le C_tL^{-(s-t)}$, and
$c_tm^{-(s-t)/3}\le AL^{-(s-t)}$ gives $m\ge(c_t/A)^{3/(s-t)}L^3$. For
the nonlinear maps both bounds follow from Theorem~\ref{th:rate}.
\end{proof}

\newcommand{\tp}{^{\top}}
\newcommand{\Hs}{\mathsf H}
\newcommand{\Vs}{\mathsf V}
\newcommand{\Ws}{\mathsf W}
\newcommand{\Gs}{\mathsf G}
\newcommand{\Zs}{\mathsf Z}
\newcommand{\Cs}{\mathsf C}
\newcommand{\Qs}{\mathsf Q}
\newcommand{\vp}{\varpi}
\newcommand{\ctl}{c_{\rm tl}}
\newcommand{\rn}{\rho_n}
\newcommand{\bft}{\boldsymbol\xi}
\newcommand{\bff}{\mathbf f}
\newcommand{\Pset}{\mathfrak P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cJ}{\mathcal J}
\newcommand{\Tv}{\mathcal T_{\Vs}}
\newcommand{\Tg}{\mathcal T_{\Gs}}
\section{A finite matrix model and two interior shells}\label{sec:setup}

Lemma~\ref{th:sample} leaves the third term of the lower bound in
Theorem~\ref{th:rate}. We construct a finite matrix model, state
Lemma~\ref{prop:matrix} for measurements of a complex symmetric matrix
and obtain a right inverse for variations in the outer shell.
Section~\ref{sec:necessity} proves the lemma and applies it in
Section~\ref{ss:finish} to obtain the missing bound.
The construction takes place in three
concentric regions inside $K_*$, with radii $r_c<b<R$ fixed in
Section~\ref{ss:scales}: the ball $B_{r_c}$, called the \emph{core}, a
thin shell just inside the sphere of radius $b$, the \emph{inner
shell}, and a thin shell just inside the sphere of radius $R$, the
\emph{outer shell}. The truncation order $n$ of the incident fields
will be proportional to $L$, whereas the angular order $J$ of the
oscillation in the core depends on the measurement constraints.

\subsection{Conventions, parameters and the finite model}\label{ss:scales}

Throughout Sections~\ref{sec:setup} and~\ref{sec:necessity}, $n$ is
the truncation order of the finite model and is taken sufficiently
large. The starting index may depend on the sequences of measurement
lists and scales. The constants $c,C$ depend only on
$\Gamma,K_*,k,M,s$, on the bound $C_\Xi$ for the test matrices
introduced below, on the radii $R,b,r_c$ and on the fixed profiles
$\psi_c,\chi$ chosen in Section~\ref{ss:core}. Their values may change
from line to line. We write $C_s$ for a constant that depends only on
$s$, and $n^C$ for a factor bounded by a fixed power of $n$.

Matrices carry the Frobenius norm $\norm\cdot$ and vectors the Euclidean
norm, while $\norm\cdot_{\rm op}$ is the operator norm, to which $I+o(1)$
refers. The transpose $A\tp$ is bilinear, also for complex matrices and
for integral operators, and $\sym A=(A+A\tp)/2$. A row
$\mathsf r=(\phi_1,\ldots,\phi_p)$ of functions on a set $E$ is identified with the
operator $\mathbf a\mapsto\mathsf r\mathbf a=\sum_ia_i\phi_i$ from Euclidean
space. Then $\mathsf r\tp$ integrates a function over $E$ against each $\phi_i$,
and $\norm{\mathsf r}_{\rm HS}^2=\int_E\sum_i|\phi_i|^2$. For a real symmetric
operator $f$ on $L^2(E)$, in particular for multiplication by a real
function, $\mathsf r\tp f\mathsf r$ is the matrix with entries $\int_E\phi_i\,f\phi_j$.

\paragraph{Parameters.}
Let $d=(n+1)^2$ be the number of spherical harmonics of degree at most $n$.
The test matrices in Lemma~\ref{prop:matrix} share $\mathfrak s$ vectors
in their representations as sums of symmetrized products. We can take
$\mathfrak s=d$ in general, or use one vector per distinct source
when there are fewer than $d$ sources.
For $m=m(n)\ge1$ and $\mathfrak s=\mathfrak s(n)\in\{1,\ldots,d\}$
with $2m\le n^4$, put
$D_n=\max\{\min\{m^{1/4},\mathfrak s^{1/2}\},\log n\}$ and
$H_n=D_n(\log n)^2$.
Assume $H_n=o(n)$ and choose any sequence $\vp\ge1$ tending to
infinity with $\vp^8 H_n\le n$ eventually. We may let $\vp$ grow arbitrarily slowly
and will choose it in the contradiction argument in Section~\ref{ss:finish}.
Set
\begin{gather*}
 l_0=\lfloor D_n\vp\rfloor,\qquad p_R=D_n\vp^2\log n,\qquad
 N=\lfloor D_n\vp^3\log n\rfloor,\qquad j_*=D_n\vp^4\log n,\\
 a_b=\lceil D_n\vp^5\log n\rceil,\qquad
 p_b=H_n\vp^6,\qquad J=\lfloor H_n\vp^7\rfloor,\qquad
 \mu_R=e^{-p_R},\qquad\mu_b=e^{-p_b}.
\end{gather*}
In each of the two chains
\begin{equation}\label{b:chain}
 l_0\log n,\ \ p_R,\ \ N,\ \ j_*,\ \ a_b
 \qquad\text{and}\qquad
 a_b\log n,\ \ p_b,\ \ J,\ \ n
\end{equation}
every term is at most $2/\vp$ times the next one, for large $n$.
Here $J$ plays the role of the angular order $N$ in Section~\ref{sec:lower}.
The masses of the bumps in the outer and inner shells are $\mu_R$ and
$\mu_b$, respectively. We treat degrees up to $l_0$ separately in
Section~\ref{ss:steering}. The parameters $N$, $j_*$ and $a_b$ are used in the proof of Lemma~\ref{lem:inner}.
The two extrapolations require $l_0\log n=o(p_R)$ and $a_b\log n=o(p_b)$, respectively.
With $d_0=(l_0+1)^2$ we have $d_0\ge D_n^2\vp^2$. If $D_n\ge m^{1/4}$,
then $d_0^2\ge m\vp^4$. Otherwise $d_0\ge\mathfrak s\vp^2$. In both cases
\begin{equation}\label{count}
 \min\{2m,2\mathfrak sd_0\}=o(d_0^2).
\end{equation}
The left side bounds the codimension of the subspace used in
Steps~3 and~4 of the proof of Lemma~\ref{lem:decay}. We write
$\mathrm{Sym}_p$ for the real symmetric $p\times p$ matrices with the
Frobenius inner product.

\paragraph{Geometry.}
Recall from Section~\ref{sec:lower} that the origin lies in
$\operatorname{int}K_*$ and $\overline B_{2r_0}\subset\operatorname{int}K_*$.
Fix radii $r_c<b<R$ with
\[
 2R<r_0,\qquad R<1,\qquad 4kR\le1,\qquad b<R/100,\qquad r_c<b/20 .
\]
In particular $\overline B_{2R}\subset\operatorname{int}K_*$. The core is
$B_{r_c}$. Put
\[
 S_R=R(1-2/n)S,\qquad S_R'=R(1-2/n-n^{-5})S,\qquad S_b=b(1-2/n)S .
\]
On each of these three spheres fix a maximal $n^{-10}$-separated set,
called a \emph{net}. Caps and coordinate squares of size
$\rn=n^{-3}$ on these spheres are used below. The two nets on $S_R$ and $S_R'$ are the outer nets
and the net on $S_b$ is the inner net, and each has at most $n^C$ points. For
$\varrho\in\{R,b\}$ let
\[
 \mathcal H_\varrho=\{f\in H^s(\R^3;\R):\supp f\subset
   \{z:\big||z|-\varrho(1-2/n)\big|\le \varrho/n\}\}
\]
with the $H^s$ norm. The support region of $\mathcal H_R$ is the outer
shell and that of $\mathcal H_b$ is the inner shell. The points of all
three nets have distance at least $b/(2n)$ from the boundaries of their
shells. We use two spheres in the outer shell to separate the regular and
the irregular radial solution of each angular order.
For $\varrho\in\{R,b\}$ we call
$\{x+\ii y:\ x,y\in\R^3,\ \varrho/2\le|x|\le3\varrho/2,\ |y|<\varrho/10\}$
the complex collar of the corresponding shell.

\paragraph{Regular waves.}
We also write $\Phi(x-y)$ for $\Phi(x,y)$. We use real spherical harmonics $Y_{lm'}$, $|m'|\le l$,
orthonormal for the area measure on $S$, where $m'$ is the azimuthal
order about the third axis, and the spherical Bessel functions
$j_l,y_l$ of the first and second kinds. For $0<\varrho\le2R$ put
\[
 \alpha_l(\varrho)^2=\int_0^\varrho j_l(kr)^2r^2\dd r .
\]
\begin{lemma}\label{b:bessel}
For all $l\ge0$ and $0<x\le1/2$,
\[
 \tfrac56\,\frac{x^l}{(2l+1)!!}\le j_l(x)\le\frac{x^l}{(2l+1)!!},
 \qquad
 \tfrac67\,\frac{(2l-1)!!}{x^{l+1}}\le -y_l(x)\le\tfrac87\,\frac{(2l-1)!!}{x^{l+1}},
\]
with $(-1)!!=1$. Consequently, for $0<\varrho_1\le\varrho_2\le2R$,
\begin{equation}\label{b:radial}
 \tfrac56\le\alpha_l(\varrho_2)\,
  \frac{(2l+1)!!\sqrt{2l+3}}{k^l\varrho_2^{l+3/2}}\le1,
 \qquad
 \frac{\alpha_l(\varrho_1)}{\alpha_l(\varrho_2)}
 \le\tfrac65\Big(\frac{\varrho_1}{\varrho_2}\Big)^{l+3/2}.
\end{equation}
For $|x|<|y|$,
\begin{equation}\label{b:addition}
 \Phi(x-y)=k\sum_{l\ge0}\sum_{|m'|\le l}
 j_l(k|x|)\bigl(-y_l(k|y|)+\ii j_l(k|y|)\bigr)
 Y_{lm'}(\widehat x)Y_{lm'}(\widehat y),
\end{equation}
and the series of the imaginary parts converges to $\im\Phi(x-y)$ for
all $x,y$.
\end{lemma}
\begin{proof}
By \href{https://dlmf.nist.gov/10.53}{DLMF 10.53.1--2}, $j_l(x)(2l+1)!!x^{-l}$
and $-y_l(x)x^{l+1}/(2l-1)!!$ are power series in $x^2$ with constant
term one. In the first series the terms alternate and decrease in
modulus, and the second term is at most $x^2/6$. In the second series
the ratio of consecutive terms has modulus at most $x^2/2\le1/8$, so
the sum differs from one by at most $1/7$. Integrating the square of
the first bound gives \eqref{b:radial}, since $k\varrho_2\le2kR\le1/2$.
The expansion \eqref{b:addition} is
\href{https://dlmf.nist.gov/10.60}{DLMF 10.60.1--2} combined with the addition
theorem \href{https://dlmf.nist.gov/14.30}{14.30.9} in a real orthonormal basis.
\end{proof}

\paragraph{The finite model.}
Let $\Hs$ be the row of the $d$ functions
$j_l(k|x|)Y_{lm'}(\widehat x)/\alpha_l(R)$, $l\le n$, on $B_R$. They are
orthonormal in $L^2(B_R)$. Let $\Hs_b$ be the analogous row on $B_b$, with
$\alpha_l(b)$ in place of $\alpha_l(R)$. We order the index set by
degree and write $l_j$ for the degree of the $j$th index. Outside its ball of
normalization a regular wave is evaluated by the same formula. Let $\Vs$
be the integral operator on $L^2(B_R)$ with the real kernel $\re\Phi(x-y)$, and let
\[
 \Ws=\Hs\Omega\Hs\tp,\qquad
 \Omega=\operatorname{diag}(\Omega_l),\quad\Omega_l=k\alpha_l(R)^2,\qquad
 \Gs=\Vs+\ii\Ws .
\]
By \eqref{b:addition}, $\Ws$ is the truncation at degree $n$ of the
operator with kernel $\im\Phi(x-y)$, and by \eqref{b:radial},
\begin{equation}\label{b:omega}
 \Omega_l=\exp\bigl(-2l\log(l+1)+O(l+1)\bigr).
\end{equation}
For $y\in\Gamma$ the function $\phi_y=\Phi(\cdot-y)$ is a regular
solution of the free equation in a neighborhood of $\overline B_{2R}$.
Hence
$\phi_y(z)=\sum_{l,m'}d_{lm'}(y)j_l(k|z|)Y_{lm'}(\widehat z)$ on $B_{2R}$,
and we set
\[
 \bff(y)=\bigl(\alpha_l(R)d_{lm'}(y)\bigr)_{l\le n}\in\C^d .
\]
For a real symmetric operator $K$ on $L^2(B_R)$ of small norm put
\[
 \Tg(K)=K(I-\Gs K)^{-1},\qquad \mathsf T_n(K)=\Hs\tp\,\Tg(K)\Hs ,
\]
and for a complex symmetric $d\times d$ matrix $\Xi$ define a function
on $\Gamma^2$ by $(\mathsf P_n\Xi)(x,y)=\bff(x)\tp\Xi\bff(y)$. Since
$\Tg(K)=(I-K\Gs)^{-1}K$, the matrix $\mathsf T_n(K)$ is complex symmetric.

\begin{lemma}[Finite model]\label{b:finite}
The map $y\mapsto\bff(y)$ is continuous on $\Gamma$ and
\begin{equation}\label{eq:incident}
 \sup_{y\in\Gamma}\bigl(\norm{\bff(y)}+
 2^n\norm{\phi_y-\Hs\bff(y)}_{L^2(B_R)}\bigr)\le C .
\end{equation}
In particular $\norm{\mathsf P_n\Xi}_{C(\Gamma^2)}\le C\norm\Xi$.
There are $c_*,c_q>0$ such that, for every $q\in\K$ with
$\supp q\subset B_R$ and $\norm q_\infty\le c_q$,
\begin{equation}\label{eq:physical-end}
 \norm{W_q-\mathsf P_n\mathsf T_n(q)}_{C(\Gamma^2)}
 \le C e^{-c_*n},
\end{equation}
where $q$ on the right denotes multiplication by $q$.
\end{lemma}
\begin{proof}
Since $\Gamma$ has positive distance from $\overline B_{2R}$, the norms
$\norm{\phi_y}_{L^2(B_{2R})}$ are bounded uniformly in $y\in\Gamma$, and
$y\mapsto\phi_y$ is continuous into $L^2(B_{2R})$. By orthogonality,
$\sum_{l,m'}|d_{lm'}(y)|^2\alpha_l(2R)^2=\norm{\phi_y}_{L^2(B_{2R})}^2\le C$.
Thus $\norm{\bff(y)}\le C$, the map $\bff$ is continuous, and
\[
 \norm{\phi_y-\Hs\bff(y)}_{L^2(B_R)}^2
 =\sum_{l>n,\,m'}|d_{lm'}(y)|^2\alpha_l(R)^2
 \le C\max_{l>n}\frac{\alpha_l(R)^2}{\alpha_l(2R)^2}\le C4^{-n}
\]
by \eqref{b:radial}. This proves \eqref{eq:incident}.

Let $q$ be as in the statement and let $G_{\rm free}$ be the operator on
$L^2(B_R)$ with kernel $\Phi(x-y)$. Since $q$ vanishes outside $B_R$,
the volume equation \eqref{eq:vol} restricts to this ball and reads
$W_q(x,y)=\int_{B_R}\phi_x\,q(I-G_{\rm free}q)^{-1}\phi_y$ for $x\ne y$. For
$\norm q_\infty\le c_q$ the Neumann series bound $(I-G_{\rm free}q)^{-1}$
and $(I-\Gs q)^{-1}$ uniformly. By Lemma~\ref{b:bessel} the kernel of
$G_{\rm free}-\Gs$ is
$\ii k\sum_{l>n}\sum_{m'}j_l(k|x|)j_l(k|y|)Y_{lm'}(\widehat x)Y_{lm'}(\widehat y)$,
which is bounded on $B_R^2$ by
$C\sum_{l>n}(2l+1)(kR)^{2l}/((2l+1)!!)^2\le Ce^{-cn\log n}$.
The resolvent identity
\[
 q(I-G_{\rm free}q)^{-1}-\Tg(q)
 =q(I-G_{\rm free}q)^{-1}(G_{\rm free}-\Gs)\Tg(q)
\]
shows that replacing $G_{\rm free}$ by $\Gs$ changes $W_q(x,y)$ by at
most $Ce^{-cn\log n}$. Replacing $\phi_x$ and $\phi_y$ in turn by
$\Hs\bff(x)$ and $\Hs\bff(y)$ costs at most $C2^{-n}$ by
\eqref{eq:incident}. The result is
$\bff(x)\tp\mathsf T_n(q)\bff(y)$. This proves \eqref{eq:physical-end}
off the diagonal, and both sides are continuous on $\Gamma^2$.
\end{proof}

\paragraph{Finite matrix measurements.}
For each $n$ let $\Xi_1,\ldots,\Xi_{2m}$ be complex symmetric $d\times d$
matrices with $\norm{\Xi_j}\le C_\Xi$, where $C_\Xi$ is fixed.
Define $F(K)\in\R^{2m}$ by
\[
 F_j(K)=\re\tr(\Xi_j\mathsf T_n(K)).
\]
For a point pair $(x_i,y_i)$ the choices
\[
 \Xi_{2i-1}=\sym(\bff(x_i)\bff(y_i)\tp),\qquad \Xi_{2i}=-\ii\,\Xi_{2i-1}
\]
give the real and imaginary parts of $(\mathsf P_n\mathsf T_n(K))(x_i,y_i)$.
Their norms are bounded by \eqref{eq:incident}.

\begin{lemma}[Matrix measurements]\label{prop:matrix}
Let $n\to\infty$ along a sequence of positive integers, and let
$m=m(n)\ge1$, $\mathfrak s=\mathfrak s(n)\in\{1,\ldots,d\}$ and
$\vp=\vp(n)\ge1$ satisfy $2m\le n^4$, $\vp\to\infty$ and
$\vp^8H_n\le n$, with $D_n$, $H_n$ and the scales of
Section~\ref{ss:scales}, in particular $J=\lfloor H_n\vp^7\rfloor$.
For each $n$ let $\Xi_1,\ldots,\Xi_{2m}$ be complex symmetric
$d\times d$ matrices with $\norm{\Xi_j}\le C_\Xi$. Assume that there
are $\mathbf h_1,\ldots,\mathbf h_{\mathfrak s}\in\C^d$ such that each
$\Xi_j$ has the form $\sum_{i\le\mathfrak s}\sym(\mathbf h_i\mathbf w_i\tp)$
with $\mathbf w_i\in\C^d$ depending on $j$. Then there are
$c,C,c_t>0$, depending only on $C_\Xi$ and the fixed data and not on
the sequences $m$, $\mathfrak s$, $\vp$ or on the vectors
$\mathbf h_i$ and the matrices, such that for all
sufficiently large $n$ there exist real potentials $q_\pm\in\K$
supported compactly in $B_R$, with $\norm{q_\pm}_\infty=o(1)$ and
\begin{equation}\label{eq:matrix-goal}
 \norm{F(q_+)-F(q_-)}_2\le C e^{-cn},\qquad
 \norm{q_+-q_-}_{H^t}\ge c_t J^{-(s-t)}
 \quad(0\le t<s).
\end{equation}
\end{lemma}
For $\mathfrak s=d$ the representation holds with the standard basis
vectors $\mathbf h_i=e_i$ and $\mathbf w_i=\Xi_je_i$.
By \eqref{b:chain}, $J\to\infty$ and $J=o(n)$. We prove
Lemma~\ref{prop:matrix} at the end of Section~\ref{ss:path}.

\subsection{The core path and the two shells}\label{ss:core}
The operators $K$ that enter $F(K)$ are built from a path of operators
on the core, fixed bumps on the nets, and small perturbations of the
two shells.

\paragraph{The core path.}
Put
$h=\gamma_c J^{-s}\psi_c(\rho,z)\cos(J\varphi)$ in the cylindrical
coordinates of Section~\ref{sec:lower}, where $z$ is the axial coordinate. Here $\psi_c$ is a fixed nonzero smooth real profile
with compact support in $\{\rho>0,\ \rho^2+z^2<r_c^2\}$, so that $h$ is
supported in the core, away from the axis. Differentiation gives
$\norm h_{H^s}\le C_{s,\psi_c}\gamma_c$, and we fix $\gamma_c>0$ so that this
bound is at most $M/2$. The profile and the amplitude do not depend on $n$
or on the matrices $\Xi_j$. On the core, with $\Vs$ restricted to $L^2(B_{r_c})$,
let $\Tv(p)=p(I-\Vs p)^{-1}$ for a multiplication operator $p$ of small norm and put
\[
 \Delta(\tau)=(1-\tau)\Tv(-h)+\tau\,\Tv(h),\qquad
 K_c(\tau)=\Delta(\tau)(I+\Vs\Delta(\tau))^{-1}.
\]
Thus $K_c(\tau)$ is the operator for which $K_c(I-\Vs K_c)^{-1}$
interpolates linearly between its values for the potentials $-h$ and $h$.
We extend it by zero to $L^2(B_R)$ and write $P_<$ for the orthogonal
projection of $L^2(B_{r_c})$ onto the functions of azimuthal orders
$|m'|<J/2$.

\begin{lemma}\label{b:path}
For large $n$ and complex $|\tau|\le2$ the operator $K_c(\tau)$ is
well defined, holomorphic in $\tau$, symmetric, and
$\norm{K_c(\tau)}_{\rm op}\le CJ^{-s}$. It is real for real $\tau$, and
$K_c(0)$, $K_c(1)$ are multiplication by $-h$ and $h$. Moreover
\begin{equation}\label{b:Kdot}
 (I+\Vs\Delta)^{-1}=I-\Vs K_c,\qquad
 \partial_\tau K_c=(I-K_c\Vs)\,\dot\Delta\,(I-\Vs K_c),
 \qquad\dot\Delta=\Tv(h)-\Tv(-h),
\end{equation}
and
\begin{equation}\label{odd}
 P_{<}\dot\Delta P_{<}=0 .
\end{equation}
\end{lemma}
\begin{proof}
Since $\norm h_\infty\le CJ^{-s}$, the Neumann series give
$\norm{\Tv(\pm h)}_{\rm op}\le CJ^{-s}$, hence the first assertions.
From $I+\Vs\,\Tv(h)=(I-\Vs h)^{-1}$ we get $K_c(1)=h$, and similarly
$K_c(0)=-h$. The first identity in \eqref{b:Kdot} follows from
$(I+\Delta\Vs)K_c=\Delta$. Differentiating
$K_c=\Delta(I+\Vs\Delta)^{-1}$ gives
$\partial_\tau K_c=(I+\Delta\Vs)^{-1}\dot\Delta(I+\Vs\Delta)^{-1}$,
which is the second identity after transposition of the first.
For \eqref{odd}, note that $\Vs$ commutes with rotations about the
third axis and so preserves the azimuthal order, while multiplication by
$h$ shifts it by $\pm J$. In the Neumann expansion
$\Tv(h)-\Tv(-h)=2\sum_{i\ge0}h(\Vs h)^{2i}$ every term contains an odd
number of factors $h$ and therefore shifts the azimuthal order by an odd multiple of
$J$. Two orders in the range of $P_<$ differ by less than $J$.
\end{proof}

\paragraph{Bumps and perturbations.}
Put $\nu_0=1/(100(s+3))$ and fix a nonnegative radial $\chi\in C_c^\infty(B_1)$ with
$\int\chi=1$. For a net point $z'$ and a mass $\mu$ the corresponding
bump is $\mu^{1-3\nu_0}\chi((z-z')/\mu^{\nu_0})$, which has integral $\mu$
and radius $\mu^{\nu_0}$. Let $u_R$ be the sum of the bumps of mass
$\mu_R$ at the points of the two outer nets, and $u_b$ the sum of the
bumps of mass $\mu_b$ at the points of the inner net. The bumps have
disjoint supports inside the shells, and for $\varrho\in\{R,b\}$
\[
 \norm{u_\varrho}_\infty\le C\mu_\varrho^{1-3\nu_0},\qquad
 \norm{u_\varrho}_{H^s}\le n^C\mu_\varrho^{1-(s+3/2)\nu_0}.
\]
The same bumps are present at both ends of the path. They are used in Lemma~\ref{lem:poles} to
recover a kernel near its diagonal from its values on the diagonal. For
$v\in\mathcal H_R$, $w\in\mathcal H_b$ and $Y\in\mathrm{Sym}_d$ set
\[
 K_b=K_c(\tau)+u_b+w+\Hs_b Y \Hs_b\tp,\qquad K=K_b+u_R+v ,
\]
where functions act by multiplication. An operator on $L^2(B_b)$ is
extended to $L^2(B_R)$ by restricting its input to $B_b$ and extending
its output by zero. The perturbations range over the closed balls
\begin{gather*}
 \mathbb B_v=\{\norm v_{H^s}\le R_v\},\quad
 \mathbb B_w=\{\norm w_{H^s}\le R_w\},\quad
 \mathbb B_Y=\{\norm Y\le R_Y\},\\
 R_v=\mu_R^2,\quad R_w=\mu_b^{2s+7},\quad R_Y=R_w^2 ,
\end{gather*}
and we write $\Pset=[0,1]\times\mathbb B_v\times\mathbb B_w\times\mathbb B_Y$
and $F(\tau,v,w,Y)=F(K)$. For $Y=0$ and $\tau\in\{0,1\}$ the operator
$K$ is multiplication by a potential. The variables $v$ and $w$ are
potentials throughout. The auxiliary variable $Y$ is set to zero
along the path in the proof of Lemma~\ref{prop:matrix}.
We write $D_v,D_w,D_Y$ for the partial Fr\'echet derivatives and, for
$\ccf\in\R^{2m}$, $(D_wF)\tp\ccf\in\mathcal H_b^*$ for the functional
$f\mapsto\ccf\cdot D_wF[f]$; similarly $(D_YF)\tp\ccf\in\mathrm{Sym}_d$.

By Sobolev embedding and Lemma~\ref{b:path}, $\norm K_{\rm op}=o(1)$
uniformly on $\Pset$. On a complex neighborhood of fixed size the
norm need not tend to zero, but the next lemma shows that it stays
uniformly small, which is enough for the Neumann series. It is the source of all
derivative bounds for $F$ in Section~\ref{sec:necessity}.

\begin{lemma}[Analytic dependence]\label{b:analytic}
There are $\varrho_*\in(0,1]$ and $C$ such that for large $n$ the
following holds. Let $\Pset^{\C}$ be the set of $(\tau,v,w,Y)$ with
$\tau\in\C$, $|\tau|<2$, and with $v,w,Y$ in the complexifications of
$\mathcal H_R$, $\mathcal H_b$, $\mathrm{Sym}_d$ of norms less than
$\varrho_*$. Then $(\tau,v,w,Y)\mapsto\mathsf T_n(K)$ is holomorphic on
$\Pset^{\C}$ with $\norm{\mathsf T_n(K)}_{\rm op}\le1$. Consequently
each $F_j$ extends to a holomorphic function on $\Pset^{\C}$ that is real
at real points, with
$|F_j|\le Cn$. At every point of $\Pset^{\C}$ whose components $v,w,Y$
have norms at most $\varrho_*/2$ and $|\tau|\le3/2$,
the derivatives $\partial_\tau F_j$,
$D_wF_j$, $D_YF_j$ and their first two derivatives in $\tau$ and in
directions of unit norm are bounded by $Cn$ in the dual norms.
\end{lemma}
\begin{proof}
We have $\norm{\Gs}_{\rm op}\le C$, since $\Vs$ has a weakly singular
kernel and $\norm{\Ws}_{\rm op}=\max_l\Omega_l$. On $\Pset^{\C}$,
\[
 \norm K_{\rm op}\le\norm{K_c(\tau)}_{\rm op}+\norm{u_b}_\infty
 +\norm{u_R}_\infty+C(\norm v_{H^s}+\norm w_{H^s})+\norm Y
 \le o(1)+C\varrho_*
\]
by Lemma~\ref{b:path} and Sobolev embedding, applied to real and
imaginary parts. For $\varrho_*$ small and $n$ large this is at most
$1/(2\norm{\Gs}_{\rm op}+2)$. Then $\Tg(K)=K(I-\Gs K)^{-1}$ is given by a
Neumann series of holomorphic terms and has norm at most one, and
$\Hs$ is an isometry. Put $\mathfrak f_j=\tr(\Xi_j\mathsf T_n(K))$, so that
$|\mathfrak f_j|\le\norm{\Xi_j}\norm{\mathsf T_n(K)}\le C_\Xi\sqrt d$. The
function $(\mathfrak f_j(\mathbf p)+\overline{\mathfrak f_j(\bar{\mathbf p})})/2$
is holomorphic and equals $F_j$ at real points. The derivative bounds
follow from Cauchy's estimates on disks of radius $\varrho_*/2$ in
complex lines.
\end{proof}
In particular $F$ is real analytic on a real neighborhood of $\Pset$ of
fixed size, since the radii $R_v,R_w,R_Y$ tend to zero. We
differentiate at boundary points of $\Pset$ without further comment.

\subsection{Transmission into the inner ball}\label{ss:transmission}
We identify the matrix that describes how a combination of the
measurements responds to changes inside $B_b$. Fix a point of the real
neighborhood of $\Pset$ in Lemma~\ref{b:analytic}, with the
corresponding $K$ and $K_b$. Let
\[
 \Us{}=(I-\Vs K)^{-1}\Hs,\qquad
 \Zs=(I-\ii\,\Omega \Hs\tp K \Us{})^{-1}.
\]
The columns of $\Us$ are the solutions of the Lippmann--Schwinger
equation with the real kernel of $\Vs$ and the regular waves as incident
fields. Since $\Gs=\Vs+\ii\Hs\Omega\Hs\tp$, multiplying $\Us\Zs$ by
$I-\Gs K$ gives $\Hs\Zs-\ii\Hs\Omega\Hs\tp K\Us\Zs=\Hs$, that is,
\begin{equation}\label{b:UZ}
 (I-\Gs K)^{-1}\Hs=\Us{}\Zs .
\end{equation}
For $\ccf\in\R^{2m}$ put
\[
 \Xi(\ccf)=\sum_{j=1}^{2m}c_j\Xi_j,\qquad
 \Cs=\Cs(\ccf)=\Zs\,\Xi(\ccf)\Zs\tp=\Cs_1+\ii\,\Cs_2
\]
with $\Cs_1,\Cs_2$ real symmetric, so that $\ccf\cdot F=\re\tr(\Xi(\ccf)\mathsf T_n(K))$.
For a real symmetric variation $f$ of $K$ the resolvent identity and
\eqref{b:UZ} give
\begin{equation}\label{b:dF}
 d\mathsf T_n(K)[f]=\Zs\tp\Us{}\tp f\Us{}\Zs,
 \qquad
 \ccf\cdot dF[f]=\tr(\Cs_1\Us{}\tp f\Us{}) .
\end{equation}
On $B_b$ the equation $(I-\Vs K)\Us=\Hs$ reads $(I-\Vs K_b)\Us=\Us^{\rm in}$ with
the incoming row
\[
 \Us{}^{\rm in}=\Hs+\Vs(u_R+v)\Us{} .
\]
The second term is the potential of a density supported in the outer
shell, so $\Us^{\rm in}$ is a row of real regular solutions of the free
equation in $B_{R/2}$. Define
\[
 \Ss{}=\Hs_b\tp \Us{}^{\rm in},\qquad P=P(\ccf)=\Ss{} \Cs_1 \Ss{}\tp,\qquad
 \Us{}_b=(I-\Vs K_b)^{-1}\Hs_b,\qquad \mathsf L_b=\Hs_b\tp \Us{}_b ,
\]
where $\Hs_b\tp$ integrates over $B_b$. The real $d\times d$ matrix
$\Ss$ is the \emph{transmission matrix}: it sends the coefficients of
the regular waves on $B_R$ to those of the incoming waves on $B_b$,
truncated at degree $n$. The part of the incoming row of degree above $n$ is
$\Us{}^{\rm tl}=\Us{}^{\rm in}|_{B_b}-\Hs_b\Ss{}$, and
\begin{equation}\label{b:split}
 \Us{}|_{B_b}=\Us{}_b\Ss{}+(I-\Vs K_b)^{-1}\Us{}^{\rm tl} .
\end{equation}
Put $\ctl=\tfrac12\log(R/(2b))>0$.

\begin{lemma}[Transmission]\label{b:trans}
For large $n$ the following holds at every point $(\tau,v,w,Y)$ with
$0\le\tau\le1$ and $\norm v_{H^s},\norm w_{H^s},\norm Y\le n^{-1}$, in
particular on $\Pset$.
\begin{enumerate}
\item[\textup{(i)}] $\norm{\Us}_{\rm op}\le2$,
$\Zs=I+o(1)$, $\mathsf L_b=I+o(1)$, and
\[
 \norm{\Ss_j}\le Cn\,e^{-2\ctl l_j},\qquad
 \norm{\Us^{\rm tl}}_{\rm HS}\le e^{-3\ctl n/2},
\]
where $\Ss_j$ is the $j$th row of $\Ss$. The first and second
derivatives of $\Us$ and $\Zs$ with respect to $v$ in directions of
unit norm in $\mathcal H_R$ have operator norm $O(1)$, and those of
$\Ss$ and $\Us^{\rm tl}$ satisfy the same row decay and tail bounds
with larger prefactors.
\item[\textup{(ii)}] For every $\ccf\in\R^{2m}$,
\begin{equation}\label{Y}
 (D_Y F)\tp {\ccf}=\mathsf L_b P \mathsf L_b\tp+\mathsf E_Y,\qquad
 \norm{\mathsf E_Y}\le e^{-\ctl n}\norm{{\ccf}} .
\end{equation}
\item[\textup{(iii)}] Let $g_P(z)=\Us_b(z)P\Us_b(z)\tp$ for $z$ in the
inner shell. For every $\ccf\in\R^{2m}$,
\[
 \Bigl\|(D_wF)\tp\ccf-\int(\cdot)\,g_P\Bigr\|_{\mathcal H_b^*}
 +\bigl|\ccf\cdot\partial_\tau F-\tr\bigl(P\,\Us_b\tp(\partial_\tau K_c)\Us_b\bigr)\bigr|
 \le e^{-\ctl n}\norm\ccf .
\]
\item[\textup{(iv)}] Let $f\in\mathcal H_R$ have unit norm, let
$\sigma\mapsto\ccf(\sigma)$ be a $C^2$ curve in $\R^{2m}$, and evaluate
\eqref{Y} at the point $(\tau,v+\sigma f,w,Y)$ with $\ccf=\ccf(\sigma)$.
Then $\norm{\partial_\sigma^j\mathsf E_Y(0)}\le
e^{-\ctl n}\max_{i\le j}\norm{\ccf^{(i)}(0)}$ for $j=1,2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $\norm K_{\rm op}=o(1)$ and $\Hs$ is an isometry,
$\norm{\Us}_{\rm op}\le2$ and $\norm{\Hs\tp K\Us}_{\rm op}=o(1)$, and
$\norm\Omega_{\rm op}\le C$. This gives the bounds for $\Zs$, and
$\mathsf L_b=I+\Hs_b\tp\Vs K_b\Us_b$ gives the one for $\mathsf L_b$.
Each column of $\Us^{\rm in}$ has $L^2(B_{R/2})$ norm at most $C$,
because $\Vs$ is bounded and $\norm{u_R+v}_\infty=o(1)$. Write a column as
$\sum_{l,m'}e_{lm'}j_l(k|z|)Y_{lm'}(\widehat z)$ on $B_{R/2}$, so that
$\sum|e_{lm'}|^2\alpha_l(R/2)^2\le C$. Its coefficient in $\Hs_b$ at
the index $(l,m')$ is $e_{lm'}\alpha_l(b)$, and by \eqref{b:radial}
$\alpha_l(b)/\alpha_l(R/2)\le\tfrac65(2b/R)^{l+3/2}=\tfrac65e^{-2\ctl(l+3/2)}$.
Summing over the $d$ columns gives
$\norm{\Ss_j}\le C\sqrt d\,e^{-2\ctl l_j}$ and
$\norm{\Us^{\rm tl}}_{\rm HS}\le C\sqrt d\,e^{-2\ctl n}\le e^{-3\ctl n/2}$.
For the derivatives let $f\in\mathcal H_R$ have unit norm, so that
$\norm f_\infty\le C$. Then
$\partial_f\Us=(I-\Vs K)^{-1}\Vs f\Us$ and
\[
 \partial_f\Us^{\rm in}=\Vs f\Us+\Vs(u_R+v)\partial_f\Us,\qquad
 \partial_f^2\Us^{\rm in}=2\Vs f\partial_f\Us+\Vs(u_R+v)\partial_f^2\Us .
\]
These are again potentials of densities supported in the outer shell,
with columns bounded in $L^2$ by $C$. The argument above applies to
them without change, and the derivatives of $\Zs$ are bounded by the
formula defining $\Zs$.

(ii) By \eqref{b:dF} with $f=\Hs_bY'\Hs_b\tp$,
$\ccf\cdot D_YF[Y']=\tr\bigl(Y'(\Hs_b\tp\Us)\Cs_1(\Hs_b\tp\Us)\tp\bigr)$, so
$(D_YF)\tp\ccf=(\Hs_b\tp\Us)\Cs_1(\Hs_b\tp\Us)\tp$. By \eqref{b:split},
$\Hs_b\tp\Us=\mathsf L_b\Ss+\mathsf E$ with
$\mathsf E=\Hs_b\tp(I-\Vs K_b)^{-1}\Us^{\rm tl}$ and
$\norm{\mathsf E}\le2e^{-3\ctl n/2}$. Therefore
\begin{equation}\label{b:EY}
 \mathsf E_Y=\mathsf L_b\Ss\Cs_1\mathsf E\tp+\mathsf E\,\Cs_1\Ss\tp\mathsf L_b\tp
          +\mathsf E\,\Cs_1\mathsf E\tp .
\end{equation}
Since $\norm{\Ss}\le Cn$ and
$\norm{\Cs_1}\le\norm{\Zs}_{\rm op}^2\norm{\Xi(\ccf)}\le
4C_\Xi\sqrt{2m}\norm\ccf\le Cn^2\norm\ccf$, we obtain
$\norm{\mathsf E_Y}\le Cn^3e^{-3\ctl n/2}\norm\ccf\le e^{-\ctl n}\norm\ccf$.

(iii) Let $f\in\mathcal H_b$ and put
$\mathsf R=(I-\Vs K_b)^{-1}\Us^{\rm tl}$. By \eqref{b:dF} and \eqref{b:split},
\[
 \ccf\cdot D_wF[f]=\int f\,\Us\Cs_1\Us\tp
 =\int f\,g_P+\int f\,\bigl(2\,\Us_b\Ss\Cs_1\mathsf R\tp
   +\mathsf R\,\Cs_1\mathsf R\tp\bigr).
\]
By the Cauchy--Schwarz inequality the last integral is at most
$\norm f_\infty(2\norm{\Us_b\Ss\Cs_1}_{\rm HS}+\norm{\mathsf R\Cs_1}_{\rm HS})
\norm{\mathsf R}_{\rm HS}$, which is bounded by
$C\norm f_{H^s}n^3e^{-3\ctl n/2}\norm\ccf$. The same splitting
of $\tr(\Cs_1\Us\tp(\partial_\tau K_c)\Us)$, with the bounded operator
$\partial_\tau K_c$ in place of $f$, gives the second estimate.

(iv) In \eqref{b:EY} the factor $\mathsf L_b$ does not depend on $v$, and
$\Cs_1=\re(\Zs\,\Xi(\ccf)\Zs\tp)$ is linear in $\ccf$. By the Leibniz
rule and (i), every term of $\partial_\sigma^j\mathsf E_Y(0)$ contains
$\Us^{\rm tl}$ or one of its first two derivatives, and is bounded by
$Cn^3e^{-3\ctl n/2}\max_{i\le j}\norm{\ccf^{(i)}(0)}$.
\end{proof}

\subsection{Two local estimates on the shells}\label{ss:tests}
A variation of the potential in a shell sees a two-point kernel only on
its diagonal. This subsection provides the two tools that recover the
kernel itself: Lemma~\ref{lem:poles} uses the bumps to pass from the
diagonal to pairs of nearby points, and Lemma~\ref{lem:trace} passes from
nearby pairs on the outer spheres to the coefficient matrix. Both rest
on polynomial interpolation, which we state first in the form used
throughout Sections~\ref{sec:setup} and~\ref{sec:necessity}.

\begin{lemma}[Interpolation]\label{b:lagrange}
Let $0<a_0\le r'<\varrho$, let $I\subset[-a_0,a_0]$ be an interval of length
$h_0$, and let $a\ge1$ be an integer. If $g$ is holomorphic in
$|\zeta|<\varrho$ with $|g|\le E$ there and $|g|\le\epsilon$ on $I$, then
\[
 \sup_{|\zeta|\le r'}|g(\zeta)|\le
 \epsilon\Big(\frac{2e(r'+a_0)}{h_0}\Big)^{a}
 +E\,\frac{\varrho}{\varrho-r'}\Big(\frac{r'+a_0}{\varrho-a_0}\Big)^{a+1}.
\]
\end{lemma}
\begin{proof}
Let $P$ interpolate $g$ at $a+1$ equally spaced nodes $x_0,\ldots,x_a$
of $I$, including its endpoints. For $|\zeta|\le r'$ the Lagrange formula gives
\[
 |P(\zeta)|\le\epsilon\sum_{i=0}^a\frac{(r'+a_0)^a}{(h_0/a)^a\,i!\,(a-i)!}
 =\epsilon\,\frac{(2a(r'+a_0))^a}{h_0^a\,a!}
 \le\epsilon\Big(\frac{2e(r'+a_0)}{h_0}\Big)^a .
\]
With $\omega(\zeta)=\prod_i(\zeta-x_i)$ and $r'<\varrho'<\varrho$,
\[
 g(\zeta)-P(\zeta)=\frac1{2\pi\ii}\int_{|\eta|=\varrho'}
 \frac{\omega(\zeta)\,g(\eta)}{\omega(\eta)(\eta-\zeta)}\dd\eta ,
\]
where $|\omega(\zeta)|\le(r'+a_0)^{a+1}$,
$|\omega(\eta)|\ge(\varrho'-a_0)^{a+1}$ and $|\eta-\zeta|\ge\varrho'-r'$.
Let $\varrho'\to\varrho$.
\end{proof}

On a sphere $\varrho S$ we use geodesic normal coordinates centered at a
point $z_0$: for an orthonormal tangent frame $e_1,e_2$ at $z_0$ and
$\theta=(\theta_1,\theta_2)$ put $\varsigma=\theta_1^2+\theta_2^2$ and
\[
 z(\theta)=\varrho\Bigl(\cos\sqrt\varsigma\,\frac{z_0}{\varrho}
 +\frac{\sin\sqrt\varsigma}{\sqrt\varsigma}(\theta_1e_1+\theta_2e_2)\Bigr).
\]
Both scalar factors are entire in $\varsigma$ by their power series, hence
$z(\theta)$ is entire in $\theta\in\C^2$. Thus
$|z(\theta)-z_0|\le C\varrho\,\|\theta\|_2$ for $\|\theta\|_2\le1$. The great
circles through $z_0$ are the real lines through $\theta=0$.

\begin{lemma}[Sampling on a net]\label{b:net}
On one of the spheres $S_R,S_R',S_b$ take normal coordinates centered at
any point, let $Q$ be a coordinate square of side between $c\rn$ and
$\rn$ centered at the origin, and let $\mathcal G_Q$ be the set of
net points in $Q$. For large $n$, every polynomial $\pi$ of
degree at most $a\le n$ in each coordinate satisfies
\begin{equation}\label{eq:net}
 \sup_Q|\pi|\le 2\max_{\mathcal G_Q}|\pi| .
\end{equation}
If $g$ is holomorphic on the concentric complex polydisk of radius
$\varrho\ge2\rn$ and bounded by $E$ there, then for every integer $0\le a\le n$
\begin{equation}\label{eq:grid}
 \sup_Q|g|\le 2\max_{\mathcal G_Q}|g|+
 C E\,(\rn/\varrho)^{a+1}.
\end{equation}
\end{lemma}
\begin{proof}
The chart and its inverse are uniformly Lipschitz on $Q$, and by
maximality every point of the sphere lies within $n^{-10}$ of a
net point. Hence every point of $Q$ lies within $Cn^{-10}$ of a
point of $\mathcal G_Q$. Near an edge of $Q$ one first moves the point
inward by $Cn^{-10}$ in each coordinate. Markov's inequality in each
coordinate gives
$\sup_Q|\nabla \pi|\le C a^2\rn^{-1}\sup_Q|\pi|$. Comparing a point
where $|\pi|$ is maximal with a nearby net point proves \eqref{eq:net},
since $C a^2n^{-10}/\rn\le Cn^{-5}<1/2$. For \eqref{eq:grid} let $\pi$ be
the Taylor polynomial of $g$ of degree $a$ in each coordinate. By
Cauchy's estimates $\sup_Q|g-\pi|\le CE(\rn/\varrho)^{a+1}$, and
\eqref{eq:net} applies to $\pi$.
\end{proof}

The third preliminary bounds the regular waves and the potentials of
interior densities off the real domain.

\begin{lemma}[Bounds on complex neighborhoods]\label{b:waves}
\textup{(a)} Every column $\Hs_j$ of $\Hs$ extends to an entire function on
$\C^3$, and for $x,y\in\R^3$ with $|x|+|y|\le2R$,
\[
 |\Hs_j(x+\ii y)|\le Cn^2\Big(\frac{|x|+|y|}{R}\Big)^{l_j}.
\]
The same holds for $\Hs_b$ with $b$ in place of $R$. In particular, if
$z_0\in\R^3$, $|z_0|\le\varrho\in\{R,b\}$ and $|z-z_0|\le\varrho'\le\varrho/4$, then
$|\Hs_j(z)|$, respectively $|\Hs_{b,j}(z)|$, is at most $Cn^2e^{2l_j\varrho'/\varrho}$.

\textup{(b)} Let $\varrho\in\{R,b\}$ and let $\psi\in L^2(\R^3)$ be
supported in $B_{\varrho/10}$. Then $\Vs\psi$ extends holomorphically to the complex
collar of the shell of radius $\varrho$, with modulus at most
$C\norm\psi_{L^2}$ there. If $\mathsf k$ is a bounded operator on
$L^2(B_{\varrho/10})$, the kernel of $\Vs\mathsf k\Vs$ is jointly
holomorphic for $z,z'$ in the collar and bounded by
$C\norm{\mathsf k}_{\rm op}$.
\end{lemma}
\begin{proof}
(a) The function $j_l(kr)r^{-l}$ is an entire function of $r^2$ and
$r^lY_{lm'}(\widehat z)$ is a harmonic polynomial $\pi$, homogeneous of
degree $l$, with $\sup_S|\pi|\le\sqrt{(2l+1)/(4\pi)}$. This gives the
entire extension with $r^2=z\cdot z$. To bound $\pi(x+\ii y)$,
choose orthonormal $e_1,e_2$ with $x=|x|e_1$ and $y$ in their span.
On the unit circle of this plane, $\pi$ is a trigonometric polynomial
$\sum_{|i|\le l}c_ie^{\ii i\vartheta}$ with $|c_i|\le\sup_S|\pi|$, and by
homogeneity
$\pi(\zeta_1e_1+\zeta_2e_2)=\sum_ic_i(\zeta_1+\ii\zeta_2)^{(l+i)/2}
(\zeta_1-\ii\zeta_2)^{(l-i)/2}$ for complex $\zeta_1,\zeta_2$, where only $i\equiv l$
modulo two occur. Since
$|\zeta_1\pm\ii\zeta_2|\le|x|+|y|$ at our point, we get
$|\pi(x+\ii y)|\le(2l+1)^{3/2}(|x|+|y|)^l$. The power series of $j_l$
gives $|j_l(kr)r^{-l}|\le k^le^{k^2|r^2|/2}/(2l+1)!!$ with
$|r^2|\le(|x|+|y|)^2\le4R^2$. Dividing by $\alpha_l(R)$ and using
\eqref{b:radial} proves the bound, and the last assertion follows from
$|x|+|y|\le\varrho+2\varrho'$.

(b) For $z=x+\ii y$ in the collar and $y'\in B_{\varrho/10}$ the real
part of $(z-y')\cdot(z-y')$ is at least
$(\varrho/2-\varrho/10)^2-(\varrho/10)^2>0$. Hence the square root with
positive real part is holomorphic in $z$ and bounded below, and
$\Phi^{\rm r}(z-y')=\cos(kr)/(4\pi r)$ with this $r$ is holomorphic and
bounded, and at real points it equals $\re\Phi(z-y')$. The
$L^2(B_{\varrho/10})$-valued function $z\mapsto\Phi^{\rm r}(z-\cdot)$
is therefore holomorphic and bounded on the collar, and both assertions
follow by pairing.
\end{proof}

In the next lemma a \emph{center}
is a point of the relevant nets.

\begin{lemma}[Local recovery from the diagonal]\label{lem:poles}
Fix $C_1\ge1$ and $\varrho_1>0$. There is $n_0$, depending only on
$C_1,\varrho_1,s,k,R,b$ and $\chi$, such that the following holds for $n\ge n_0$.
Let $(\varrho,\mu,u)$ be $(R,\mu_R,u_R)$ with the two outer nets, or
$(b,\mu_b,u_b)$ with the inner net. Assume $\log(1/\mu)\ge(\log n)^2$.
Let $\mathcal O_n\subset\C^3$ be the
union of the complex balls of radius $n^{-10}/4$ about the centers. Let
$g_{\rm sh}$ be a bounded real measurable function on the shell which,
at the real points of $\mathcal O_n$, has the form
\[
 g_{\rm sh}(z)=g_0(z)+\int u(z')
 \Bigl(\frac{\cos(k|z-z'|)}{4\pi|z-z'|}\,\mathcal C(z,z')
                       +\mathcal R(z,z')\Bigr)\dd z'+g_{\rm err}(z),
\]
and assume:
\begin{enumerate}
\item[\textup{(i)}] $g_0$ is holomorphic on $\mathcal O_n$, and
$\mathcal C,\mathcal R$ are holomorphic on $\mathcal O_n\times\mathcal O_n$;
these functions and their first derivatives are bounded by $C_1n^{C_1}$;
\item[\textup{(ii)}] for each center $z'$ and each $\omega\in S$ the function
$\zeta\mapsto\mathcal C(z'+\zeta\omega,z')$ extends holomorphically to
$|\zeta|<\varrho_1$, with modulus at most $C_1n^{C_1}e^{C_1n|\zeta|}$;
\item[\textup{(iii)}] $|g_{\rm err}|\le C_1n^{C_1}\mu^{2-6\nu_0}$ at the real
points of $\mathcal O_n$.
\end{enumerate}
If $\norm{g_{\rm sh}}_{\mathcal H_\varrho^*}\le\mu^{2s+6}$, where
$g_{\rm sh}$ acts on $\mathcal H_\varrho$ by $f\mapsto\int fg_{\rm sh}$, then
\begin{equation}\label{pole}
|\mathcal C(z'+\zeta\omega,z')|\le \mu^{\nu_0/60}\qquad
(z'\text{ a center},\ \omega\in S,\ \zeta\in\R,\ |\zeta|\le10\rn).
\end{equation}
\end{lemma}
The condition $\log(1/\mu)\ge(\log n)^2$ holds for $\mu_R$ and $\mu_b$
since $\vp\ge1$ and $D_n\ge\log n$.
\begin{proof}
Write $p=\log(1/\mu)$. By assumption $p\ge(\log n)^2$, so that
$n^C\le\mu^{-\nu_0/8}$ for any fixed $C$ and $n\ge n_0(C)$. The proof has three steps.

\textit{Step 1.} We replace the bumps by point masses to estimate the kernel near each center.
Fix a center $z'$, $\omega\in S$ and real $\zeta$ with
$n^{-20}\le|\zeta|\le2n^{-20}$. Test $g_{\rm sh}$ against the bump of
unit integral and radius $\mu^2$ centered at $z=z'+\zeta\omega$. Its
support lies in the shell, and its $H^s$ norm is at most
$C\mu^{-2s-3}$ by dilation, so the hypothesis bounds the average of
$g_{\rm sh}$ by $C\mu^{3}$. On the support of the test function the
distance to every center is at least $n^{-20}/2$, while the bumps of $u$
have radius $\mu^{\nu_0}$. By (i) the integrand in the expansion is
Lipschitz in $z$ and in $z'$ on these sets, with constant $n^C$.
Replacing each bump of $u$ by $\mu$ times a point mass at its center
therefore costs $n^C\mu^{1+\nu_0}$, and replacing the average over the
test bump by the value at $z$ costs $n^C\mu^2$. Together with (iii) this
gives
\begin{equation}\label{b:point}
 \Bigl|\,g_0(z)+\mu\sum_{z''}\Bigl(\frac{\cos(k|z-z''|)}{4\pi|z-z''|}
 \mathcal C(z,z'')+\mathcal R(z,z'')\Bigr)\Bigr|
 \le n^C\bigl(\mu^3+\mu^{1+\nu_0}+\mu^2+\mu^{2-6\nu_0}\bigr)\le\mu^{1+\nu_0/2},
\end{equation}
where $z''$ runs over the centers.

\textit{Step 2.} We separate the pole to obtain $|\mathcal C(z'+\zeta\omega,z')|\le2\mu^{\nu_0/3}$ for $|\zeta|\le2n^{-20}$.
In \eqref{b:point} the term $z''=z'$ has $|z-z'|=|\zeta|$. Collect all
other terms in
\[
 H_*(\zeta)=g_0(z'+\zeta\omega)+\mu\mathcal R(z'+\zeta\omega,z')
 +\mu\sum_{z''\ne z'}\Bigl(\frac{\cos(kr'')}{4\pi r''}
 \mathcal C(z'+\zeta\omega,z'')+\mathcal R(z'+\zeta\omega,z'')\Bigr),
\]
with $r''^2=(z'-z''+\zeta\omega)\cdot(z'-z''+\zeta\omega)$. For complex
$|\zeta|\le n^{-10}/4$,
\[
 \bigl|r''^2-|z'-z''|^2\bigr|
 \le 2|\zeta|\,|z'-z''|+|\zeta|^2\le\tfrac34|z'-z''|^2 ,
\]
because distinct centers are at least $n^{-10}$ apart. Thus $r''$ is
holomorphic with $|r''|\ge n^{-10}/2$, and $H_*$ is holomorphic and
bounded by $n^C$ on this disk. Multiplying \eqref{b:point} by
$4\pi|\zeta|$ shows that the two holomorphic functions
\[
 Q_\pm(\zeta)=\mu\cos(k\zeta)\,\mathcal C(z'+\zeta\omega,z')\pm4\pi\zeta H_*(\zeta)
\]
satisfy $|Q_+|\le\mu^{1+\nu_0/2}$ on $[n^{-20},2n^{-20}]$ and
$|Q_-|\le\mu^{1+\nu_0/2}$ on $[-2n^{-20},-n^{-20}]$. Apply
Lemma~\ref{b:lagrange} to each of them with $a_0=r'=2n^{-20}$, $h_0=n^{-20}$,
radius $n^{-10}/4$ and degree $a=\lceil p/\log n\rceil$. The first factor is
$(8e)^a=\mu^{-o(1)}$, and the second term is at most
$n^C(Cn^{-10})^{a+1}\le\mu^{9}$. Hence $|Q_\pm|\le\mu^{1+\nu_0/3}$ for
$|\zeta|\le2n^{-20}$. Adding the two functions cancels $H_*$, and division
by $2\mu\cos(k\zeta)$ gives
\[
 |\mathcal C(z'+\zeta\omega,z')|\le2\mu^{\nu_0/3}\qquad(|\zeta|\le2n^{-20}).
\]

\textit{Step 3.} We extend the bound to distance $10\rn$ to obtain \eqref{pole}.
By (ii) the function $\zeta\mapsto\mathcal C(z'+\zeta\omega,z')$ is
bounded by $n^C$ on $|\zeta|\le1/n$. Apply Lemma~\ref{b:lagrange} with
$I=[-a_0,a_0]$, $a_0=2n^{-20}$, $r'=10\rn$, radius $1/n$ and degree
$a=\lceil \nu_0p/(108\log n)\rceil$. The first factor is at most
$(6en^{17})^a\le\mu^{-\nu_0/6}$, and the second term is at most
$n^C(21n^{-2})^{a+1}\le\mu^{\nu_0/58}$. This proves \eqref{pole}.
\end{proof}

For the second local estimate let $\Sigma_R=S_R\cup S_R'$ be the union
of the two outer spheres and define, for a function $\phi$ on $\Sigma_R$,
\[
 \norm\phi_{\Sigma_R}^2=\int_S|\phi(R(1-2/n)\omega)|^2\dd\omega
 +\int_S|\phi(R(1-2/n-n^{-5})\omega)|^2\dd\omega .
\]
A \emph{pair of caps} of angular radius $\vartheta$ about a direction
$\omega_0\in S$ consists of the points $z\in\Sigma_R$ whose direction
$\widehat z$ makes an angle at most $\vartheta$ with $\omega_0$.

\begin{lemma}[Outer traces]\label{lem:trace}
Fix $C_1\ge1$ and $\varrho_0>0$. There are $C_2$ and $n_0$, depending
only on $C_1,\varrho_0,R$, such that the following holds for
$n\ge n_0$ and every $E$ with $n\le E\le e^{n/C_2}$. Let
$\xi_1,\ldots,\xi_p$, $p\le C_1n^{C_1}$, be real continuous functions on
$\Sigma_R$, let $\bft(z)=(\xi_1(z),\ldots,\xi_p(z))$, and let
$\mathcal I\subset\{1,\ldots,p\}$. Assume that
\begin{enumerate}
\item[\textup{(i)}] $E^{-1}|\mathbf a|\le\norm{\bft\,\mathbf a}_{\Sigma_R}\le E|\mathbf a|$
for all $\mathbf a\in\R^p$;
\item[\textup{(ii)}] for $i\in\mathcal I$ and every $z_0\in\Sigma_R$, in
normal coordinates on the sphere through $z_0$ centered at $z_0$, the function
$\xi_i$ extends holomorphically to the complex polydisk of radius $\varrho_0$, with
modulus at most $E$.
\end{enumerate}
Let $\mathsf N\in\mathrm{Sym}_p$ satisfy $\mathsf N_{ij}=0$ whenever
$i,j\notin\mathcal I$. Then
\[
 \sup\bigl\{|\bft(z)\mathsf N\bft(z')\tp|:\ z'\text{ in an outer net},\ z\in\Sigma_R,\ |z-z'|\le10\rn\bigr\}
 \ge E^{-C_2\log n}\norm{\mathsf N} .
\]
\end{lemma}
\begin{proof}
We may assume $\norm{\mathsf N}=1$. Order the indices so that
$\bft=(\bft_1,\bft_2)$ with $\bft_1$ the row of the selected
functions $\xi_i$, $i\in\mathcal I$, and write $\mathsf N_{11},\mathsf N_{12}$ for the
corresponding blocks of $\mathsf N$. The block $\mathsf N_{22}$ vanishes. The constants
$C,C_3$ in this proof depend only on $C_1,\varrho_0,R$. The proof has three steps.

\textit{Step 1.} Put $a=\lceil C_3\log E\rceil$ and $E_{\rm cap}=n^{4a}$, where $C_3$ is
chosen below. We claim that for every pair of caps of angular radius
$\rn/20$, the matrix whose rows are $\bft_1(z)$ for the net points $z$ in
the pair has least singular value at least $E_{\rm cap}^{-1}$. Suppose
not. Then there is a unit vector $\mathbf x$ such that
$\phi=\bft_1\mathbf x$ satisfies $|\phi|\le E_{\rm cap}^{-1}$ at all
these net points. By (ii), $\phi$ is bounded by $\sqrt p\,E$ on the
polydisks of radius $\varrho_0$. On each of the two spheres take normal
coordinates at the center of the cap and a coordinate square of side
$c\rn$ inside the cap. By \eqref{eq:grid},
\[
 |\phi|\le 2E_{\rm cap}^{-1}+C\sqrt p\,E\,(\rn/\varrho_0)^{a+1}
\]
on this square. Now restrict $\phi$ to a great circle through the center, with angular
parameter $\vartheta$, and apply Lemma~\ref{b:lagrange} with
$I=[-c'\rn,c'\rn]$, $r'=r_1$, radius $\varrho_0/2$ and degree
$a$, where $r_1\le\varrho_0/8$ is a small constant. For $|\vartheta|\le r_1$ we obtain
\begin{align*}
 |\phi|&\le\bigl(2E_{\rm cap}^{-1}+C\sqrt p\,E(\rn/\varrho_0)^{a+1}\bigr)
 (Cr_1/\rn)^a+C\sqrt p\,E\,(4r_1/\varrho_0)^{a+1}\\
 &\le 2n^{-4a}(Cr_1n^3)^a+n^CE\,(Cr_1/\varrho_0)^a .
\end{align*}
Fix $r_1$ with $Cr_1/\varrho_0\le e^{-2}$. For large $n$ and
$C_3\ge C$ the right side is at most $2e^{-a}$, since $E\ge n$. Thus
$|\phi|\le2e^{-a}$ on the spherical cap of angular radius $r_1$ about the center
of each cap. Every point of a sphere lies on a great circle through that
center. On such a circle $\phi$ extends to the strip of width $\varrho_0$
about the parameter interval $[-\pi,\pi]$ with bound $\sqrt p\,E$, because
in normal coordinates centered at any of its points the circle is a
coordinate line. Lemma~\ref{lem:prop}, applied from
$[-r_1/2,r_1/2]$ to $[-\pi,\pi]$, gives an exponent $\beta\in(0,1)$
depending only on $r_1,\varrho_0$ such that
\[
 \sup_{\Sigma_R}|\phi|\le C(\sqrt p\,E)^{1-\beta}(2e^{-a})^\beta
 \le n^CE\,e^{-\beta C_3\log E}.
\]
For $C_3$ large this is less than $E^{-1}/\sqrt{8\pi}$, so
$\norm\phi_{\Sigma_R}<E^{-1}$, which contradicts (i). We fix such a $C_3$.
Then $a\le n$, as required in \eqref{eq:grid}, provided $C_2\ge2C_3$.

\textit{Step 2.} We approximate the relation between the two blocks on each pair of caps by a skew-symmetric matrix.
Define the column vectors
\[
 \mathbf b(z)=\bft_1(z)\tp,\qquad
 \mathbf a(z)=\tfrac12\mathsf N_{11}\bft_1(z)\tp+\mathsf N_{12}\bft_2(z)\tp .
\]
Since $\mathsf N_{22}=0$ and $\mathsf N$ is symmetric,
\begin{equation}\label{b:tensor}
 \bft(z)\mathsf N\bft(z')\tp=\mathbf a(z)\tp\mathbf b(z')+\mathbf b(z)\tp\mathbf a(z') .
\end{equation}
Suppose that the left side has modulus at most $\epsilon$ for all net
points $z'$ and all $z\in\Sigma_R$ with $|z-z'|\le10\rn$.
Fix a pair of caps $\kappa$ of angular radius $\rn$. Any two of its points have
distance at most $2R\rn+Rn^{-5}<3\rn$. Let $z_1,\ldots,z_{p'}$ be the net points
in $\kappa$, with $p'\le n^C$, and let $A_\kappa$, $B_\kappa$ be the
matrices with rows $\mathbf a(z_i)\tp$, $\mathbf b(z_i)\tp$. Since $\kappa$ contains a pair of caps of angular radius $\rn/20$ and
adding rows does not decrease the least singular value, Step~1 shows
that $B_\kappa$ has a left inverse $L_\kappa$ with
$\norm{L_\kappa}_{\rm op}\le E_{\rm cap}$. By \eqref{b:tensor} at the
pairs $(z_i,z_j)$ the matrix $A_\kappa B_\kappa\tp+B_\kappa A_\kappa\tp$
has entries of modulus at most $\epsilon$. Multiplying by $L_\kappa$ on the left
and by $L_\kappa\tp$ on the right gives
\[
 \norm{L_\kappa A_\kappa+(L_\kappa A_\kappa)\tp}\le p'E_{\rm cap}^2\,\epsilon .
\]
Let $\Upsilon_\kappa$ be the skew-symmetric part of $L_\kappa A_\kappa$.
For any $z\in\kappa$, \eqref{b:tensor} at the pairs $(z,z_j)$ gives
$|\mathbf a(z)\tp B_\kappa\tp+\mathbf b(z)\tp A_\kappa\tp|\le\sqrt{p'}\,\epsilon$,
and multiplication by $L_\kappa\tp$ on the right gives
$|\mathbf a(z)\tp+\mathbf b(z)\tp(L_\kappa A_\kappa)\tp|\le\sqrt{p'}\,E_{\rm cap}\epsilon$.
Since $|\mathbf b(z)|\le\sqrt p\,E$ and $(L_\kappa A_\kappa)\tp$ differs
from $-\Upsilon_\kappa$ by at most $p'E_{\rm cap}^2\epsilon/2$,
\begin{equation}\label{b:eps1}
 |\mathbf a(z)\tp-\mathbf b(z)\tp\Upsilon_\kappa|\le\epsilon_1
 :=n^CE\,E_{\rm cap}^2\,\epsilon\qquad(z\in\kappa).
\end{equation}

\textit{Step 3.} We pass to one skew-symmetric matrix for both spheres and deduce the global estimate.
Let $\kappa,\kappa'$ be two such pairs of caps whose centers are at
angular distance at most $\rn/4$. Their intersection contains a pair of
caps of angular radius $\rn/20$. At its net points \eqref{b:eps1} holds
for both $\kappa$ and $\kappa'$, so the rows
$\mathbf b(z_i)\tp(\Upsilon_\kappa-\Upsilon_{\kappa'})$ have norm at most
$2\epsilon_1$, and the left inverse of Step~1 gives
\begin{equation}\label{b:eps2}
 \norm{\Upsilon_\kappa-\Upsilon_{\kappa'}}\le\epsilon_2:=n^CE_{\rm cap}\,\epsilon_1 .
\end{equation}
Fix one pair of caps $\kappa_0$. Every other pair is joined to it by a chain of at
most $C/\rn$ pairs with consecutive centers at angular distance at most
$\rn/4$, so
$\norm{\Upsilon_\kappa-\Upsilon_{\kappa_0}}\le Cn^3\epsilon_2$ for all
$\kappa$. With \eqref{b:eps1} and $|\mathbf b(z)|\le\sqrt p\,E$ this gives
$|\mathbf a(z)\tp-\mathbf b(z)\tp\Upsilon_{\kappa_0}|\le\epsilon_1+n^CE\epsilon_2$
for every $z\in\Sigma_R$. Insert this into \eqref{b:tensor} for arbitrary
$z,z'\in\Sigma_R$. The two leading terms are
$\mathbf b(z)\tp\Upsilon_{\kappa_0}\mathbf b(z')$ and
$\mathbf b(z)\tp\Upsilon_{\kappa_0}\tp\mathbf b(z')$, which cancel. Hence
\begin{equation}\label{b:eps3}
 \sup_{z,z'\in\Sigma_R}|\bft(z)\mathsf N\bft(z')\tp|\le\epsilon_3
 :=n^CE^3E_{\rm cap}^3\,\epsilon .
\end{equation}
On the other hand the function $(z,z')\mapsto\bft(z)\mathsf N\bft(z')\tp$ has
norm at least $E^{-2}\norm{\mathsf N}=E^{-2}$ in the product space
$L^2(\Sigma_R)\otimes L^2(\Sigma_R)$ defined by $\norm\cdot_{\Sigma_R}$, by the lower bound in (i) applied in
each variable, and this norm is at most $8\pi$ times the supremum.
Therefore $\epsilon_3\ge E^{-2}/(8\pi)$, that is,
$\epsilon\ge n^{-C}E^{-5}E_{\rm cap}^{-3}$. Since
$E_{\rm cap}=n^{4\lceil C_3\log E\rceil}\le E^{5C_3\log n}$ and $E\ge n$, the
right side is at least $E^{-C_2\log n}$ for a suitable $C_2$.
\end{proof}

\subsection{Control of the outer variation}\label{ss:steering}
We now vary the outer potential $v$ and determine which variations of
the low rows of the transmission matrix can be produced at controlled
cost. Fix a point of $\Pset$. Let $\Hs_b^{\rm lo}$ be the row of the
first $d_0$ columns of $\Hs_b$, those of degree at most $l_0$, extended
by zero outside $B_b$, and put
\[
 \Qs_b=(I-K_b\Vs)\Hs_b^{\rm lo},\qquad
 \Vs_K=(I-\Vs K)^{-1}\Vs,\qquad \mathsf R_{\Gs}=(I-\Gs K)^{-1}\Gs .
\]
Define the real $d\times d_0$ matrix $B$ and the row $\Theta$ of $d_0$
real functions on $B_R$ by
\begin{equation}\label{b:BTheta}
 B=\re(\Zs\Omega)\,\Us{}\tp\Qs_b,\qquad
 \Theta=\Vs_K\Qs_b-\Us\,\im(\Zs\Omega)\,\Us\tp\Qs_b .
\end{equation}
For $v'$ near $v$, with all other variables and the matrix $\Zs$ kept
at their values at the given point, let
\[
 \widetilde\Ss(v')=\Hs_b\tp(I-\Vs K_b)(I-\Gs K(v'))^{-1}\Hs\,\Zs^{-1},
\]
where $K(v')=K_b+u_R+v'$ and the result of $(I-\Gs K(v'))^{-1}\Hs$ is
restricted to $B_b$. Denote by $\mathcal X(v')$ the first $d_0$ rows
of $\widetilde\Ss(v')$ and by $X=\mathcal X(v)$ the first $d_0$ rows of $\Ss$.

\begin{lemma}\label{b:steer}
\textup{(a)} $\widetilde\Ss(v')=\Ss(v')\Zs(v')\Zs^{-1}$, where
$\Ss(v')$ and $\Zs(v')$ are the matrices of Section~\ref{ss:transmission}
evaluated at $v'$. In particular $\widetilde\Ss(v)=\Ss$, and the derivatives of
$\widetilde\Ss$ of order at most two at $v$, in directions of unit norm
in $\mathcal H_R$, have norm at most $Cn$.

\textup{(b)} The operator $\mathsf R_{\Gs}$ is symmetric,
$\mathsf R_{\Gs}=\Vs_K+\ii\,\Us\Zs\Omega\Us\tp$, and
$\mathsf R_{\Gs}\Qs_b=\Theta+\ii\,\Us B$.

\textup{(c)} For $f\in\mathcal H_R$ the derivative of $\mathcal X$ at $v$ in the
direction $f$ is
\begin{equation}\label{steer}
 \dot{\mathcal X}=\int f(z)\,[\Theta(z)+\ii \Us{}(z)B]\tp \Us{}(z)\dd z
 =\cJ_1f+\ii B\tp\cJ_2f ,
\end{equation}
where $\cJ_1f=\int f\,\Theta\tp\Us\in\R^{d_0\times d}$ and
$\cJ_2f=\int f\,\Us\tp\Us\in\mathrm{Sym}_d$.
\end{lemma}
\begin{proof}
(a) By \eqref{b:UZ} at $v'$,
$(I-\Gs K(v'))^{-1}\Hs=\Us(v')\Zs(v')$, and
$\Hs_b\tp(I-\Vs K_b)\Us(v')=\Hs_b\tp\Us^{\rm in}(v')=\Ss(v')$ by the
definitions in Section~\ref{ss:transmission}. The derivative bounds
follow from Lemma~\ref{b:trans}(i).

(b) Symmetry follows from $(I-\Gs K)^{-1}\Gs=\Gs(I-K\Gs)^{-1}$. Since
$\Vs_K=\Vs(I-K\Vs)^{-1}$,
\[
 \mathsf R_{\Gs}-\Vs_K=(I-\Gs K)^{-1}\bigl[\Gs(I-K\Vs)-(I-\Gs K)\Vs\bigr](I-K\Vs)^{-1}
 =(I-\Gs K)^{-1}\,\ii\Hs\Omega\Hs\tp(I-K\Vs)^{-1},
\]
which equals $\ii\,\Us\Zs\Omega\Us\tp$ by \eqref{b:UZ} and
$\Hs\tp(I-K\Vs)^{-1}=\Us\tp$. Applying this to $\Qs_b$ and separating real
and imaginary parts gives the last identity, since $\Us$, $\Vs_K$
and $\Qs_b$ are real.

(c) The derivative of $(I-\Gs K(v'))^{-1}\Hs$ in the direction $f$ is
$\mathsf R_{\Gs}f\,\Us\Zs$, so
$\dot{\mathcal X}=(\Hs_b^{\rm lo})\tp(I-\Vs K_b)\mathsf R_{\Gs}f\Us
=\Qs_b\tp\mathsf R_{\Gs}f\Us=(\mathsf R_{\Gs}\Qs_b)\tp f\Us$, and (b)
applies.
\end{proof}

Let $\pi_B$ be the orthogonal projection of $\R^d$ onto
$\mathcal B=\operatorname{ran}B$, and let
$\Pi_{\mathcal B}S=S-(I-\pi_B)S(I-\pi_B)$ for $S\in\mathrm{Sym}_d$.
Thus $\Pi_{\mathcal B}$ is the orthogonal projection that discards the
square block of $S$ on $\mathcal B^\perp$. In \eqref{steer} we must
control $\cJ_1f$ together with the part of $\cJ_2f$ that enters
$B\tp\cJ_2f$. Consider therefore the map
\[
 \cJ:\mathcal H_R\to\R^{d_0\times d}\oplus\operatorname{ran}\Pi_{\mathcal B},
 \qquad \cJ f=\bigl(\cJ_1f,\ \Pi_{\mathcal B}\cJ_2f\bigr),
\]
with the Frobenius norm on the target.

\begin{lemma}[Simultaneous control on the outer shell]\label{steerlem}
For large $n$ and at every point of $\Pset$:
\begin{enumerate}
\item[\textup{(a)}] $\norm B_{\rm op}\le C$, and the least singular value of
$B$ is at least $e^{-Cl_0\log n}$;
\item[\textup{(b)}] $\cJ$ has a right inverse of norm at most $\mu_R^{-(2s+6)}$.
\end{enumerate}
In particular, for every real $X'\in\R^{d_0\times d}$ there is
$f\in\mathcal H_R$ with $\norm f_{H^s}\le\mu_R^{-(2s+6)}\norm{X'}$ and
$\dot{\mathcal X}=X'$.
\end{lemma}
\begin{proof}
The last assertion follows from (b): if $\cJ f=(X',0)$, then
$\cJ_2f=(I-\pi_B)\cJ_2f(I-\pi_B)$, so $B\tp\cJ_2f=0$ and
$\dot{\mathcal X}=X'$ by \eqref{steer}. In the proof we use a subscript
zero for the objects obtained when the outer potential $u_R+v$ is
replaced by zero and $K_b$ is kept, so that $K=K_b$,
$\Us_0=(I-\Vs K_b)^{-1}\Hs$, and so on. We prove (a) and (b) in four steps.

\textit{Step 1.} We prove (a) with the sharper lower bound $\exp[-C_B(l_0+1)\log(l_0+2)]$ for the least singular value of $B$.
At zero outer potential, $\Vs_{K_b}\Qs_b=\Vs\Hs_b^{\rm lo}$ and
$\Us_0\tp\Qs_b=\Hs\tp\Hs_b^{\rm lo}=\iota_0\operatorname{diag}(\alpha_l(b)/\alpha_l(R))$,
where $\iota_0:\R^{d_0}\to\R^d$ is the inclusion of the first $d_0$
coordinates. The matrix $\mathsf T_0=\Hs\tp K_b\Us_0$ is real symmetric of
small norm, and
\[
 \Zs_0\Omega=\Omega^{1/2}\bigl(I-\ii\,\Omega^{1/2}\mathsf T_0\Omega^{1/2}\bigr)^{-1}\Omega^{1/2},
 \qquad
 \re(\Zs_0\Omega)=\Omega^{1/2}\bigl(I+(\Omega^{1/2}\mathsf T_0\Omega^{1/2})^2\bigr)^{-1}\Omega^{1/2}.
\]
The middle factor is at least $\tfrac12I$ as a quadratic form. Hence
$\iota_0\tp\re(\Zs_0\Omega)\iota_0\ge\tfrac12\min_{l\le l_0}\Omega_l$, and
\[
 |B_0\mathbf x|\ge|\iota_0\tp B_0\mathbf x|
 \ge\tfrac12\min_{l\le l_0}\Omega_l\cdot\min_{l\le l_0}\frac{\alpha_l(b)}{\alpha_l(R)}\,|\mathbf x|
 \ge e^{-C(l_0+1)\log(l_0+2)}|\mathbf x|
\]
by \eqref{b:omega} and \eqref{b:radial}. Resolvent subtraction gives
$\norm{B-B_0}\le C\norm{u_R+v}_\infty\le C\mu_R^{1-3\nu_0}$, which is
smaller than half of this lower bound because
$l_0\log n\le p_R/\vp$. In particular, for a constant $C_B$,
\[
 s_{\min}(B)\ge \exp[-C_B(l_0+1)\log(l_0+2)] .
\]
This implies (a). We keep the sharper bound for the next step.

\textit{Step 2.} We bound the fields near the outer shell in terms of the distance to the shell.
Let $z\in\C^3$ lie within $\varrho'\le R/40$ of a real point of the outer
shell. By Lemma~\ref{b:waves}(a), $|\Hs_j(z)|\le Cn^2e^{2l_j\varrho'/R}$.
The rows $\Us_0-\Hs=\Vs K_b\Us_0$ and $\Vs\Hs_b^{\rm lo}$ are potentials
of rows of densities supported in $B_b$, so by Lemma~\ref{b:waves}(b)
their Euclidean norms at $z$ are at most $C$. Hence
\begin{equation}\label{b:U0}
 |\Us_0(z)|\le Cn^3e^{2n\varrho'/R}.
\end{equation}
The identity $\Zs\Omega=\Omega\,(I+\ii\,\Hs\tp K\Us\Zs\Omega)$, valid at
the given point and at zero outer potential, shows that the row of
degree $l$ of $\re(\Zs\Omega)$ and of $\im(\Zs\Omega)$ has norm at most
$C\Omega_l$. The same therefore holds for the rows of $B$ and of
$\mathsf M_0=-\im(\Zs_0\Omega)\Hs\tp\Hs_b^{\rm lo}$. Since
$\Theta_0=\Vs\Hs_b^{\rm lo}+\Us_0\mathsf M_0$, we get from \eqref{b:omega}
\begin{equation}\label{b:Theta0}
 |\Theta_0(z)|\le C+C\norm{\mathsf M_0}+\sum_{l\le n}(2l+1)\,Cn^2e^{l/20}\,C\Omega_l\le Cn^2 .
\end{equation}
Next let $\widehat B=B(B\tp B)^{-1/2}$, a $d\times d_0$ matrix with
orthonormal columns spanning $\mathcal B$. By Step~1 and the row bound
for $B$, its row of degree $l$ has norm at most
$\min\{1,C\Omega_l\exp[C_B(l_0+1)\log(l_0+2)]\}$.
For $C_4\ge\max(2,4C_B)$ and $l\ge C_4l_0$ we have
$C_B(l_0+1)\log(l_0+2)\le\tfrac12 l\log(l+1)$ for large $n$.
Using the bound
one for $l<C_4l_0$ and \eqref{b:omega} for $l\ge C_4l_0$ we find
\begin{equation}\label{b:UB}
 |\Us_0(z)\widehat B|\le C+\sum_{l<C_4l_0}(2l+1)Cn^2e^{l/20}
 +\sum_{l\ge C_4l_0}(2l+1)Cn^2e^{l/20-l\log(l+1)+C(l+1)}\le n^Ce^{Cl_0}.
\end{equation}

\textit{Step 3.} We claim that the family $\bft_0=[\Us_0,\Theta_0]$ of $d+d_0$ functions
satisfies hypothesis (i) of Lemma~\ref{lem:trace} with $E=n^Ce^{Cl_0}$.
The upper bound follows from \eqref{b:U0} and \eqref{b:Theta0} at real
points. For the lower bound let
$\phi=\Us_0\mathbf a+\Theta_0\mathbf a'$ and
$\mathbf a''=\mathbf a+\mathsf M_0\mathbf a'$. Then
\[
 \phi=\Us_0\mathbf a''+\Vs\Hs_b^{\rm lo}\mathbf a'=\Hs\mathbf a''+\Vs\psi,
 \qquad\psi=K_b\Us_0\mathbf a''+\Hs_b^{\rm lo}\mathbf a',
\]
with $\psi$ supported in $B_b$. By \eqref{b:addition}, for $|z|>b$,
\[
 \Vs\psi(z)=-k\sum_{l,m'}\beta_{lm'}\,y_l(k|z|)Y_{lm'}(\widehat z),
 \qquad\beta_{lm'}=\int_{B_b}j_l(k|y|)Y_{lm'}(\widehat y)\psi(y)\dd y .
\]
Fix $l\le n$ and $m'$, and let $\widehat\phi(\varrho)$ be the coefficient of
$Y_{lm'}$ in $\omega\mapsto\phi(\varrho\omega)$. With
$\mathrm u(\varrho)=j_l(k\varrho)/j_l(kR)$ and
$\mathrm w(\varrho)=y_l(k\varrho)/y_l(kR)$ we have
\[
 \widehat\phi(\varrho)=\mathrm A\,\mathrm u(\varrho)+\mathrm B\,\mathrm w(\varrho),\qquad
 \mathrm A=\mathbf a''_{lm'}\frac{j_l(kR)}{\alpha_l(R)},\quad
 \mathrm B=-k\beta_{lm'}y_l(kR).
\]
By Lemma~\ref{b:bessel}, $\mathrm u$ and $\mathrm w$ lie between two positive constants for
$R(1-3/n)\le\varrho\le R$, and by the Wronskian
$j_ly_l'-j_l'y_l=x^{-2}$
(\href{https://dlmf.nist.gov/10.50}{DLMF 10.50.1}),
\[
 \Bigl|\Bigl(\frac{\mathrm u}{\mathrm w}\Bigr)'(\varrho)\Bigr|
 =\frac{1}{k \varrho^2 |j_l(kR)y_l(kR)|\,\mathrm w(\varrho)^2}
 \ge c\,(2l+1)/R .
\]
The two radii of $S_R$ and $S_R'$ differ by $Rn^{-5}$, so the
$2\times2$ system for $(\mathrm A,\mathrm B)$ given by these two radii has determinant
of modulus at least $c(2l+1)n^{-5}$. Since $j_l(kR)/\alpha_l(R)\ge c$,
summation over $l\le n$ and $m'$ gives
$|\mathbf a''|\le Cn^5\norm\phi_{\Sigma_R}$. By \eqref{b:U0} then
$\norm{\Vs\Hs_b^{\rm lo}\mathbf a'}_{\Sigma_R}\le\norm\phi_{\Sigma_R}+\norm{\Us_0\mathbf a''}_{\Sigma_R}
\le n^C\norm\phi_{\Sigma_R}$. On $S_R$ the coefficient of $Y_{lm'}$ in
$\Vs\Hs_b^{\rm lo}\mathbf a'$ is
$-k\,\alpha_l(b)\,y_l(kR(1-2/n))\,\mathbf a'_{lm'}$, and
$k\alpha_l(b)|y_l(kR(1-2/n))|\ge e^{-C(l_0+1)}$ for $l\le l_0$ by
Lemma~\ref{b:bessel}. Hence $|\mathbf a'|\le n^Ce^{Cl_0}\norm\phi_{\Sigma_R}$,
and $|\mathbf a|\le|\mathbf a''|+C|\mathbf a'|$. This proves the claim.

\textit{Step 4.} To prove (b) we bound the adjoint of $\cJ$ from below by $\mu_R^{2s+6}$ on unit vectors.
Let $X'\in\R^{d_0\times d}$ and $S'\in\operatorname{ran}\Pi_{\mathcal B}$
with $\norm{X'}^2+\norm{S'}^2=1$. For $f\in\mathcal H_R$,
\[
 \av{\cJ f,(X',S')}=\int f(z)\,g_{\rm sh}(z)\dd z,\qquad
 g_{\rm sh}=\bft \mathsf N\bft\tp,\quad
 \bft=[\Us,\Theta],\quad
 \mathsf N=\begin{pmatrix}S'&X'{}\tp/2\\ X'/2&0\end{pmatrix},
\]
and $\norm{\mathsf N}^2=\norm{S'}^2+\tfrac12\norm{X'}^2\in[\tfrac12,1]$. We expand
$g_{\rm sh}$ about zero outer potential. Write
$\mathsf R_{\Gs,0}=(I-\Gs K_b)^{-1}\Gs$. Since $K=K_b+u_R+v$, the
equations $(I-\Vs K)\Us=\Hs$ and $(I-\Gs K)\mathsf R_{\Gs}\Qs_b=\Gs\Qs_b$
take the form
\begin{equation}\label{b:twoeq}
 \Us=\Us_0+\Vs_{K_b}(u_R+v)\Us,\qquad
 \Theta+\ii\,\Us B=\Theta_0+\ii\,\Us_0B_0+\mathsf R_{\Gs,0}(u_R+v)(\Theta+\ii\,\Us B).
\end{equation}
We have $\Vs_{K_b}=\Vs+\Vs\Tv(K_b)\Vs$ and
$\mathsf R_{\Gs,0}=\Vs+\ii\Ws+\Gs\,\Tg(K_b)\Gs$, where
$\Tv(K_b)$ and $\Tg(K_b)$ act on $L^2(B_b)$ and have small norm. For
$z,z'$ in the complex collar of the outer shell the kernels
\[
 r_1=\Vs\Tv(K_b)\Vs,\qquad r_2=\Gs\,\Tg(K_b)\Gs,\qquad \Ws
\]
are jointly holomorphic and bounded by $n^C$. For $r_1$ this is
Lemma~\ref{b:waves}(b), for $\Ws(z,z')=\Hs(z)\Omega\Hs(z')\tp$ it
follows from Lemma~\ref{b:waves}(a) and \eqref{b:omega}, and $r_2$ is a
sum of four terms of these two types. Consequently $\Vs_{K_b}$ and
$\mathsf R_{\Gs,0}$ map bounded functions on the outer shell to bounded
functions on it with norm $n^C$, and by \eqref{b:twoeq} the rows $\Us$,
$\Theta$, $\Us B$ are bounded by $n^C$ there. Iterating \eqref{b:twoeq}
once and taking real parts in the second equation, we obtain for real
$z$ in the outer shell
\begin{equation}\label{b:expand}
 \bft(z)=\bft_0(z)+\int u_R(z')\Bigl(\frac{\cos(k|z-z'|)}{4\pi|z-z'|}\,\bft_0(z')
 +\mathbf r(z,z')\Bigr)\dd z'+\mathbf e(z),
\end{equation}
where
\[
 \mathbf r(z,z')=\bigl[\,r_1(z,z')\Us_0(z'),\ \
 \re r_2(z,z')\,\Theta_0(z')-(\Ws+\im r_2)(z,z')\,\Us_0(z')B_0\,\bigr]
\]
and $|\mathbf e|\le n^C(\norm{u_R}_\infty^2+\norm v_\infty)$. Here
$\re r_2$ and $\im r_2$ are continued holomorphically as
$(r_2+r_2^\sharp)/2$ and $(r_2-r_2^\sharp)/(2\ii)$, where
$r_2^\sharp(z,z')=\overline{r_2(\bar z,\bar z')}$.
Inserting \eqref{b:expand} into $g_{\rm sh}=\bft \mathsf N\bft\tp$ and using the
symmetry of $\mathsf N$ gives the expansion required in Lemma~\ref{lem:poles}
for $(R,\mu_R,u_R)$, with
\[
 g_0(z)=\bft_0(z)\mathsf N\bft_0(z)\tp,\qquad
 \mathcal C(z,z')=2\,\bft_0(z)\mathsf N\bft_0(z')\tp,\qquad
 \mathcal R(z,z')=2\,\bft_0(z)\mathsf N\mathbf r(z,z')\tp,
\]
and with $g_{\rm err}$ collecting the terms that contain $\mathbf e$
or are quadratic in $u_R$. By
\eqref{b:U0} and \eqref{b:Theta0} the row $\bft_0$ is bounded by $Cn^3$
on the balls of radius $n^{-10}/2$ about the net points, so $g_0$,
$\mathcal C$, $\mathcal R$ and, by Cauchy's estimate, their first
derivatives are bounded by $n^C$ on $\mathcal O_n$, which gives (i). For a
center $z'$ and $|\zeta|<R/40$, \eqref{b:U0} and \eqref{b:Theta0} give
$|\mathcal C(z'+\zeta\omega,z')|\le n^Ce^{2n|\zeta|/R}$, which is (ii) with
$\varrho_1=R/40$. Finally
$|g_{\rm err}|\le n^C(\norm{u_R}_\infty^2+\norm v_\infty)
\le n^C(\mu_R^{2-6\nu_0}+R_v)\le n^C\mu_R^{2-6\nu_0}$, since
$R_v=\mu_R^2$. This is (iii).

Suppose now that $\norm{\cJ\tp(X',S')}_{\mathcal H_R^*}\le\mu_R^{2s+6}$.
Lemma~\ref{lem:poles} gives
$|\bft_0(z)\mathsf N\bft_0(z')\tp|\le\mu_R^{\nu_0/60}$ for all points $z'$ of the
outer nets and all real $z$ with $|z-z'|\le10\rn$. To apply
Lemma~\ref{lem:trace}, complete $\widehat B$ to an orthogonal matrix
$[\widehat B,\widehat B^\perp]$ and pass to the family
$[\Us_0\widehat B,\ \Theta_0,\ \Us_0\widehat B^\perp]$, with $\mathcal I$
the indices of the first two groups. This orthogonal change of the
coefficients preserves the singular value bounds of Step~3 and the norm
of $\mathsf N$, and it turns the condition $S'\in\operatorname{ran}\Pi_{\mathcal B}$
into the vanishing of the block of $\mathsf N$ indexed by $\Us_0\widehat B^\perp$
on both sides. The selected functions satisfy hypothesis (ii) of
Lemma~\ref{lem:trace} with $E=n^Ce^{Cl_0}$ by \eqref{b:Theta0} and
\eqref{b:UB}, for a small fixed $\varrho_0$. Here $p=d+d_0\le2(n+1)^2$,
and $n\le E\le e^{n/C_2}$ for large $n$ because $l_0=o(n)$, while $C_2$
depends only on $\varrho_0$, $R$ and the exponent in the bound for $p$.
That lemma therefore gives
\[
 \sup|\bft_0(z)\mathsf N\bft_0(z')\tp|\ge E^{-C_2\log n}\norm{\mathsf N}
 \ge e^{-C(l_0+\log n)\log n}\ge\mu_R^{C/\vp},
\]
the last step since $(l_0+\log n)\log n\le 2p_R/\vp$.
Since $\vp\to\infty$, this contradicts
the upper bound for large $n$. Hence
$\norm{\cJ\tp(X',S')}\ge\mu_R^{2s+6}$ for all unit pairs, so
$\cJ\cJ\tp\ge\mu_R^{2(2s+6)}I$, and
$\cJ\tp(\cJ\cJ\tp)^{-1}$ is a right inverse of norm at most
$\mu_R^{-(2s+6)}$.
\end{proof}

\section{The lower bound for preassigned measurements}\label{sec:necessity}

We prove Lemma~\ref{prop:matrix} and then finish the proof of
Theorem~\ref{th:rate}. The potentials $q_\pm$ will be the two ends of a
curve $\tau\mapsto(\tau,v,w(\tau),0)$ in $\Pset$ along which the outer
potential $v$ is fixed and $F$ is almost constant.
The $2m$ functionals may be dependent. In Section~\ref{ss:vol}
we adjoin a small multiple of $\ccf$ to the weighted derivatives of
$\ccf\cdot F$ in $w,Y$, obtaining an injective map $\Ac$ with volume
$\cV=\sqrt{\det(\Ac\tp\Ac)}$.
The proof proceeds in four steps. Lemma~\ref{lem:decay} shows that
the block of $P(\ccf)$ with two high angular orders decays, using the outer variations of
Lemma~\ref{steerlem} and the rank estimate of Section~\ref{b:ss:rank}.
In Lemma~\ref{lem:inner} the decay turns the local information
furnished by the inner bumps into a bound for all of $P$. This
bound shows, in Lemma~\ref{lem:comp}, that the inner shell compensates
the motion of the core wherever $\cV$ is at least a quarter of its
supremum at fixed $\tau$.
Finally, Lemma~\ref{lem:cyl} finds one outer potential for which this is
the case along the whole path. The last subsection also treats
real-linear measurements of the scattered field (Corollary~\ref{cor:preset})
and the numbers of distinct sources and receivers (Corollary~\ref{cor:sources}).

\subsection{A rank estimate for symmetrized products}\label{b:ss:rank}
The first variation in Lemma~\ref{lem:decay} controls only the
symmetric part of a matrix product. For the second variation we need
the full product for at least one matrix $\Lambda$. The next lemma
provides a subspace of $\mathrm{Sym}_{d_0}$ of dimension at least
$d_0^2/24$ on which the symmetric part is not much smaller than the
product.

\begin{lemma}\label{lem:rank}
Let $B_1,D_1\in\R^{d\times d_0}$ with $B_1\tp B_1=I$, $1\le d_0\le d$, and let
$\theta>0$. Let $n_\theta$ be the number of singular values of $D_1$ strictly
greater than $\theta$, with multiplicity. If $n_\theta\ge d_0/2$,
there exists a subspace of $\mathrm{Sym}_{d_0}$ of dimension at least
$d_0^2/24$ on which
\[
 \norm{\mathcal L(\Lambda)}\ge \tfrac12\theta\norm\Lambda,\qquad
 \mathcal L(\Lambda)=\sym(D_1\Lambda B_1\tp).
\]
\end{lemma}

\begin{proof}
We use a norm in which the nonsymmetric product is an isometry.
Write $D_1\mathbf x_i=\sigma_i \mathbf y_i$ for the $n_\theta$ singular values $\sigma_i>\theta$
and put $b_i=B_1\mathbf x_i$. Both $(\mathbf y_i)$ and $(b_i)$ are orthonormal
families. Let $P_V$ project orthogonally onto the span of the $\mathbf x_i$.
On the space of symmetric matrices
$\Lambda=P_V\Lambda P_V$, which has dimension
$N_\theta=n_\theta(n_\theta+1)/2$, use the Hilbert norm
\[
 \norm{\Lambda}_*=\norm{D_1\Lambda B_1\tp}=\norm{D_1\Lambda}
 \ge\theta\norm{\Lambda}.
\]
Symmetrization is an orthogonal projection for the Frobenius norm,
so $\mathcal L$ has norm at most one from this space to
$\mathrm{Sym}_d$ with the Frobenius norm. An orthonormal basis
in the domain is given by
\[
 \frac{\mathbf x_i \mathbf x_i\tp}{\sigma_i},\qquad
 \frac{\mathbf x_i \mathbf x_j\tp+\mathbf x_j \mathbf x_i\tp}{\sqrt{\sigma_i^2+\sigma_j^2}}\quad(i<j),
\]
because left multiplication by $D_1$ sends the matrix units
$\mathbf x_i \mathbf x_j\tp$ to the pairwise orthogonal elements $\sigma_i \mathbf y_i \mathbf x_j\tp$.

For each basis element let $T=D_1\Lambda B_1\tp$. Then
$2\norm{\mathcal L(\Lambda)}^2=1+\tr(T^2)$.
Put $a_i=b_i\tp \mathbf y_i$. The diagonal elements contribute $a_i^2$
to the trace term. For $i<j$ that term is
\[
 \frac{\sigma_i^2(b_j\tp \mathbf y_i)^2+\sigma_j^2(b_i\tp \mathbf y_j)^2+2\sigma_i\sigma_ja_i a_j}
      {\sigma_i^2+\sigma_j^2}.
\]
The mixed terms may be negative. However, the matrix
$g_{ij}=2\sigma_i\sigma_j/(\sigma_i^2+\sigma_j^2)$ is the Gram matrix of
the functions $\sqrt2 \sigma_i e^{-\sigma_i^2 x}$ in $L^2(0,\infty)$ and has unit diagonal.
Thus the sum of the trace terms is at least
\[
 \sum_i a_i^2+\sum_{i<j}g_{ij}a_i a_j
 =\tfrac12\Bigl(\sum_ia_i^2+\sum_{i,j}g_{ij}a_ia_j\Bigr)\ge0 .
\]
The squared singular values of $\mathcal L$ in these norms sum
to at least $N_\theta/2$ and are at most one. If $N_1$ of them
are at least $1/4$, then $N_\theta/2\le N_1+(N_\theta-N_1)/4$, so
$N_1\ge N_\theta/3\ge d_0^2/24$. On the corresponding right singular
subspace, $\norm{\mathcal L(\Lambda)}\ge\norm{\Lambda}_*/2
\ge(\theta/2)\norm{\Lambda}$.
\end{proof}

\subsection{Regularized volume and angular decay}\label{ss:vol}
By \eqref{Y}, $(D_YF)\tp\ccf$ controls all of $P(\ccf)$ up to an error
of order $e^{-\ctl n}\norm\ccf$. We
give this derivative a small weight $\beta$, and we add a multiple
$\lambda$ of the identity so that the $2m$ columns below are linearly
independent whatever the matrices $\Xi_j$ are. Take
\[
 \lambda=e^{-\ctl n/4},\qquad\beta=R_w,
\]
identify $\mathcal H_b^*$ with $\mathcal H_b$ by the Riesz map, and let
$\mathfrak E=\mathcal H_b\oplus\mathrm{Sym}_d\oplus\R^{2m}$. At each point
of the real neighborhood of $\Pset$ in Lemma~\ref{b:analytic} define
$\Ac{}:\R^{2m}\to\mathfrak E$ and its volume by
\[
 \Ac{} {\ccf}=\bigl((D_w F)\tp {\ccf},\ \beta(D_Y F)\tp {\ccf},\ \lambda {\ccf}\bigr),
 \qquad \cV=\sqrt{\det(\Ac{}\tp\Ac{})}.
\]
Thus $\norm{\ccf}\le\lambda^{-1}\norm{\Ac\ccf}$, and $\cV$ is the norm of
the exterior product $\omega$ of the $2m$ columns of $\Ac$ in the
Hilbert space $\Lambda^{2m}\mathfrak E$. For $\tau\in[0,1]$ put
\[
 \cV_*(\tau)=\sup_{\mathbb B_v\times\mathbb B_w\times\mathbb B_Y}
 \cV(\tau,\cdot)\ \ge\lambda^{2m}\ge e^{-Cn^5}.
\]
The estimates of this section hold at the points of $\Pset$ where
$\cV\ge\cV_*(\tau)/4$. The next lemma bounds derivatives of the exterior
product and of related determinants by their size on a segment, with
polynomial loss. It replaces a differentiation of the inverse Gram
matrix, which would cost $\lambda^{-2}$.

\begin{lemma}[Polynomial differentiation]\label{lem:diff}
Fix $\tau\in[0,1]$, two points $\mathbf p_0,\mathbf p_1$ of
$\mathbb B_v\times\mathbb B_w\times\mathbb B_Y$ and $0<\eta\le1$, and
put $\mathbf p(\sigma)=\mathbf p_0+\sigma(\mathbf p_1-\mathbf p_0)$.
For large $n$ and $j=1,2$ the following holds on $0\le\sigma\le\eta$.
\begin{enumerate}
\item[\textup{(a)}] The exterior product $\omega$ of the columns of $\Ac$ satisfies
$\norm{\partial_\sigma^j\omega(\tau,\mathbf p(\sigma))}\le n^C\eta^{-j}\cV_*(\tau)$.
\item[\textup{(b)}] Let $\mathbf e_1,\ldots,\mathbf e_{2m}$ be an orthonormal
family in $\mathfrak E$ and let $\mathfrak d$ be either
$\det[\Ac\tp\mathbf e_1,\ldots,\Ac\tp\mathbf e_{2m}]$ or this determinant
with one column replaced by $\partial_\tau F$ or by $D_YF[Y']$ for a
unit $Y'\in\mathrm{Sym}_d$. If $|\mathfrak d(\tau,\mathbf p(\sigma))|\le E$
for $0\le\sigma\le\eta$, where $E\ge e^{-n^8}$, then
$|\partial_\sigma^j\mathfrak d(\tau,\mathbf p(\sigma))|\le n^C\eta^{-j}E$.
\end{enumerate}
The constant $C$ does not depend on $\tau$, the points, $\eta$, the
family or $E$.
\end{lemma}
\begin{proof}
It suffices to treat the functions $\omega_1(x)=\omega(\tau,\mathbf p(\eta x))$
and $\mathfrak d_1(x)=\mathfrak d(\tau,\mathbf p(\eta x))$ on $0\le x\le1$ and
to show that their first two derivatives are bounded by $n^C\cV_*(\tau)$
and $n^CE$. We proceed in three steps.

\textit{Step 1.} We bound both functions by $\exp(Cn^4\log n)$ in a complex neighborhood of $[0,1]$.
Since the radii of the three balls tend to zero and $\eta\le1$, the
point $\mathbf p(\eta x)$ stays in the set of Lemma~\ref{b:analytic} for
complex $x$ with $\operatorname{dist}(x,[0,1])<\varrho_*/2$. By that
lemma the columns of $\Ac$, namely the Riesz representatives of
$D_wF_j$, the matrices $\beta D_YF_j$ and $\lambda$ times the standard
basis vectors of $\R^{2m}$, extend holomorphically in $x$ to this
neighborhood, as elements of the complexification of $\mathfrak E$ of
norm at most $Cn$. Each component of $\partial_\tau F$ and
$D_YF[Y']$ extends with modulus at most $Cn$, so these vectors have
norm at most $Cn(2m)^{1/2}\le Cn^3$ in $\C^{2m}$, since $2m\le n^4$.
By Hadamard's inequality $\omega_1$ and $\mathfrak d_1$ are
holomorphic there and bounded by $(Cn^3)^{2m}\le\exp(Cn^4\log n)$.

\textit{Step 2.} We approximate each function and its first two derivatives locally by a Taylor polynomial and its derivatives.
Cover $[0,1]$ by intervals $I\subset[0,1]$ of length $\delta_1=\varrho_*/8$ and let
$\pi_I$ be the Taylor polynomial of $\omega_1$, respectively $\mathfrak d_1$, of
degree $\lceil n^{10}\rceil$ at the midpoint of $I$. By Step~1 and
Cauchy's estimates, on $I$ the function and its first two derivatives differ from
those of $\pi_I$ by at most $\exp(Cn^4\log n)2^{-n^{10}}\le e^{-n^9}$.

\textit{Step 3.} Markov's inequality gives the required derivative bounds with a loss of at most $Cn^{40}$.
On $I$ the point $\mathbf p(\eta x)$ lies on the segment in the statement, so
$\norm{\omega_1}=\cV\le\cV_*(\tau)$ and $|\mathfrak d_1|\le E$ there. A
polynomial $\pi$ of degree $D$ satisfies
$\sup_I|\pi'|\le2D^2\delta_1^{-1}\sup_I|\pi|$. For the vector-valued
$\pi_I$ we apply this to $\av{\pi_I,\xi}$ with unit vectors $\xi$.
Applying the inequality twice, and using
$e^{-n^9}\le\min\{\cV_*(\tau),E\}$, we get that the first two derivatives of $\pi_I$ on $I$
are bounded by $Cn^{40}\cV_*(\tau)$, respectively $Cn^{40}E$, and by
Step~2 the same holds for $\omega_1$ and $\mathfrak d_1$.
\end{proof}

We write $P_{\ge l,\ge l}$ for the compression of the matrix
$P$ to the indices of degree at least $l$, in the rows and in the
columns.
\begin{lemma}[High angular orders]\label{lem:decay}
Let $n$ be large, let $(\tau,v,w,Y)\in\Pset$ satisfy
$\cV\ge\cV_*(\tau)/4$, and let $\ccf\in\R^{2m}$ with
$\norm{\Ac{}\ccf}=1$. For each integer $0\le l\le n$ the
matrix $P=P(\ccf)$ satisfies
\begin{equation}\label{tail}
 \norm{P_{\ge l,\ge l}}\le \mu_R^{-C_s} R_w^{-1} e^{-2\ctl l} .
\end{equation}
\end{lemma}

\begin{proof}
Fix the point and $\ccf$. We vary $v$ along lines $v+\sigma f$ with
$f\in\mathcal H_R$ and differentiate at $\sigma=0$. The proof has five steps.

\textit{Step 1.} We vary $\ccf$ to bound the derivatives of $(D_YF)\tp\ccf$ without losing $\lambda^{-1}$.
If $\ccf$ were kept fixed, the derivatives of $P$ could only be bounded
through $\norm\ccf\le\lambda^{-1}$.
Let $f$ have unit norm, write $\Ac(\sigma)$ for $\Ac$ at
$(\tau,v+\sigma f,w,Y)$, let $\Pi(\sigma)$ be the orthogonal projection
of $\mathfrak E$ onto the range of $\Ac(\sigma)$, and define
$\ccf(\sigma)$ by
\begin{equation}\label{b:moving}
 \Ac(\sigma)\ccf(\sigma)=\Pi(\sigma)\Ac(0)\ccf,\qquad\ccf(0)=\ccf .
\end{equation}
This determines $\ccf(\sigma)$ because $\Ac(\sigma)$ is injective. We
claim that
\begin{equation}\label{b:Pi}
 \norm{\partial_\sigma^j\Pi(0)}_{\rm op}\le n^CR_v^{-j},\qquad j=0,1,2.
\end{equation}
Let $\widehat\omega=\omega/\norm\omega$ be the normalized exterior product
of the columns of $\Ac(\sigma)$. For $\mathbf u,\mathbf u'\in\mathfrak E$,
\[
 \av{\Pi\mathbf u,\mathbf u'}=\av{\mathbf u,\mathbf u'}
 -\av{\mathbf u\wedge\widehat\omega,\mathbf u'\wedge\widehat\omega},
\]
since $\mathbf u\wedge\widehat\omega$ depends only on the component of
$\mathbf u$ orthogonal to the range, and wedging that component with
$\widehat\omega$ is an isometry. As
$\norm{\mathbf u\wedge\omega'}\le\norm{\mathbf u}\norm{\omega'}$ for every
$\omega'$, differentiation gives
$\norm{\partial_\sigma\Pi}_{\rm op}\le2\norm{\partial_\sigma\widehat\omega}$ and
$\norm{\partial_\sigma^2\Pi}_{\rm op}\le2\norm{\partial_\sigma^2\widehat\omega}
+2\norm{\partial_\sigma\widehat\omega}^2$. Moreover
$\norm{\partial_\sigma^j\widehat\omega}$ is bounded by a constant times
the sum of products of the ratios
$\norm{\partial_\sigma^i\omega}/\norm\omega$, $i\le j$, of total order $j$.
At $\sigma=0$ we have $\norm\omega=\cV\ge\cV_*(\tau)/4$, so \eqref{b:Pi}
follows once we show
\begin{equation}\label{b:omegader}
 \norm{\partial_f^j\omega}\le n^CR_v^{-j}\cV_*(\tau),\qquad j=1,2,
\end{equation}
at the given point. Lemma~\ref{lem:diff} bounds derivatives only along
segments inside $\mathbb B_v$, and $v$ may lie on the boundary. We
therefore use the three segments from $v$ to the points $0$ and
$\pm R_vf/2$ of $\mathbb B_v$, with directions $\mathbf d_0=-v$ and
$\mathbf d_\pm=-v\pm R_vf/2$. By Lemma~\ref{lem:diff}(a) with $\eta=1$ the first two
derivatives of $\omega$ along each of them are bounded by $n^C\cV_*(\tau)$, and
\[
 \partial_{\mathbf d_+}-\partial_{\mathbf d_-}=R_v\,\partial_f,\qquad
 \partial_{\mathbf d_+}^2+\partial_{\mathbf d_-}^2-2\partial_{\mathbf d_0}^2=\tfrac12R_v^2\,\partial_f^2 .
\]
This proves \eqref{b:omegader} and \eqref{b:Pi}. Now differentiate
\eqref{b:moving}. Its right side has derivatives of order $j\le2$
bounded by $n^CR_v^{-j}$, because $\norm{\Ac(0)\ccf}=1$. Reading off the
three components of the left side we obtain, for $j=0,1,2$ at $\sigma=0$,
\begin{equation}\label{b:components}
 \norm{\partial_\sigma^j\ccf}\le\lambda^{-1}n^CR_v^{-j},\qquad
 \norm{\partial_\sigma^j\bigl[(D_YF)\tp\ccf(\sigma)\bigr]}\le\beta^{-1}n^CR_v^{-j},
\end{equation}
where $D_YF$ is evaluated at $(\tau,v+\sigma f,w,Y)$. The second bound
does not contain $\lambda^{-1}$.

\textit{Step 2.} We transfer these derivative bounds to the matrix $P(\sigma)$ along this curve.
With $\Zs$ frozen at the given point, put
\[
 \Cs(\sigma)=\Zs\,\Xi(\ccf(\sigma))\Zs\tp,\qquad
 P(\sigma)=\re\bigl\{\widetilde\Ss(v+\sigma f)\,\Cs(\sigma)\,\widetilde\Ss(v+\sigma f)\tp\bigr\}.
\]
By Lemma~\ref{b:steer}(a) the frozen factors cancel:
$P(\sigma)$ is the matrix associated with $\ccf(\sigma)$
at the point $(\tau,v+\sigma f,w,Y)$. Lemma~\ref{b:trans}(ii) and (iv)
give $(D_YF)\tp\ccf(\sigma)=\mathsf L_bP(\sigma)\mathsf L_b\tp+\mathsf E_Y(\sigma)$,
where $\mathsf L_b=I+o(1)$ does not depend on $\sigma$ and
$\norm{\partial_\sigma^j\mathsf E_Y(0)}\le e^{-\ctl n}\lambda^{-1}n^CR_v^{-2}\le1$
by \eqref{b:components}. Hence, by \eqref{b:components} and scaling in $f$,
\begin{equation}\label{move}
 \norm{\partial_\sigma^jP(0)}\le n^C\beta^{-1}R_v^{-j}\norm f^j,\quad j=0,1,2,
\end{equation}
for every $f\in\mathcal H_R$, where $\norm f$ is the norm of $\mathcal H_R$.

\textit{Step 3.} We eliminate the coefficient derivative by testing against a subspace of codimension at most $\min\{2m,2\mathfrak sd_0\}$.
A subscript $\mathrm{lo}$ denotes the indices of degree at most $l_0$,
so that $P_{\mathrm{lo},\mathrm{lo}}(\sigma)=
\re\{\mathcal X\,\Cs(\sigma)\,\mathcal X\tp\}$ with $\mathcal X$ evaluated
at $v+\sigma f$. Differentiating this block produces the term
$X\re(\Zs\,\Xi(\dot\ccf)\Zs\tp)X\tp$, which we cannot bound. It lies in
the space
$\{X\re(\Zs\,\Xi(\ccf')\Zs\tp)X\tp:\ccf'\in\R^{2m}\}$, of dimension at most
$2m$. It also has dimension at most $2\mathfrak sd_0$. Indeed,
$\Xi(\ccf')=\sum_{i\le\mathfrak s}\sym(\mathbf h_i\mathbf w_i\tp)$ with
$\mathbf w_i$ depending linearly on $\ccf'$. Write
$\Zs\mathbf h_i=\mathbf a_i+\ii\mathbf b_i$ and
$\Zs\mathbf w_i=\mathbf u_i+\ii\mathbf v_i$ with real vectors. As $X$ is
real, the element equals
$\sum_i[\sym(X\mathbf a_i(X\mathbf u_i)\tp)-\sym(X\mathbf b_i(X\mathbf v_i)\tp)]$,
and only $X\mathbf u_i,X\mathbf v_i\in\R^{d_0}$ vary. Let $\mathcal N\subset\mathrm{Sym}_{d_0}$ be its orthogonal
complement. It depends only on the given point, and so do $\Cs=\Cs(0)$ and
its real and imaginary parts $\Cs_1,\Cs_2$. For $\Lambda\in\mathcal N$,
by \eqref{steer} and the symmetry of $\Lambda$ and $\Cs$,
\begin{align*}
 \tr(\Lambda\,\partial_\sigma P_{\mathrm{lo},\mathrm{lo}}(0))
 &=2\re\tr(\Lambda\dot{\mathcal X}\Cs X\tp)
 =2\tr\bigl(\cJ_1f\;\Cs_1X\tp\Lambda\bigr)
 -2\tr\bigl(\cJ_2f\;\sym(\Cs_2X\tp\Lambda B\tp)\bigr).
\end{align*}
The matrix $\sym(\Cs_2X\tp\Lambda B\tp)$ belongs to
$\operatorname{ran}\Pi_{\mathcal B}$, because $B\tp(I-\pi_B)=0$. The right
side is therefore $2\av{\cJ f,(X',S')}$ with
$X'=\Lambda X\Cs_1$ and $S'=-\sym(\Cs_2X\tp\Lambda B\tp)$. Choosing
$f=\cJ^+(X',S')$ with the right inverse $\cJ^+$ of
Lemma~\ref{steerlem}(b), and bounding the left side by \eqref{move}, we get
$2\norm{(X',S')}^2\le\norm\Lambda\,n^C\beta^{-1}R_v^{-1}\mu_R^{-(2s+6)}\norm{(X',S')}$.
Since $R_v=\mu_R^2$ and $\beta=R_w$, for every unit $\Lambda\in\mathcal N$
\begin{equation}\label{two}
 \norm{\Cs_1 X\tp\Lambda}
  +\norm{\sym(\Cs_2X\tp\Lambda B\tp)}\le \mu_R^{-(2s+9)}R_w^{-1} .
\end{equation}

\textit{Step 4.} We now choose a single test matrix that also controls the imaginary part.
The second variation contains the full matrix $\Cs$, while
\eqref{two} controls $\Cs_2$ only through a symmetrization. We use
\eqref{count} to find a unit $\Lambda\in\mathcal N$ with
\begin{equation}\label{both}
 \norm{\Cs X\tp\Lambda}\le \mu_R^{-(2s+10)}R_w^{-1} .
\end{equation}
By Lemma~\ref{steerlem}(a) there is an invertible real $d\times d$ matrix
$R_1$ with $\norm{R_1}_{\rm op},\norm{R_1^{-1}}_{\rm op}\le e^{Cl_0\log n}$
such that $B_1=R_1B$ has orthonormal columns. Here $R_1$ multiplies the left
singular directions of $B$ by the reciprocal singular values and is
the identity on their orthogonal complement. Put $D_1=R_1\Cs_2X\tp$ and
$\mathcal L(\Lambda)=\sym(D_1\Lambda B_1\tp)
=R_1\sym(\Cs_2X\tp\Lambda B\tp)R_1\tp$. By \eqref{two},
\[
 \norm{\mathcal L(\Lambda)}
 \le e^{Cl_0\log n}\mu_R^{-(2s+9)}R_w^{-1}\norm\Lambda,\qquad \Lambda\in\mathcal N .
\]
Let $\theta$ be $3$ times the factor on the right. If at least $d_0/2$
singular values of $D_1$ exceeded $\theta$, Lemma~\ref{lem:rank} would
give a subspace of dimension at least $d_0^2/24$ on which
$\norm{\mathcal L(\Lambda)}\ge\theta\norm\Lambda/2$. Since
$\operatorname{codim}\mathcal N\le\min\{2m,2\mathfrak sd_0\}=o(d_0^2)$ by \eqref{count}, this
subspace would contain a nonzero element of $\mathcal N$, which is
impossible. Hence the right singular subspace $E_{\rm low}\subset\R^{d_0}$ of $D_1$ for the
singular values at most $\theta$ has dimension at least $d_0/2$. The
symmetric matrices $\Lambda=\pi\Lambda\pi$, with $\pi$ the orthogonal
projection onto $E_{\rm low}$, form a space of dimension at least
$d_0^2/8$, which again meets $\mathcal N$. Choose a unit $\Lambda$ in the
intersection. Its columns lie in $E_{\rm low}$, so
$\norm{\Cs_2X\tp\Lambda}\le\norm{R_1^{-1}}_{\rm op}\norm{D_1\Lambda}
\le e^{Cl_0\log n}\theta$. Together with the first term of \eqref{two}
this proves \eqref{both}, because
$e^{Cl_0\log n}\le\mu_R^{-C/\vp}$ by \eqref{b:chain}.

\textit{Step 5.} We use the second variation to prove the decay estimate \eqref{tail}.
Fix $\Lambda$ as in Step~4 and a unit vector $\mathbf v_0\in\R^{d_0}$
with $|\mathbf v_0\tp\Lambda\mathbf v_0|\ge d_0^{-1/2}$. Let $\mathbf a\in\R^d$
be a unit vector supported on the indices of degree at least $l$, and
put $\mathbf y=\Ss\tp\mathbf a$. By Lemma~\ref{b:trans}(i),
$|\mathbf y|\le Cn^2e^{-2\ctl l}$. By Lemma~\ref{steerlem} there is
$f\in\mathcal H_R$ with
\[
 \dot{\mathcal X}=\mathbf v_0\mathbf y\tp,\qquad
 \norm f\le\mu_R^{-(2s+6)}|\mathbf y| .
\]
We use this $f$ in Steps~1 and~2. Dots denote derivatives in $\sigma$ at
$\sigma=0$. Since $\dot{\mathcal X}$ is real, the matrix
$\mathsf M_1=\partial_\sigma\re\bigl(\Cs(\sigma)\mathcal X(v+\sigma f)\tp\bigr)\big|_{\sigma=0}$
equals $\re(\dot\Cs)X\tp+\Cs_1\mathbf y\mathbf v_0\tp$. The block of
$P(\sigma)$ formed by all rows and the low columns is
$\re\{\widetilde\Ss\,\Cs(\sigma)\mathcal X\tp\}$, with derivative
$\re(\dot{\widetilde\Ss}\,\Cs X\tp)+\Ss\mathsf M_1$ at $\sigma=0$. By
\eqref{move}, Lemma~\ref{b:steer}(a) and \eqref{both},
\begin{equation}\label{b:SG}
 \norm{\Ss\mathsf M_1\Lambda}\le n^C\beta^{-1}R_v^{-1}\norm f
 +Cn\norm f\,\norm{\Cs X\tp\Lambda}
 \le\mu_R^{-(2s+11)}R_w^{-1}\norm f .
\end{equation}
Now differentiate $P_{\mathrm{lo},\mathrm{lo}}(\sigma)$ twice and
contract with $\Lambda$. The term containing $\ddot\Cs=\Zs\,\Xi(\ddot\ccf)\Zs\tp$
is annihilated by $\Lambda\in\mathcal N$, and the remaining terms give
\[
 \tr(\Lambda\ddot P_{\mathrm{lo},\mathrm{lo}})
 =2\re\tr(\Lambda\ddot{\mathcal X}\,\Cs X\tp)
   +2\tr(\Lambda\dot{\mathcal X}\Cs_1\dot{\mathcal X}\tp)
   +4\tr(\Lambda\dot{\mathcal X}\re(\dot\Cs)X\tp) .
\]
Substitute $\dot{\mathcal X}=\mathbf v_0\mathbf y\tp$ and
$\re(\dot\Cs)X\tp=\mathsf M_1-\Cs_1\mathbf y\mathbf v_0\tp$, and note that
$\mathbf y\tp\Cs_1\mathbf y=\mathbf a\tp P\mathbf a$ and
$\tr(\Lambda\mathbf v_0\mathbf y\tp\mathsf M_1)=\mathbf a\tp\Ss\mathsf M_1\Lambda\mathbf v_0$.
This gives
\[
 2(\mathbf v_0\tp\Lambda\mathbf v_0)\,\mathbf a\tp P\mathbf a
 =2\re\tr(\Lambda\ddot{\mathcal X}\,\Cs X\tp)
   +4\,\mathbf a\tp\Ss\mathsf M_1\Lambda\mathbf v_0
   -\tr(\Lambda\ddot P_{\mathrm{lo},\mathrm{lo}}) .
\]
The three terms on the right are bounded by \eqref{both} with
$\norm{\ddot{\mathcal X}}\le Cn\norm f^2$, by \eqref{b:SG}, and by
\eqref{move}. With $R_v=\mu_R^2$ we obtain
\[
 |\mathbf a\tp P\mathbf a|\le \sqrt{d_0}\;\mu_R^{-(2s+12)}R_w^{-1}
   (\norm f+\norm f^2)
 \le \mu_R^{-(6s+25)} R_w^{-1} e^{-2\ctl l}.
\]
The Frobenius norm of the real symmetric matrix $P_{\ge l,\ge l}$ is at
most $\sqrt d$ times the supremum of $|\mathbf a\tp P\mathbf a|$ over such
unit vectors $\mathbf a$, and \eqref{tail} follows.
\end{proof}

\subsection{Control of the inner transmission}\label{ss:inner}
Lemma~\ref{lem:decay} gives decay of $P$ only when both orders are
large. The next lemma bounds $\norm P$ in terms of $\norm{\Ac\ccf}$. In particular it shows that the auxiliary component
$\beta(D_YF)\tp\ccf$ of $\Ac\ccf$ is dominated by the other two.
\begin{lemma}[All orders]\label{lem:inner}
Let $n$ be large and let $(\tau,v,w,Y)\in\Pset$ satisfy
$\cV\ge\cV_*(\tau)/4$. For every $\ccf\in\R^{2m}$,
\begin{equation}\label{inner}
 \norm{P(\ccf)}\le \mu_RR_w^{-1}\norm{\Ac{} {\ccf}}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose that \eqref{inner} fails for some $\ccf$, normalized by
$\norm{\Ac\ccf}=1$, and put $\widetilde P=P/\norm P$, so that
$\norm{\widetilde P}=1$ and $\norm P>\mu_RR_w^{-1}$. Let
\[
 \Us_*=(I-\Vs K_c(\tau))^{-1}\Hs_b,\qquad
 \mathfrak K(z,z')=\Us_*(z)\widetilde P\,\Us_*(z')\tp .
\]
We show in three steps that $\mathfrak K$ is small on $S_b\times S_b$, and in
the fourth that this is impossible.

\textit{Step 1.} We bound $|\mathfrak K(z,z_0')|$ by $e^{-c_1p_b}$ on $S_b\times S_b$ for $|z-z_0'|\le\rn$, with $c_1=\nu_0/61$.
The function $g=\Us_b\widetilde P\,\Us_b\tp$ on the inner shell equals
$g_P/\norm P$ in the notation of Lemma~\ref{b:trans}(iii). By that
lemma and $\norm\ccf\le\lambda^{-1}$,
\[
 \norm{g}_{\mathcal H_b^*}
 \le\frac{\norm{(D_w F)\tp\ccf}+e^{-\ctl n}\norm{\ccf}}{\norm P}
 \le\frac{2}{\norm P}
 \le 2R_w\mu_R^{-1}\le\mu_b^{2s+6},
\]
since $R_w=\mu_b^{2s+7}$ and $2\mu_b\le\mu_R$. We verify the remaining
hypotheses of Lemma~\ref{lem:poles} for $(b,\mu_b,u_b)$. Let $z\in\C^3$
lie within $\varrho'\le b/40$ of a real point of the inner shell.
Since $\Us_*=\Hs_b+\Vs K_c\Us_*$ with a density supported in the core,
Lemma~\ref{b:waves} gives
\begin{equation}\label{b:Ustar}
 |\Us_*(z)|\le Cn^3e^{2n\varrho'/b} .
\end{equation}
Put $K_1=u_b+w+\Hs_bY\Hs_b\tp$, so that $K_b=K_c+K_1$ and
\[
 \Us_b=\Us_*+\Vs_{K_c}K_1\Us_b,\qquad
 \Vs_{K_c}=(I-\Vs K_c)^{-1}\Vs=\Vs+\Vs\Delta(\tau)\Vs .
\]
The kernel $r_\Delta$ of $\Vs\Delta(\tau)\Vs$ is jointly holomorphic and bounded on
the complex collar of the inner shell by Lemma~\ref{b:waves}(b), and
$\Vs$ maps $L^2(B_b)$ and $L^\infty(B_b)$ boundedly to $L^\infty(B_b)$.
Hence $\Vs_{K_c}$ is bounded on $L^\infty(B_b)$. The operator $K_1$ has
norm at most
$\norm{u_b}_\infty+\norm w_\infty+n^C\norm Y\le C\mu_b^{1-3\nu_0}$ on
$L^\infty(B_b)$, because $\Hs_b\tp$ maps bounded functions to $\R^d$ with
norm at most $|B_b|^{1/2}$ and $\sup_{B_b}|\Hs_b|\le Cn^3$. Therefore
$\Us_b$ is bounded by $n^C$ on $B_b$, and one iteration gives, for real $z$
in the inner shell,
\[
 \Us_b(z)=\Us_*(z)+\int u_b(z')\Bigl(\frac{\cos(k|z-z'|)}{4\pi|z-z'|}
 +r_\Delta(z,z')\Bigr)\Us_*(z')\dd z'+\mathbf e(z),
\]
with $|\mathbf e|\le n^C(\norm{u_b}_\infty^2+\norm w_\infty+\norm Y)
\le n^C\mu_b^{2-6\nu_0}$, where we use $R_Y\le R_w\le\mu_b^2$. Inserting
this into $g$ gives the expansion of Lemma~\ref{lem:poles} with
\[
 g_0(z)=\mathfrak K(z,z),\qquad\mathcal C(z,z')=2\mathfrak K(z,z'),\qquad
 \mathcal R(z,z')=2r_\Delta(z,z')\mathfrak K(z,z'),
\]
and $|g_{\rm err}|\le n^C\mu_b^{2-6\nu_0}$. Hypotheses (i) and (ii),
with $\varrho_1=b/40$, follow from \eqref{b:Ustar} and
$\norm{\widetilde P}=1$. Lemma~\ref{lem:poles} gives
\[
 |\mathfrak K(z,z')|\le\mu_b^{\nu_0/60}\qquad(z'\text{ in the inner net},\ z\in\R^3,\ |z-z'|\le10\rn).
\]
To remove the restriction to net points, let $z,z_0'\in S_b$ with
$|z-z_0'|\le\rn$. In normal coordinates on $S_b$ centered at $z_0'$ take
a square $Q$ of side $c\rn$, so that all its points are within $2\rn$ of
$z$. By \eqref{b:Ustar} the function $z'\mapsto\mathfrak K(z,z')$ is holomorphic
and bounded by $n^C$ on the polydisk of radius $c/n$. Applying
\eqref{eq:grid} with degree $\lceil p_b/\log n\rceil\le n$ we get
\[
 |\mathfrak K(z,z_0')|\le 2\mu_b^{\nu_0/60}+
 n^C(Cn^{-2})^{p_b/\log n}\le e^{-c_1p_b},\qquad c_1=\nu_0/61 .
\]

\textit{Step 2.} Fix a great circle of $S_b$ with angle parameter $\alpha$ and write
$\mathfrak K(\alpha,\alpha')$ for the restriction of $\mathfrak K$ to it, with Fourier
coefficients $\widehat{\mathfrak K}_{\ell\ell'}$, $\ell,\ell'\in\Z$. We claim that for
some $c_2>0$
\begin{equation}\label{angular}
 |\widehat{\mathfrak K}_{\ell\ell'}|\le\mu_R^{-C_s}e^{-c_2\min(|\ell|,|\ell'|)},\qquad
 |\widehat{\mathfrak K}_{\ell\ell'}|\le n^C,
\end{equation}
and that $|\widehat{\mathfrak K}_{\ell\ell'}|\le n^Ce^{-c_2\max(|\ell|,|\ell'|)}$ whenever
$\max(|\ell|,|\ell'|)>n$.
Write $\Us_*=\Hs_b+\mathsf D_*$ with $\mathsf D_*=\Vs K_c\Us_*$. On the
circle the column $\Hs_{b,j}$ is a trigonometric polynomial of degree at
most $l_j$ bounded by $Cn^2$. Its Fourier coefficient at $\ell$ vanishes
for $l_j<|\ell|$, so the vector $\widehat{\Hs}_b(\ell)$ of these
coefficients is supported on the indices of degree at least $|\ell|$ and
has norm at most $Cn^3$. For $|{\im\alpha}|\le\eta_1$, with a small
absolute constant $\eta_1$, the circle stays in the complex collar, so
$\mathsf D_*$ is holomorphic there with Euclidean norm at most $C$, and
$|\widehat{\mathsf D}_*(\ell)|\le Ce^{-\eta_1|\ell|}$. Now
$\widehat{\mathfrak K}_{\ell\ell'}=\widehat{\Us}_*(\ell)\widetilde P\,\widehat{\Us}_*(\ell')\tp$
is a sum of three types of terms. First,
\[
 |\widehat{\Hs}_b(\ell)\widetilde P\,\widehat{\Hs}_b(\ell')\tp|
 \le Cn^6\norm{\widetilde P_{\ge l,\ge l}},\qquad l=\min(|\ell|,|\ell'|),
\]
and this term vanishes if $\max(|\ell|,|\ell'|)>n$. By \eqref{tail} and
$\norm P>\mu_RR_w^{-1}$ the right side is at most
$\mu_R^{-C_s}e^{-2\ctl l}$ after increasing $C_s$ to absorb
$Cn^6/\mu_R$. Second, the two terms with one factor
$\widehat{\mathsf D}_*$ are bounded by $Cn^3e^{-\eta_1|\ell|}$ or
$Cn^3e^{-\eta_1|\ell'|}$, and the factor $\widehat{\Hs}_b$ in them
vanishes when its frequency exceeds $n$. Third,
$|\widehat{\mathsf D}_*(\ell)\widetilde P\widehat{\mathsf D}_*(\ell')\tp|
\le Ce^{-\eta_1(|\ell|+|\ell'|)}$. This proves \eqref{angular} with
$c_2=\min(2\ctl,\eta_1)$.

\textit{Step 3.} We extend smallness to the whole circle by grouping coefficients by total order.
For $j\in\Z$ let
\[
 \Psi_j(\vartheta)=\sum_{\ell\in\Z}\widehat{\mathfrak K}_{\ell,j-\ell}e^{\ii\ell\vartheta}
 =\frac1{2\pi}\int_0^{2\pi}\mathfrak K(\alpha+\vartheta,\alpha)e^{-\ii j\alpha}\dd\alpha ,
\]
so that $\mathfrak K(\alpha+\vartheta,\alpha)=\sum_j\Psi_j(\vartheta)e^{\ii j\alpha}$.
By Step~1, $|\Psi_j(\vartheta)|\le e^{-c_1p_b}$ for real
$|\vartheta|\le\rn$. We extend this smallness to all real $\vartheta$.
The difficulty is that \eqref{angular} allows large coefficients
$\widehat{\mathfrak K}_{\ell,j-\ell}$ both near $\ell=0$ and near $\ell=j$, so that
$\Psi_j$ is the sum of a function with a good bound in a strip and of
$e^{\ii j\vartheta}$ times another such function:
\[
 \Psi_j=\Psi_j^0+e^{\ii j\vartheta}\Psi_j^1,\qquad
 \Psi_j^0=\sum_{|\ell|\le|j-\ell|}\widehat{\mathfrak K}_{\ell,j-\ell}e^{\ii\ell\vartheta},\quad
 \Psi_j^1=\sum_{|\ell|>|j-\ell|}\widehat{\mathfrak K}_{\ell,j-\ell}e^{\ii(\ell-j)\vartheta}.
\]
Put $\eta_0=c_2/4$ and $E_*=\mu_R^{-C_s}$. By \eqref{angular} the
coefficient of $\Psi_j^0$ or $\Psi_j^1$ at a frequency $\ell''$ is at most
$E_*e^{-4\eta_0|\ell''|}$, so both functions are holomorphic and bounded
by $CE_*$ in the strip $|{\im\vartheta}|\le2\eta_0$. We distinguish three
ranges of $j$.

For $|j|>2n$ every term of $\Psi_j$ has $\max(|\ell|,|j-\ell|)>n$, and
the last bound of Step~2 gives directly
$|\Psi_j|\le n^Ce^{-c_2|j|/4}$.

For $|j|\le j_*$ the function $\Psi_j$ itself is bounded by
$CE_*e^{2\eta_0j_*}$ in the strip. Apply Lemma~\ref{b:lagrange} with
$I=[-\rn,\rn]$, $r'=\eta_0/20$, radius $2\eta_0$ and degree $a_b$.
The first term is at most
$e^{-c_1p_b}(Cn^3)^{a_b}\le e^{-c_1p_b/2}$, because
$a_b\log n\le2p_b/\vp$, and the second is at most
$CE_*e^{2\eta_0j_*}e^{-2a_b}\le e^{-a_b}$, because $p_R$ and $j_*$ are
$o(a_b)$ by \eqref{b:chain}. Lemma~\ref{lem:prop}, applied from
$[-\eta_0/20,\eta_0/20]$ to $[-\pi,\pi]$, then gives
$\sup_{\R}|\Psi_j|\le C(E_*e^{2\eta_0j_*})^{1-\beta'}e^{-\beta'a_b}\le e^{-ca_b}$
with constants $\beta',c>0$ depending only on $\eta_0$.

For $j_*<|j|\le2n$ the bound of $\Psi_j$ in the strip grows like
$e^{2\eta_0|j|}$, and the previous argument fails. We recover instead
the Taylor coefficients of $\Psi_j^0$ and $\Psi_j^1$ at $\vartheta=0$
separately, using a polynomial in $D_\vartheta=-\ii\partial_\vartheta$ that
keeps the frequencies near $0$ and suppresses those near $j$. First,
for $0\le a\le3N$,
\begin{equation}\label{b:PsiDer}
 |D_\vartheta^a\Psi_j(0)|+|D_\vartheta^a(e^{-\ii j\vartheta}\Psi_j)(0)|\le e^{-c_1p_b/2} .
\end{equation}
To see this, note that by the last two bounds of Step~2 both
functions are bounded by $n^C$ on the complex disk
$|\vartheta|\le1/n$. Lemma~\ref{b:lagrange} with $I=[-\rn,\rn]$,
$r'=\rn$, radius $1/n$ and degree $\lceil p_b/\log n\rceil$ bounds
them on the complex disk $|\vartheta|\le\rn$ by
$e^{-c_1p_b}(2e)^{p_b/\log n+1}+n^C(3n^{-2})^{p_b/\log n}$, and Cauchy's
estimate on this disk costs a factor $a!\,\rn^{-a}\le e^{CN\log n}$. Both
losses are $e^{o(p_b)}$ by \eqref{b:chain}.

Define
\[
 h_N(x)=\sum_{a=0}^{N-1}\binom{2N-1}{a} x^a(1-x)^{2N-1-a}.
\]
The binomial theorem gives $h_N(x)+h_N(1-x)=1$. Hence $1-h_N(x)$ is
divisible by $x^N$ and $h_N(1+x)=1-h_N(-x)$. Expanding the powers of
$1-x$ shows that the sum of the absolute values of the coefficients of
$h_N$ is at most $3^{2N-1}$. Consequently
\begin{equation}\label{b:filter}
 |1-h_N(x)|+|h_N(1+x)|
 \le 2\cdot 9^N (|x|^N+|x|^{2N}).
\end{equation}
Let $\widetilde\Psi_j=h_N(D_\vartheta/j)\Psi_j$. By \eqref{b:PsiDer},
$|D_\vartheta^a\widetilde\Psi_j(0)|\le9^Ne^{-c_1p_b/2}\le e^{-c_1p_b/3}$ for $0\le a\le N$. On the other
hand
\[
 \widetilde\Psi_j-\Psi_j^0
 =\sum_{|\ell|\le|j-\ell|}\bigl(h_N(\ell/j)-1\bigr)\widehat{\mathfrak K}_{\ell,j-\ell}e^{\ii\ell\vartheta}
 +\sum_{|\ell|>|j-\ell|}h_N(\ell/j)\,\widehat{\mathfrak K}_{\ell,j-\ell}e^{\ii\ell\vartheta} .
\]
In the second sum write $\ell=j+\ell''$. By \eqref{b:filter} and the
coefficient bounds, for $0\le a\le N$,
\[
 \frac{|D_\vartheta^a(\widetilde\Psi_j-\Psi_j^0)(0)|}{a!}
 \le 2\cdot9^NE_*\sum_{\ell''\in\Z}
 \Bigl(\Bigl|\frac{\ell''}{j}\Bigr|^N+\Bigl|\frac{\ell''}{j}\Bigr|^{2N}\Bigr)
 e^{-4\eta_0|\ell''|}\,\frac{|\ell''|^a+(|j|+|\ell''|)^a}{a!}.
\]
Here $|\ell''|^a/a!\le\eta_0^{-a}e^{\eta_0|\ell''|}$ and
$(|j|+|\ell''|)^a/a!\le2^a(|j|^a+|\ell''|^a)/a!
\le C^N(1+|j|/N)^ae^{\eta_0|\ell''|}$, since $N^a/a!\le e^N$. With
$\sum_{\ell''}|\ell''|^{N'}e^{-3\eta_0|\ell''|}\le C^{N'+1}N'!\le C^{N'+1}N'^{N'}$ for $N'=N,2N$ we arrive at
\[
 \frac{|D_\vartheta^a(\widetilde\Psi_j-\Psi_j^0)(0)|}{a!}
 \le E_* C^N (1+|j|/N)^a
 \bigl[(N/|j|)^N+(N/|j|)^{2N}\bigr].
\]
Each derivative may cost a factor $|j|/N$, so we use only $a\le N/2$.
Since $N/|j|\le N/j_*\le1/\vp$, the right side is then at most
$E_*(C_1/\sqrt\vp)^N\le e^{-2N}$ for large $n$, since
$\log E_*=C_sp_R=o(N)$. Thus the Taylor coefficients of $\Psi_j^0$ at
zero of order $a\le N/2$ are at most $e^{-2N}+e^{-c_1p_b/3}\le2e^{-2N}$,
while those of order $a>N/2$ are at most $CE_*(2\eta_0)^{-a}$ by the
bound in the strip. For real $|\vartheta|\le r_2=\min\{\eta_0,1/2\}$ this gives
$|\Psi_j^0(\vartheta)|\le4e^{-2N}+CE_*2^{-N/2}\le e^{-N/4}$.
Lemma~\ref{lem:prop}, applied from $[-r_2,r_2]$ to $[-\pi,\pi]$ with the
bound $CE_*$ in the strip, gives $\sup_{\R}|\Psi_j^0|\le e^{-cN}$. The
same argument for $e^{-\ii j\vartheta}\Psi_j=e^{-\ii j\vartheta}\Psi_j^0+\Psi_j^1$,
with $h_N(-D_\vartheta/j)$, gives $\sup_{\R}|\Psi_j^1|\le e^{-cN}$.

\textit{Step 4.} The sum over $j$ contradicts the trace lower bound.
Any two points of $S_b$ lie on a common great circle. Summing the
bounds of Step~3 over $j$ we obtain
\[
 \sup_{S_b\times S_b}|\mathfrak K|\le(2j_*+1)e^{-ca_b}+(4n+2)\,2e^{-cN}
 +\sum_{|j|>2n}n^Ce^{-c_2|j|/4}\longrightarrow0 .
\]
On the other hand let $\mathsf R_b:\R^d\to L^2(S)$ send $\mathbf a$ to
the function $\omega\mapsto\Us_*(b(1-2/n)\omega)\mathbf a$. The traces of
the columns of $\Hs_b$ are orthogonal, with norms
$j_l(kb(1-2/n))/\alpha_l(b)\ge c\sqrt{2l+3}\,(1-2/n)^l\ge c$ for
$l\le n$ by Lemma~\ref{b:bessel}, and the trace of
$\mathsf D_*$ has operator norm $O(J^{-s})$. Hence the least singular
value of $\mathsf R_b$ is bounded below by a constant $c>0$, and the norm of $\mathfrak K$ in
$L^2(S\times S)$ is
$\norm{\mathsf R_b\widetilde P\,\mathsf R_b\tp}_{\rm HS}\ge c^2\norm{\widetilde P}=c^2$.
This contradicts the previous display for large $n$.
\end{proof}

\subsection{Continuation along the core path}\label{ss:path}
To prove Lemma~\ref{prop:matrix} we first show that the derivative
in $w$, together with the regularizing term, controls the effect of
moving the core wherever $\cV\ge\cV_*(\tau)/4$.

\begin{lemma}[Compensation by the inner shell]\label{lem:comp}
There exists $c'>0$ such that, for large $n$, at every point of
$\Pset$ with $\cV\ge\cV_*(\tau)/4$ and for all ${\ccf}\in\R^{2m}$,
\begin{equation}\label{dual}
 \norm{(D_Y F)\tp {\ccf}}\le C \mu_RR_w^{-1}\norm{\Ac{} {\ccf}},
 \qquad |{\ccf}\cdot\partial_\tau F|
 \le e^{-c'J}\norm{\Ac{} {\ccf}},
\end{equation}
and
\begin{equation}\label{physical}
 \norm{\Ac{} {\ccf}}\le 2\norm{((D_w F)\tp {\ccf},\lambda {\ccf})} .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{Y}, \eqref{inner} and $\norm\ccf\le\lambda^{-1}\norm{\Ac\ccf}$,
\[
 \norm{(D_YF)\tp\ccf}\le\norm{\mathsf L_b}_{\rm op}^2\norm P+e^{-\ctl n}\norm\ccf
 \le\bigl(4\mu_RR_w^{-1}+e^{-3\ctl n/4}\bigr)\norm{\Ac\ccf},
\]
which is the first estimate. Since $\beta=R_w$, it shows that the
component $\beta(D_YF)\tp\ccf$ of $\Ac\ccf$ has norm at most
$C\mu_R\norm{\Ac\ccf}$, and \eqref{physical} follows.

For the second estimate, Lemma~\ref{b:trans}(iii) gives
\[
 |\ccf\cdot\partial_\tau F|\le\norm P\,\norm{\Us_b\tp(\partial_\tau K_c)\Us_b}
 +e^{-\ctl n}\norm\ccf .
\]
By \eqref{b:Kdot},
$\Us_b\tp(\partial_\tau K_c)\Us_b=\Us_c\tp\dot\Delta\,\Us_c$, where
$\Us_c$ is the restriction to the core of $(I-\Vs K_c)\Us_b$. Subtracting
$\Vs K_c\Us_b$ from the equation $(I-\Vs K_b)\Us_b=\Hs_b$ gives
\[
 \Us_c=\Hs_b+\Vs(u_b+w)\Us_b+\Vs\Hs_b\,Y\Hs_b\tp\Us_b
 \quad\text{on the core}.
\]
We claim that $\norm{(I-P_<)\Us_c}_{\rm HS}\le n^Ce^{-cJ}$. A function
on the core of azimuthal order $|m'|\ge J/2$ has only spherical
harmonic components of degree $l\ge J/2$. For the first term, the
columns of $\Hs_b$ of such degrees have norm
$\alpha_l(r_c)/\alpha_l(b)\le C(r_c/b)^l$ in $L^2(B_{r_c})$ by
\eqref{b:radial}. The second term is the potential of a row of
densities supported in the inner shell with columns bounded in $L^2$.
It is a row of regular solutions in $B_{b/2}$, and restriction of the
components of degree $l$ from $B_{b/2}$ to the core multiplies their
norms by at most $\alpha_l(r_c)/\alpha_l(b/2)\le C(2r_c/b)^l$. In the
third term the matrix $Y\Hs_b\tp\Us_b$ has operator norm at most one,
and $\Vs$ preserves the angular dependence of each column of $\Hs_b$,
so it suffices to consider $(I-P_<)\Vs\Hs_b$. Split each column of
$\Hs_b$ into its restrictions to $B_{b/2}$ and to the annulus
$B_b\setminus B_{b/2}$. The columns of degree $l$ restricted to
$B_{b/2}$ have $L^2$ norm $\alpha_l(b/2)/\alpha_l(b)\le C2^{-l}$,
and $\Vs$ is bounded. The potential of the part in the annulus is a
regular solution in $B_{b/2}$, to which the argument for the second term
applies. This proves the claim, since $r_c<b/20$.

Now $\norm{\Us_c}_{\rm op}\le C$ and
$\norm{\dot\Delta}_{\rm op}\le CJ^{-s}$. By \eqref{odd} the part of
$\Us_c\tp\dot\Delta\,\Us_c$ in which both factors $\Us_c$ are replaced by
$P_<\Us_c$ vanishes. The other parts contain $(I-P_<)\Us_c$, so
$\norm{\Us_b\tp(\partial_\tau K_c)\Us_b}\le n^Ce^{-cJ}$. With
\eqref{inner} we conclude that
\[
 |\ccf\cdot\partial_\tau F|\le\bigl(\mu_RR_w^{-1}n^Ce^{-cJ}+e^{-3\ctl n/4}\bigr)\norm{\Ac\ccf}
 \le e^{-c'J}\norm{\Ac\ccf},
\]
because $\log(1/R_w)=(2s+7)p_b=o(J)$ by \eqref{b:chain}.
\end{proof}

Lemma~\ref{lem:comp} holds only where $\cV\ge\cV_*(\tau)/4$. The next
lemma provides an outer potential, independent of $\tau$, and a ball of
inner potentials on which this condition holds for all $\tau$ and for $Y=0$.

\begin{lemma}[A common neighborhood]\label{lem:cyl}
Put $r_J=e^{-c'J/2}$ with $c'$ as in Lemma~\ref{lem:comp}. For large $n$
there exist $v\in\mathbb B_v$ and $\bar w\in\mathbb B_w$ such that
every $(\tau,v,w,0)$ with $0\le\tau\le1$ and
$\norm{w-\bar w}_{H^s}\le r_J$ belongs to $\Pset$ and satisfies
$\cV\ge\cV_*(\tau)/2$.
\end{lemma}
\begin{proof}
We need bounds for the derivatives of $\cV$ in $\tau$ and in $Y$.
Differentiating $\cV=\sqrt{\det(\Ac\tp\Ac)}$ directly would bring in the
inverse Gram matrix, of norm up to $\lambda^{-2}$. We avoid this
loss in four steps.

\textit{Step 1.} In a fixed orthonormal frame we express a derivative of the determinant as a sum of derivatives in the $(w,Y)$ variables.
For an orthonormal family $\mathbf e_1,\ldots,\mathbf e_{2m}$ in
$\mathfrak E$ let $\mathfrak d$ be the determinant of the vectors
$\Ac\tp\mathbf e_j\in\R^{2m}$. Then $|\mathfrak d|\le\cV$, with equality
when the family is the image of the standard basis under the isometry
$\Ac(\Ac\tp\Ac)^{-1/2}$. More generally, the determinant of the images
$\Ac\tp\xi_j$ of any vectors $\xi_j\in\mathfrak E$ is at most $\cV$ times
the norm of $\xi_1\wedge\cdots\wedge\xi_{2m}$. Let $\partial_\star$ denote
either $\partial_\tau$ or the derivative in the variable $Y$ in a fixed
direction $Y'$ of unit norm, and let $\mathfrak d_j$ be the determinant
$\mathfrak d$ with column $j$ replaced by $\partial_\star F$. At points
with $\cV\ge\cV_*(\tau)/4$,
\begin{equation}\label{b:dj}
 |\mathfrak d_j|\le\varkappa_\star\cV_*(\tau),\qquad
 \varkappa_\tau=e^{-c'J},\quad \varkappa_Y=C\mu_RR_w^{-1}.
\end{equation}
Indeed, by \eqref{dual},
$|\ccf\cdot\partial_\star F|\le\varkappa_\star\norm{\Ac\ccf}$ for all
$\ccf$. Hence $\partial_\star F=\Ac\tp\xi$ with
$\xi=\Ac(\Ac\tp\Ac)^{-1}\partial_\star F$ and $\norm\xi\le\varkappa_\star$,
and $\mathfrak d_j$ is the determinant of the images of the family with
$\mathbf e_j$ replaced by $\xi$.

Write $\mathbf e_j=(a_j,b_j,\zeta_j)$ and let $\partial_j$ be the
derivative in the variables $(w,Y)$ in the constant direction
$(a_j,\beta b_j)$. Column $j$ of $\mathfrak d$ is
$\Ac\tp\mathbf e_j=\partial_jF+\lambda\zeta_j$. All these derivatives
commute with each other and with $\partial_\star$. We claim that
\begin{equation}\label{closed}
 \partial_\star \mathfrak d=\sum_j\partial_j \mathfrak d_j .
\end{equation}
Let $[i:\mathbf x,j:\mathbf y]$ denote the determinant $\mathfrak d$ with columns
$i,j$ replaced by $\mathbf x,\mathbf y$, and $[j:\mathbf y]$ the same with one
replacement. Expanding,
\[
 \sum_j\partial_j \mathfrak d_j=
 \sum_j [j:\partial_j\partial_\star F]+
 \sum_{i<j}\bigl([i:\partial_j\partial_iF,\ j:\partial_\star F]
                  +[i:\partial_\star F,\ j:\partial_i\partial_jF]\bigr).
\]
The first sum equals $\partial_\star\mathfrak d$, since $\lambda\zeta_j$ is
constant. The two determinants in each parenthesis differ by an
interchange of two columns and cancel.

\textit{Step 2.} We estimate the derivatives of the volume in $\tau$ and $Y$ near its supremum.
Let $\mathbf p=(\tau,v,w,Y)\in\Pset$ with
$\cV(\mathbf p)\ge\cV_*(\tau)/2$. We bound $\partial_j\mathfrak d_j$
at $\mathbf p$. Let $f\in\mathcal H_b$ have unit norm and consider the
three segments from $w$ towards $0$ and $\pm R_wf/2$, as in the proof of
Lemma~\ref{lem:decay}. By Lemma~\ref{lem:diff}(a) with $\eta=1$ the
volume changes along each of them at a rate at most $n^C\cV_*(\tau)$ per
unit of the parameter. On the initial parts $0\le\sigma\le\eta=n^{-C'}$,
with $C'$ large, we therefore have $\cV\ge\cV_*(\tau)/4$, and
\eqref{b:dj} gives $|\mathfrak d_j|\le\varkappa_\star\cV_*(\tau)$ there.
Lemma~\ref{lem:diff}(b), with this $\eta$ and
$E=\varkappa_\star\cV_*(\tau)\ge e^{-n^8}$, bounds the derivative of
$\mathfrak d_j$ along each segment at $\sigma=0$ by
$n^C\varkappa_\star\cV_*(\tau)$. The difference of the derivatives along
the two segments towards $\pm R_wf/2$ is $R_w\partial_f\mathfrak d_j$. The same argument
applies in the variable $Y$ with $R_Y$ in place of $R_w$. As
$\norm{a_j},\norm{b_j}\le1$, we get
$|\partial_j\mathfrak d_j|\le n^C(R_w^{-1}+\beta R_Y^{-1})\varkappa_\star\cV_*(\tau)$,
and by \eqref{closed}, in which there are $2m\le n^4$ terms,
\begin{equation}\label{b:dstar}
 |\partial_\star \mathfrak d(\mathbf p)|\le
 n^C\bigl(R_w^{-1}+\beta R_Y^{-1}\bigr)\varkappa_\star\cV_*(\tau)
\end{equation}
for every orthonormal family. Now choose the family for which
$\mathfrak d(\mathbf p)=\cV(\mathbf p)$ and keep it fixed. By
Lemma~\ref{b:analytic}, $\cV$ and $\mathfrak d$ are defined on a real
neighborhood of $\mathbf p$ of fixed size, also when $\mathbf p$ lies on the boundary
of $\Pset$, and $\cV$ is differentiable there because
$\Ac\tp\Ac\ge\lambda^2I$. The function $\cV-\mathfrak d$ is nonnegative
on this neighborhood and vanishes at $\mathbf p$, so its derivative
vanishes at $\mathbf p$. Hence \eqref{b:dstar} holds for
$\partial_\star\cV(\mathbf p)$ as well. Since $\beta=R_w$ and $R_Y=R_w^2$,
this reads
\begin{equation}\label{b:dV}
 |\partial_\tau\cV|\le\varsigma_n\cV_*(\tau),\qquad
 \norm{D_Y\cV}\le n^C\mu_RR_w^{-2}\cV_*(\tau)
 \qquad\text{wherever }\cV\ge\cV_*(\tau)/2,
\end{equation}
with $\varsigma_n=n^CR_w^{-1}e^{-c'J}=o(1)$, since
$\log(1/R_w)=o(J)$.

\textit{Step 3.} We show that $\cV_*(\tau)/\cV_*(0)\to1$ uniformly.
By Lemma~\ref{b:analytic} and multilinearity of the exterior product,
the functions $\tau\mapsto\cV(\tau,\mathbf q)$, with
$\mathbf q\in\mathbb B_v\times\mathbb B_w\times\mathbb B_Y$, have a common
Lipschitz constant $C_n$ on $[0,1]$, and so has their supremum $\cV_*$.
Let $|\tau'-\tau|\le\lambda^{2m}/(10C_n)$ and choose $\mathbf q$ with
$\cV(\tau,\mathbf q)\ge0.9\,\cV_*(\tau)$. For $\tau''$ between $\tau$ and
$\tau'$,
\[
 \cV(\tau'',\mathbf q)\ge0.8\,\cV_*(\tau),\qquad \cV_*(\tau'')\le1.1\,\cV_*(\tau),
\]
because $\cV_*(\tau)\ge\lambda^{2m}$. Thus \eqref{b:dV} applies along the
whole interval. Starting at the endpoint with the larger supremum and
integrating for a sequence of points $\mathbf q$ approaching that
supremum, we get
\[
 |\cV_*(\tau')-\cV_*(\tau)|\le\varsigma_n\Bigl|\int_\tau^{\tau'}\cV_*(\tau'')\dd\tau''\Bigr| .
\]
The admissible distance $|\tau'-\tau|$ does not depend on $\tau$, so by
subdivision the inequality holds for all $\tau,\tau'\in[0,1]$. Hence
$|(\log\cV_*)'|\le\varsigma_n$ almost everywhere and
\begin{equation}\label{b:Vstar}
 e^{-\varsigma_n}\le\cV_*(\tau)/\cV_*(0)\le e^{\varsigma_n}\qquad(0\le\tau\le1).
\end{equation}

\textit{Step 4.} We choose $v$ and $\bar w$ so that $\cV\ge\cV_*(\tau)/2$ throughout the required ball for every $\tau\in[0,1]$.
At $\tau=0$ choose $(v,w_0,Y_0)$ with $\cV\ge0.99\,\cV_*(0)$ and move
$Y$ from $Y_0$ to $0$ along a segment, of length at most $R_Y=R_w^2$. As long as
$\cV\ge\cV_*(0)/2$, the second bound in \eqref{b:dV} shows that $\cV$
changes by at most $n^C\mu_R\cV_*(0)=o(\cV_*(0))$. Hence
$\cV(0,v,w_0,0)\ge0.98\,\cV_*(0)$. Set $\bar w=(1-2r_J/R_w)w_0$. Since
$r_J/R_w\to0$, the closed ball of radius $r_J$ about $\bar w$ lies in
$\mathbb B_w$, and each of its points is within $3r_J$ of $w_0$. As in
Step~2, Lemma~\ref{lem:diff}(a) bounds the derivative of $\cV$ in unit
directions of $\mathcal H_b$ by $n^CR_w^{-1}\cV_*(0)$, so
$\cV(0,v,w,0)\ge0.9\,\cV_*(0)$ on this ball. Finally fix $w$ in the ball
and let $\tau$ increase from $0$. As long as
$\cV(\tau,v,w,0)\ge\cV_*(\tau)/2$, \eqref{b:dV} and \eqref{b:Vstar} give
$\cV(\tau,v,w,0)\ge(0.9-\varsigma_ne^{\varsigma_n})\cV_*(0)\ge0.8\,\cV_*(\tau)$.
Therefore the inequality $\cV\ge\cV_*(\tau)/2$ persists up to $\tau=1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{prop:matrix}]
Fix $v,\bar w$ as in Lemma~\ref{lem:cyl}, set $Y=0$, and solve in
$\mathcal H_b$ the equation
\[
 w'(\tau)=-(D_w F)\tp\bigl(D_w F(D_w F)\tp+\lambda^2 I\bigr)^{-1}\partial_\tau F ,
 \qquad w(0)=\bar w,
\]
where $(D_wF)\tp:\R^{2m}\to\mathcal H_b$ and the right side is evaluated
at $(\tau,v,w(\tau),0)$. For fixed $n$ the right-hand side is locally
Lipschitz. Put
$\mathbf g=(D_wF(D_wF)\tp+\lambda^2 I)^{-1}\partial_\tau F$. The pair
$(-(D_wF)\tp\mathbf g,-\lambda\mathbf g)$ is the solution of minimal
norm of the equation $D_wF[\xi_1]+\lambda\xi_2=-\partial_\tau F$, and
its norm is the supremum of
$|\ccf\cdot\partial_\tau F|/\norm{((D_wF)\tp\ccf,\lambda\ccf)}$ over
$\ccf\ne0$. As long as $\norm{w(\tau)-\bar w}\le r_J$, \eqref{dual} and
\eqref{physical} bound this supremum by $2e^{-c'J}$. Thus
$\norm{w'}\le 2e^{-c'J}$, and
\[
 \frac{d}{d\tau}F(\tau,v,w(\tau),0)=\partial_\tau F+D_wF[w']=\lambda^2\mathbf g
\]
has norm at most $2\lambda e^{-c'J}$. Since $2e^{-c'J}<r_J$, the solution
stays in the ball of radius $r_J$ about $\bar w$ and exists up to $\tau=1$.
At the endpoints $K$ is multiplication by
\[
 q_-=-h+u_b+w(0)+u_R+v,\qquad q_+=h+u_b+w(1)+u_R+v .
\]
Both potentials are supported in
$\overline B_{R(1-1/n)}\subset B_R\subset K_*$. For large $n$
both belong to $\K$, since
$\norm h_{H^s}\le M/2$ and the $H^s$ norms of the shell terms tend to zero.
Since $\norm h_\infty=O(J^{-s})$, Sobolev embedding on
the shell terms gives $\norm{q_\pm}_\infty=o(1)$.
Choose a smooth axisymmetric cutoff equal to one on the support
of $h$ and supported in the core, away from the axis, so that the
localized difference is exactly $2h$. For any fixed Sobolev order $0\le t<s$,
localization followed by angular projection onto order $J$ has norm
at most $C_t J^{-t}$ from $H^t$ to $L^2$, as in the proof of
Lemma~\ref{lem:size}. Applied to the difference, it has $L^2$
norm $c\gamma_c J^{-s}$. This proves the separation in
\eqref{eq:matrix-goal}. Integrating the derivative of $F$ gives
\[
 \norm{F(q_+)-F(q_-)}_2\le 2\lambda e^{-c'J}.
\]
Since $\lambda=e^{-\ctl n/4}$, this proves Lemma~\ref{prop:matrix}
with a decay exponent independent of $\vp$.

\end{proof}

\subsection{The third lower bound, general measurements and position counts}\label{ss:finish}

We allow each measurement to combine values of the continuous
scattered field, including its diagonal values. Let
$\mathcal W=C(\Gamma^2;\C)$ with the supremum norm, viewed as a
real Banach space. For each noise level we preassign $m$ real-linear
maps $\kappa_i:\mathcal W\to\C$ of norm at most one.
We use the root-mean-square noise norm $\norm{\cdot}_m$.
\begin{corollary}\label{cor:preset}
For the scattered field, both inequalities of Theorem~\ref{th:rate},
with all three terms of the lower bound, remain valid when
$R_t(m,\eps)$ is the infimum of the worst-case error from
$(\kappa_i(W_q))_{i=1}^m+e$, $\norm e_m\le\eps$, over all lists of
$m$ such measurements.
\end{corollary}

\begin{proof}
We prove the remaining lower bound in Theorem~\ref{th:rate} together with Corollary~\ref{cor:preset}.
Put $a=s-t$. The upper bound and the first two lower bounds follow from
Lemma~\ref{th:sample}. For the measurements $\kappa_i$, point
evaluations give the upper bound. The same two lower bounds hold
because the potentials $q_N^\pm$ of Theorem~\ref{th:lower} have
uniformly close fields on $\Gamma^2$, and in Step~3 of the proof of
Lemma~\ref{th:sample} the $m$ measurements still give a
continuous map into $\R^{2m}$.

If the third lower bound fails for every $c>0$, there exist
$L\to\infty$, $m=m(L)$ and lists whose worst-case errors
$\mathfrak R_L$ are at most twice the optimal ones and satisfy
$\theta_L=\mathfrak R_LH_L^a\to0$, where
$H_L=m^{1/4}(\log L)^2$. The known bounds imply $H_L=o(L)$ and
$m^{1/4}/(\log L)^6\to\infty$. Let $c_0>0$ be the smaller of
$c_*$ in \eqref{eq:physical-end} and the constant $c$ of
Lemma~\ref{prop:matrix} for the bound $C$ on $\norm{\Xi_j}$
obtained below. Neither depends on the sequences.
Fix $C_*>1/c_0$, set $n=\lceil C_*L\rceil$, and pass to a subsequence
with $n$ strictly increasing. Then $m=o(n^4/(\log n)^8)$, so
$2m\le n^4$ eventually. With $\mathfrak s=d$ we have
$\min\{m^{1/4},\mathfrak s^{1/2}\}=m^{1/4}$, so $D_n=m^{1/4}$
eventually and $H_n/H_L\to1$. Choose
\[
 \vp=\min\{(n/H_n)^{1/8},\,\theta_L^{-1/(14a)}\}.
\]
Both entries tend to infinity, so $\vp\ge1$ eventually, $\vp^8H_n\le n$, and
$\theta_L\vp^{7a}\le\sqrt{\theta_L}$. This choice is possible because the first two
lower bounds ensure $\theta_L>0$.

For point pairs take $\kappa_i$ to be evaluation of the complex field
at the listed pairs, even for the modulus problem.
Write $\kappa'_{2i-1}=\re\kappa_i$ and $\kappa'_{2i}=\im\kappa_i$.
On the real Hilbert space of complex symmetric $d\times d$ matrices with
inner product $\re\tr(\overline{\Xi}{}\tp\,\Xi')$,
conjugating the Riesz representative of $\kappa'_j\circ\mathsf P_n$
gives a complex symmetric matrix $\Xi_j$ with
\[
 \kappa'_j(\mathsf P_n\Xi)=\re\tr(\Xi_j\Xi),\qquad
 \norm{\Xi_j}\le\norm{\mathsf P_n}_{\rm op}\le C
\]
by Lemma~\ref{b:finite}.
Apply Lemma~\ref{prop:matrix} with $\mathfrak s=d$ and the chosen $\vp$. Since
$F_j(q)=\kappa'_j(\mathsf P_n\mathsf T_n(q))$, \eqref{eq:physical-end} gives
\[
 \max_i|\kappa_i(W_{q_+}-W_{q_-})|
 \le \norm{F(q_+)-F(q_-)}_2+2Ce^{-c_*n}\le C e^{-c_0n}.
\]
For point pairs this also bounds the difference of the moduli,
so the midpoint is admissible for both potentials for large $L$.
By \eqref{eq:matrix-goal}, $\mathfrak R_L\ge c_tJ^{-a}/2$, hence
$\theta_L\vp^{7a}\ge(c_t/2)(H_L/H_n)^a$, a contradiction.
This completes the proof of Theorem~\ref{th:rate} and Corollary~\ref{cor:preset}.
\end{proof}

\paragraph{Numbers of sources and receivers.}
We call the second component of a pair $(x,y)\in\Gamma^2$ its source
and the first its receiver. For an integer $\mathfrak s\ge1$ let
$R_t^{\rm src}(\mathfrak s,\eps)$ be the infimum of
$\mathfrak R_t(Z,\eps)$ over all finite lists $Z$ of pairs in $U$, of
any length, with at most $\mathfrak s$ distinct sources.
\begin{corollary}[Number of sources]\label{cor:sources}
Let $0\le t<s$, $a=s-t$ and $L=\log(1/\eps)$. For either data map,
all sufficiently large $L$ and every $\mathfrak s\ge1$,
\[
 R_t^{\rm src}(\mathfrak s,\eps)\ge
 c_t\max\bigl\{L^{-a},\,[\max\{\mathfrak s^{1/2},\log L\}(\log L)^2]^{-a}\bigr\},
\]
and this bound holds for every finite list in $\Gamma^2\setminus\D$
with at most $\mathfrak s$ distinct sources, whatever the number of
receivers. If $U$ contains an open patch, then
$R_t^{\rm src}(\mathfrak s,\eps)\le C_t\max\{L^{-a},\mathfrak s^{-a/2}\}$,
with $C_t$ depending also on the patch. Both statements remain true
with receivers in place of sources. In particular, for fixed $A>0$ and
large $L$ the accuracy $AL^{-a}$ requires at least
$(c_t/A)^{2/a}L^2/(\log L)^4$ distinct positions at each end. If $U$
contains an open patch and $\mathfrak s=\lceil L^\rho\rceil$ with fixed
$\rho>0$, then $-\log R_t^{\rm src}(\mathfrak s,\eps)/\log L$ tends to
$a\min\{1,\rho/2\}$.
\end{corollary}
\begin{proof}
The term $L^{-a}$ is the noise lower bound of
Lemma~\ref{th:sample}, which holds for every list. For the
upper bound take the product list of that lemma with
$p=\lfloor\mathfrak s^{1/2}\rfloor\ge\mathfrak s^{1/2}/2$. It has
$p^2\le\mathfrak s$ positions at each end and error at most
$C_t\max\{L^{-a},p^{-a}\}$.

Suppose that the remaining lower bound
fails for every $c_t>0$. Then there are $L\to\infty$,
$\mathfrak s=\mathfrak s(L)$ and lists with at most $\mathfrak s$
sources, enumerated as $y_1,\ldots,y_{\mathfrak s}$ with entries repeated
if necessary, whose worst-case errors
$\mathfrak R_L$ satisfy $\theta_L=\mathfrak R_LH_L^a\to0$, where
$H_L=\max\{\mathfrak s^{1/2},\log L\}(\log L)^2$. Since
$\mathfrak R_L\ge c_tL^{-a}$, we have $\theta_L>0$ and $H_L=o(L)$. Take
$n=\lceil C_*L\rceil$ strictly increasing, as in the proof of
Theorem~\ref{th:rate}. Then $\mathfrak s=o(n^2/(\log n)^4)$.
Here $m=\mathfrak s d$ counts auxiliary complex coordinates, independently
of the length of the observation list. We apply
Lemma~\ref{prop:matrix} to the $2m=2\mathfrak sd$ matrices
\[
 \sym(\bff(y_i)e_j\tp),\qquad -\ii\sym(\bff(y_i)e_j\tp),
 \qquad 1\le i\le\mathfrak s,\ 1\le j\le d,
\]
where $e_j$ is the $j$th unit vector. Their norms are bounded by
\eqref{eq:incident}, the corresponding functionals are the real and
imaginary parts of the coordinates of $\mathsf T_n(K)\bff(y_i)$,
$2m\le n^4$ for large $n$, and the structural hypothesis holds with
$\mathbf h_i=\bff(y_i)$. Thus $D_n=\max\{\mathfrak s^{1/2},\log n\}$,
$H_n=o(n)$ and $H_n/H_L\to1$. Choose
$\vp=\min\{(n/H_n)^{1/8},\theta_L^{-1/(14a)}\}$. For the difference
$\Delta$ of the two responses, \eqref{eq:physical-end},
\eqref{eq:incident} and \eqref{eq:matrix-goal} give
\[
 \max_i\sup_{x\in\Gamma}|\Delta W(x,y_i)|
 \le C\max_i\norm{\Delta\mathsf T_n\bff(y_i)}_2+2Ce^{-c_*n}
 \le Ce^{-c_0n},
\]
and the same bound holds for the moduli off the diagonal. As
$c_0C_*>1$, the midpoint is admissible for both potentials at every
listed pair, for any number of receivers. Hence
$\mathfrak R_L\ge c_tJ^{-a}/2$ and
$\theta_L\vp^{7a}\ge(c_t/2)(H_L/H_n)^a$, which contradicts
$\theta_L\vp^{7a}\le\sqrt{\theta_L}\to0$.

For receivers
$x_1,\ldots,x_{\mathfrak s}$ the same proof applies with $\bff(x_i)$ in
place of $\bff(y_i)$, because
$\bff(x_i)\tp\mathsf T_n\bff(y)=\bff(y)\tp\mathsf T_n\bff(x_i)$.
For fixed $A$, the required lower bound on
$\max\{\mathfrak s^{1/2},\log L\}$ is $(c_t/A)^{1/a}L/(\log L)^2$,
which eventually exceeds $\log L$. Squaring gives the necessary
position count. For $\mathfrak s=\lceil L^\rho\rceil$ and $U$ containing
an open patch, the two bounds give the stated limit since
$\log\log L=o(\log L)$.
\end{proof}

\medskip
\noindent\textit{Formal verification.} The theorems and corollaries of
this paper have been formalized in the proof assistant Lean~4 with the
library Mathlib \cite{LeanRepo}. The formalization assumes the
Borsuk--Ulam theorem, which is used only for the term $m^{-(s-t)/3}$ in
the lower bounds. Otherwise it has no unproved steps and uses only the
standard axioms of Lean and Mathlib. The results for the
nonlinear data maps are formalized for a fixed set $U$, so the
formalization does not verify that their constants depend on $U$ only
through a lower bound for $|U|$. Some auxiliary lemmas are proved in a
different form, and Lemmas~\ref{b:analytic}, \ref{b:trans}
and~\ref{b:steer} are not stated separately. The repository contains a
table that matches the statements with their Lean counterparts and lists
the differences in formulation.

\medskip
\noindent\textit{Use of generative AI.} Generative AI tools were used in the preparation of this paper and of the formalization. The authors take full responsibility for its content.

\end{document}